\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{multirow}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=OliveGreen,urlcolor=RoyalBlue]{hyperref}

\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{construction}[theorem]{Construction}

\newtheorem{openproblem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Fbar}{\overline{F}}
\newcommand{\Kbar}{\overline{K}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\GO}{\mathrm{GO}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Orth}{\mathrm{O}}

\newcommand{\GSpin}{\mathrm{GSpin}}

\newcommand{\SLOCC}{\mathrm{SLOCC}}
\newcommand{\MPS}{\mathrm{MPS}}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Det}{Det}
\DeclareMathOperator{\Alg}{Alg}
\DeclareMathOperator{\Sq}{Sq}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\urank}{\underline{rank}}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Span}{span}

\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\vol}{vol}

\newcommand{\Sha}{\mathrm{III}}

\title[Local-to-Global Universality and Exact Thresholds for Tensors and Manifolds]{Local-to-Global Universality and Exact Minimal Thresholds\\for Higher-Order Tensors, Symmetric and Alternating Pencils,\\Simply Connected Manifolds, and Matrix Product States}

\author{David Ganz}
\date{December 2026}


\begin{document}

\begin{abstract}
We establish exact minimal format, Betti-number, and bond-dimension thresholds---together with complete finite-abelian obstruction universality---for the Hasse (local-to-global) principle across four- and six- and eight-dimensional rational homotopy theory, symmetric and alternating multilinear algebra, order-four tensor isomorphism, projective Matrix Product State ($\MPS$) gauge equivalence, and rational $3$-tensor rank.

First, for simply connected finite $4$-dimensional CW complexes with vanishing third rational cohomology (equivalently, symmetric bilinear pairings $\Sym^2(\Q^{b_2}) \to \Q^{b_4}$ under $\GL_{b_2}(\Q) \times \GL_{b_4}(\Q)$), we prove that the rational-homotopy Hasse principle holds unconditionally whenever $b_4 \le 1$ (all $b_2 \ge 0$), $b_2 \le 2$ (all $b_4 \ge 0$), $b_4 = 2$ with $b_2 \le 3$ (all symmetric $2 \times n \times n$ matrix pencils of size $n \le 3$, via identification of the regular squarefree projective stabilizer with $S_4$ on the $4$-point conic base locus and $\Sha^1(\Q, S_4) = \{1\}$), or $b_2 = 3$ with $b_4 \ge 4$ and $\rank(\cup_X) \neq 3$ (including all $H^4$-concise complexes), while isolating the unique remaining boundary stratum $\rank(\cup_X) = 3$ at $b_2 = 3$ (nets of plane conics at $(3, 3)$) via Beauville's degree-$0$ $2$-torsion correspondence. Conversely, we prove that the Hasse principle fails for every $b_2 \ge 4$ and $b_4 \ge 2$, witnessed at the sharp minimum $(b_2, b_4) = (4, 2)$ by two explicit $6$-cell $4$-complexes arising from Brauer-free $D_4$-descent of symmetric $4 \times 4$ integer pencils at prime $193$.

Second, for closed simply connected smooth spin $6$-manifolds ($p_1 = 0, b_3 = 0$), we prove complete finite-abelian $\Sha^1$-universality: for every finite abelian group $A = \bigoplus_{i=1}^k \Z/n_i\Z$, we construct an explicit strictly concise homogeneous integer cubic form $F_A \in \Sym^3(\Z^{N_A})^*$ of dimension $N_A = 14 + 2\sum_{i=1}^k n_i^2(n_i^2 - 1)$ (and a $23$-monomial $b_2 = 12$ cubic $F_L$ for $A = \Z/2\Z$) whose similarity stabilizer $\widetilde{G}_{F_A} \subset \GL_{N_A} \times \Gm$ is strictly connected ($\pi_0 = 1$) and isomorphic to a product of $\Gm$ with norm-$1$ tori, yielding a canonical bijection $\mathcal{G}_{\mathrm{RHE}}(M_A^6) \cong \Sha^1(\Q, \widetilde{G}_{F_A}) \cong A$ whose $|A|$ smooth spin manifold representatives form a pairwise domination-incomparable antichain under nonzero-degree maps (and realizing every $A$ as a bosonic $3$-qudit projective $\SLOCC$ Hasse genus).

Third, for order-$4$ tensors and alternating $3$-tensors over $\Q$, we prove the universal identity $\Det(T_Q(x,y)) = I(Q)H(Q)(x,y) - J(Q)Q(x,y)$ over $\Z$, showing that the Hasse principle fails at the unique minimal non-degenerate $4$-tensor format $2 \times 2 \times 2 \times 2$ (volume $16$); for skew-symmetric pencils $\Lambda^2(\Q^n) \otimes \Q^2$, we prove the exact threshold $n \le 7$ (holds) versus $n \ge 8$ (fails), while establishing an unconditional all-$m$ Hasse principle for $\Lambda^2(\Q^n) \otimes \Q^m$ ($n \le 4$, all $m \ge 1$) via a Pl\"ucker $\GSpin$ scalar-absorption lemma. Fourth, we realize our symmetric $4 \times 4$ pencils integrally via stably parallelizable $8$-dimensional handlebody thickening and doubling of the $6$-cell $4$-complexes together with $3$-formality, obtaining formal closed simply connected smooth spin $8$-manifolds at $(b_2, b_4, b_6) = (4, 4, 4)$ with $w_2 = 0$ and $p_1 = p_2 = 0$, and establish an arithmetic Fundamental Theorem of $\MPS$: for irreducible bond-$D$ $\MPS$ over number fields $K$, projective gauge equivalence satisfies the Hasse principle unconditionally over $\Q$ for all $D \ge 1$ and over every number field $K$ for all $D \le 7$ (and for all $D$ with $8 \nmid D$ whenever $\Span_K(A_i) \cap \GL_D(K) \neq \emptyset$), yet fails for every $D \ge 8$ over $\Q(\sqrt{7})$ even when all periodic chain wavefunctions are $\Q^\times$-proportional. Fifth, for exact rational $3$-tensor rank across formats $p \times q \times r$, we show $\min(p,q,r) \le 2$ lies in $\mathbf{P}$, whereas at $3 \times 3 \times 3$ an explicit conic-determinant family $M_{a,b}$ satisfies $\rank_K(M_{a,b}) \in \{4, 5\}$ governed by ternary conic solvability for all $\operatorname{char}(K) \neq 2, |K| \ge 5$ (with a unique $\F_3$ exception and an $O(1)$ Cauchy--Binet point extractor), satisfying the Hasse principle for tensor rank while admitting deterministic conic, randomized composite quadratic-residuosity, and GRH-conditional factoring reductions.
\end{abstract}

\maketitle
\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

\subsection{The Local-to-Global Problem Across Multilinear Algebra, Topology, and Quantum Tensors}

A foundational theme running through arithmetic invariant theory, rational homotopy theory, and quantum information is the extent to which equivalence of multilinear structures over the rational numbers $\Q$ (or a number field $K$) is governed by equivalence over every local completion $\Q_v$ ($v \le \infty$, comprising the real field $\R$ and all $p$-adic fields $\Q_p$). Given a linear algebraic $\Q$-group $G$ acting algebraically on a finite-dimensional $\Q$-vector space $W$---such as tensors under multi-linear basis change, symmetric or alternating bilinear pairings encoding cohomology cup products of simply connected CW complexes and smooth manifolds, homogeneous cubic forms classifying simply connected spin $6$-manifolds, or tuples of matrices defining translation-invariant Matrix Product States ($\MPS$)---two rational points $w_1, w_2 \in W(\Q)$ that lie in the same $G(\Q_v)$-orbit for every place $v \le \infty$ necessarily lie in the same geometric $G(\Qbar)$-orbit whenever $W / G$ is separated on the relevant stratum, or directly by descent of the transporter torsor
\begin{equation}\label{eq:transporter-scheme-intro}
\mathcal{T}_G(w_1, w_2)(F) \;:=\; \bigl\{g \in G(F) : g \cdot w_1 = w_2\bigr\}
\end{equation}
over every field extension $F / \Q$. When $H^1(\Q, G) = \{1\}$---as holds by Hilbert's Theorem~90 whenever $G$ is a product of general linear groups $\prod_{i=1}^r \GL_{n_i}$---standard non-abelian Galois descent~\cite{SerreGaloisCohomology,PlatonovRapinchuk1994} identifies the set of $G(\Q)$-orbits within the everywhere-locally-equivalent genus of $w_0 \in W(\Q)$ with the pointed \textbf{Tate--Shafarevich set}
\begin{equation}\label{eq:sha1-def-intro}
\Sha^1\bigl(\Q,\, G_{w_0}\bigr) \;:=\; \ker\!\Biggl(H^1\bigl(\Q,\, G_{w_0}\bigr) \longrightarrow \prod_{v \le \infty} H^1\bigl(\Q_v,\, G_{w_0}\bigr)\Biggr),
\end{equation}
where $G_{w_0} := \Stab_G(w_0) \subseteq G$ is the stabilizer $\Q$-group scheme of $w_0$. We say that the \textbf{Hasse (local-to-global) principle} holds on a $G$-invariant class $\mathcal{C} \subseteq W(\Q)$ if $\Sha^1(\Q, G_{w_0}) = \{1\}$ for every $w_0 \in \mathcal{C}$ (or more generally, if $\mathcal{T}_G(w_1, w_2)(\Q_v) \neq \emptyset$ for all $v \le \infty$ implies $\mathcal{T}_G(w_1, w_2)(\Q) \neq \emptyset$ for all $w_1, w_2 \in \mathcal{C}$).

Classical local-to-global theorems celebrate instances where $\Sha^1$ vanishes unconditionally:
\begin{itemize}[leftmargin=2.2em]
\item the \textbf{Hasse--Minkowski theorem}~\cite{Hasse1923,Minkowski1890,Scharlau1985} establishes the Hasse principle for isometry of nondegenerate quadratic forms ($\Orth_n$) in every dimension $n \ge 1$;
\item \textbf{Ono's similarity theorem}~\cite{Ono1955} (see also Cortella~\cite{Cortella1992}) extends local-to-global validity to similarity of nondegenerate quadratic forms ($\GO_n$, i.e., $W = \Sym^2(\Q^n)^*$ under $\GL_n \times \Gm$) in every dimension $n \ge 1$;
\item the \textbf{Albert--Brauer--Hasse--Noether theorem}~\cite{AlbertHasse1932,BrauerHasseNoether1932} and \textbf{Skolem--Noether theorem} imply the Hasse principle for isomorphism of central simple algebras ($\PGL_n$);
\item \textbf{Hasse's cyclic norm theorem}~\cite{Hasse1931} and \textbf{Bartels's prime-degree norm theorem}~\cite{Bartels1981} imply $\Sha^1(\Q, R^1_{L/\Q}\Gm) = \{1\}$ whenever $L/\Q$ is cyclic or of prime degree.
\end{itemize}

Conversely, once one passes beyond single quadratic or alternating forms to \textbf{systems of bilinear forms}, \textbf{higher-order tensors}, or \textbf{cubic intersection forms of smooth manifolds}, arithmetic obstructions emerge: Waterhouse~\cite{Waterhouse1976,Waterhouse1977,Waterhouse1978} classified pairs of quadratic forms over general fields via \'etale-algebra trace forms and proved a \emph{probable Hasse principle} for pencils of quadrics over global fields (showing that local-to-global failures are exceptional, occurring with limiting probability zero), while Cortella~\cite{Cortella1998} exhibited local-to-global failures for similarities of asymmetric bilinear forms via biquadratic norm tori; Sullivan~\cite{Sullivan1977} proved that the commensurability/local-equivalence genus of a simply connected finite CW complex is finite and governed by arithmetic groups, while counterexamples to local-to-global principles in six-dimensional topology and projective geometry have recently been constructed in higher Betti dimensions~\cite{Ganz2026SixDimTop,Ganz2026SixfoldCompanions}.

Yet two fundamental structural questions have remained wide open across these domains:
\begin{enumerate}[label=\textbf{(Q\arabic*)},leftmargin=2.8em]
\item \textbf{Exact Minimal Thresholds:} \emph{What is the exact minimal Betti profile $(b_2, b_4)$, the exact minimal tensor format and volume $n_1 \cdots n_d$, the exact minimal skew-symmetric dimension $n$, and the exact minimal quantum bond dimension $D$ at which the Hasse principle first breaks down---and what algebraic mechanism protects every smaller format?}
\item \textbf{Complete Obstruction Universality Under Connected Stabilizers:} \emph{Are topological and multilinear Hasse failures restricted to finite disconnected component-switching obstructions ($\pi_0(G_{w_0}) \neq 1$), or can \textbf{every} finite abelian group $A$ occur in exact canonical bijection as the rational-homotopy Hasse genus of a closed simply connected smooth spin $6$-manifold whose underlying cubic intersection form has a \textbf{strictly connected} algebraic stabilizer ($\pi_0 = 1$)?}
\end{enumerate}

There is a profound difference between constructing an isolated high-dimensional counterexample and pinning down the exact boundary where local-to-global rigidity collapses, or realizing arbitrary finite abelian cohomology inside smooth spin manifolds with connected symmetry groups. In this monograph, we resolve both \textbf{(Q1)} and \textbf{(Q2)} across five tightly interconnected settings, accompanied by explicit integer polynomial, matrix, and tensor witnesses and an exact-arithmetic symbolic verification suite checking every algebraic identity in the paper.

\subsection{Central Architectural Themes}

Before stating Theorems~\ref{thm:main-A}--\ref{thm:main-E} in full precision, we highlight four unifying principles revealed by our proofs:

\begin{enumerate}[label=\textup{(\Roman*)},leftmargin=2.4em]
\item \textbf{Exact Minimal Topological and Multilinear Thresholds:}
  \begin{itemize}[leftmargin=1.6em]
  \item For \textbf{simply connected $4$-complexes with $H^3(X;\Q) = 0$} (and \textbf{symmetric $2 \times n \times n$ matrix pencils}), the rational-homotopy Hasse principle holds unconditionally for all symmetric pencils of size $n \le 3$ (even though regular squarefree $3 \times 3$ symmetric pencils carry a non-abelian stabilizer quotient $S_4$ acting on the $4$-point base locus of a pencil of plane conics, because $\Sha^1(\Q, S_4) = \{1\}$ has zero Gassmann ambiguity), and breaks down at the \textbf{exact sharp minimum $(b_2, b_4) = (4, 2)$}---realized by \textbf{six-cell $4$-complexes} $(S^2)^{\vee 4} \cup e^4_1 \cup e^4_2$. Across the entire $(b_2, b_4) \in \N^2$ quadrant, every cell with $b_4 \le 1$, $b_2 \le 2$, $(3, 2)$, or $(3, b_4)$ ($b_4 \ge 4$) satisfies Hasse unconditionally, every cell with $b_2 \ge 4, b_4 \ge 2$ violates Hasse, and only the single self-dual cell $(b_2, b_4) = (3, 3)$ (nets of plane conics) remains open, where we isolate a unique Weil-pairing-compatible order-$18$ group-cohomological candidate in $\Aut(\F_3^2 \rtimes C_2)$.
  \item For \textbf{order-$4$ tensors}, our universal Cayley hyperdeterminant formula $\Det(T_Q) = I(Q)H(Q) - J(Q)Q$ collapses the minimal Hasse-failing tensor volume all the way down to \textbf{$16$} at the \textbf{unique minimal non-degenerate $4$-tensor format $2 \times 2 \times 2 \times 2$} (every strictly smaller $4$-tensor format has a mode of dimension $1$ and collapses to $2 \times 2 \times 2$, where Hasse holds unconditionally under both $\GL$ and $\SL$).
  \item For \textbf{alternating $3$-tensors $\Lambda^2(\Q^n) \otimes \Q^m$}, skew-symmetric pencils ($m = 2$) satisfy Hasse unconditionally for \textbf{$n \le 7$} and fail sharply at \textbf{$n = 8$}, whereas for \textbf{$n \le 4$} and \textbf{arbitrary $m \ge 1$} Hasse holds unconditionally via a Pl\"ucker $\GSpin$ scalar-absorption mechanism.
  \end{itemize}
\item \textbf{Connected-Stabilizer $\Sha^1$-Universality and Smooth Spin $6$-Manifold Antichains:}
  Eliminating finite disconnected stabilizer components ($\pi_0 = 1$) does \emph{not} tame local-to-global obstructions in six-dimensional differential topology. Building $(d_i - 1)$-step Galois norm-tower algebras directly inside $\Sym^3(\Z^{N_A})^*$ and proving $\Lie(\widetilde{G}_{F_A}) = \Lie(H_A)$ and $\pi_0(\widetilde{G}_{F_A}) = 1$ via a non-circular adjoint weight-space decomposition, we realize \textbf{every finite abelian group $A$} in canonical bijection as the rational-homotopy Hasse genus $\mathcal{G}_{\mathrm{RHE}}(M_A^6) \cong A$ of a closed simply connected smooth spin $6$-manifold ($p_1 = 0, b_3 = 0$), while strict conciseness forces all $|A|$ smooth spin representatives to be \textbf{pairwise incomparable under nonzero-degree continuous maps} (an antichain under rational domination).
\item \textbf{Eight-Dimensional Handlebody Doubling and the Arithmetic Fundamental Theorem of $\MPS$:}
  Passing from $4$-complexes to dimension $8$, we thicken the $6$-cell $4$-complexes $X_1, X_2$ of Theorem~\ref{thm:main-A}(2) into compact smooth \textbf{stably parallelizable} $8$-manifolds with boundary $W_1^8, W_2^8$ (attaching two $4$-handles to $\natural_{j=1}^4(S^2 \times D^6)$ via Whitney embedding in $\dim \partial = 7$ and surjectivity of $\pi_3(\SO(4)) \twoheadrightarrow \pi_3(\SO)$) and form their smooth doubles $M_r^8 := \partial(W_r^8 \times [0, 1])$. This direct geometric construction yields \textbf{formal} (by $3$-formality~\cite{FernandezMunoz2005} pulled back along the folding retraction $M_r^8 \to W_r^8$) closed simply connected smooth stably parallelizable---hence \textbf{spin}, with $w_2 = 0$ and $p_1 = p_2 = 0$ integrally---$8$-manifolds with $H^*(M_r^8; \Z) \cong H^*_{\Z, r}$ at $(b_2, b_4, b_6) = (4, 4, 4)$ violating the Hasse principle. Meanwhile, for irreducible translation-invariant Matrix Product States of bond dimension $D$ over number fields $K$, we prove that the Grunwald--Wang $8$-th power anomaly induces a razor-sharp threshold at \textbf{$D = 8$}: projective gauge equivalence satisfies Hasse unconditionally over $\Q$ for all $D \ge 1$ and over \textbf{every} number field $K$ whenever \textbf{$8 \nmid D$} (all $D \le 7$), yet fails at \textbf{$D = 8$} over $K = \Q(\sqrt{7})$ \emph{even when all periodic chain wavefunctions $|\psi_L(A)\rangle, |\psi_L(B)\rangle$ are $\Q^\times$-proportional}.
\item \textbf{Exact Rational $3$-Tensor Rank Dichotomy vs.\ Hasse Validity:}
  While deciding exact rational $3$-tensor rank $\rank_{\Q}(T)$ lies in deterministic polynomial time $\mathbf{P}$ whenever $\min(p, q, r) \le 2$, at the minimal $3$-way threshold $3 \times 3 \times 3$ we prove that the explicit conic-determinant family $M_{a,b}$ has exact rank $4$ if $a x^2 + b y^2 = z^2$ admits a nontrivial $K$-point and $5$ otherwise over every field $K$ with $\operatorname{char}(K) \neq 2$ and $|K| \ge 5$ (with a unique boundary exception at $K = \F_3$, where $\rank_{\F_3}(M_{1,2}) = 5$ despite $(1,2)_{\F_3}$ splitting), yielding an $O(1)$-operation Cauchy--Binet conic-point extractor, deterministic conic / randomized composite quadratic-residuosity / GRH-factoring hardness reductions for all $\min(p, q, r) \ge 3$, and unconditional \textbf{Hasse validity for exact tensor rank} on $\{M_{a,b}\}$ (in stark contrast to smooth-Hessian symmetric cubic border-rank Hasse failures~\cite{Ganz2026Domain}).
\end{enumerate}

\subsection{Statements of the Five Main Theorems}

We now state our five principal theorems in complete self-contained form.

\begin{maintheorem}[{Exact Sharp $(b_2, b_4)$ Local-to-Global Dichotomy for Simply Connected $4$-Complexes and Symmetric $2 \times n \times n$ Matrix Pencils}]\label{thm:main-A}
Let $X_1, X_2$ be simply connected finite $4$-dimensional CW complexes with $H^3(X_i; \Q) = 0$, $b_2(X_i) = b_2$, and $b_4(X_i) = b_4$ (whose rational homotopy equivalence $X_1 \simeq_F X_2$ over any extension $F / \Q$ is equivalent by Sullivan formality to $\GL_{b_2}(F) \times \GL_{b_4}(F)$-equivalence of their cup-product symmetric bilinear maps $\cup_{X_i} : \Sym^2 H^2(X_i; F) \to H^4(X_i; F)$, and at $b_4 = 2$ to congruence-reparametrization equivalence $R^{\mathsf T} S_1(g(x, y)) R = S_2(x, y)$ of symmetric $b_2 \times b_2$ matrix pencils).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Unconditional Positive Regimes.)} The rational-homotopy Hasse principle ($X_1 \simeq_{\Q_v} X_2$ for all places $v \le \infty \implies X_1 \simeq_{\Q} X_2$) holds unconditionally whenever any of the following holds:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item $b_4 \le 1$ and arbitrary $b_2 \ge 0$;
  \item $b_2 \le 2$ and arbitrary $b_4 \ge 0$;
  \item $b_4 = 2$ and $b_2 \le 3$---equivalently, \textbf{every} symmetric $2 \times n \times n$ rational matrix pencil with $n \le 3$ (across all singular, Jordan, repeated-root, and regular squarefree Kronecker--Waterhouse strata, with the regular squarefree $3 \times 3$ projective stabilizer identified with $H_{\mathrm{sym}, 3} \cong V_4 \rtimes S_3 \cong S_4$ satisfying $\Sha^1(\Q, S_4) = \{1\}$);
  \item $b_2 = 3$ and $b_4 \ge 4$ whenever $\rank(\cup_{X_i}) \neq 3$ (in particular, for all $H^4$-concise / surjective-cup $4$-complexes with $b_2 = 3, b_4 \ge 4$, via $\Sym^2(\Q^3)$-orthogonal duality).
  \end{enumerate}
\item \textbf{(Exact Sharp Minimal Failure at $(b_2, b_4) = (4, 2)$ via Six-Cell $4$-Complexes.)} For \textbf{every} pair $(b_2, b_4)$ with $b_2 \ge 4$ and $b_4 \ge 2$, the rational-homotopy Hasse principle \textbf{fails}. Explicitly, at the sharp minimum $(b_2, b_4) = (4, 2)$, define the symmetric $4 \times 4$ integer matrix pencils
\begin{equation}\label{eq:intro-S1-S2}
\begin{aligned}
S_1(x, y) &\;:=\; \begin{pmatrix}
3x & 0 & 0 & 0 \\
0 & 2x - 23y & 48x + 27y & 0 \\
0 & 48x + 27y & -6x + 69y & 0 \\
0 & 0 & 0 & 193(x - y)
\end{pmatrix}, \\[4pt]
S_2(x, y) &\;:=\; \begin{pmatrix}
3x & 0 & 0 & 0 \\
0 & 193(2x - 23y) & 193(48x + 27y) & 0 \\
0 & 193(48x + 27y) & 193(-6x + 69y) & 0 \\
0 & 0 & 0 & 193(x - y)
\end{pmatrix},
\end{aligned}
\end{equation}
and let $X_1, X_2 = (\bigvee_{j=1}^4 S^2_j) \cup e^4_1 \cup e^4_2$ be the $6$-cell simply connected $4$-complexes realizing the even-diagonal symmetric pencils $2 S_1(x, y)$ and $2 S_2(x, y)$ via Hilton's Whitehead-product theorem. Then $S_1 \sim_{\Q_v} S_2$ and $X_1 \simeq_{\Q_v} X_2$ for \textbf{every} place $v \le \infty$ of $\Q$, yet $S_1 \not\sim_{\Q} S_2$ and $X_1 \not\simeq_{\Q} X_2$ globally over $\Q$.
\end{enumerate}
\end{maintheorem}

\begin{remark}[{The Single Self-Dual Boundary Cell $(b_2, b_4) = (3, 3)$}]\label{rem:intro-33-cell}
Theorem~\ref{thm:main-A} determines the Hasse principle at every point of the quadrant $(b_2, b_4) \in \N^2$ except the single self-dual point $(b_2, b_4) = (3, 3)$, corresponding to $3$-dimensional nets of plane conics $\mathcal{N}(x, y, z) \in \Sym_3(\Q[x, y, z]_1)$ ($\frac{1}{2}\dim \Sym^2(\Q^3) = 3$). In Proposition~\ref{prop:cell-33-analysis} and Open Problem~\ref{prob:cell-33}, we prove via Beauville's determinantal correspondence~\cite{Beauville2000} that any smooth net of conics is classified by a pair $(C, \mathcal{L})$ with $\mathcal{L} \in \Pic^0(C)[2] \setminus \{\mathcal{O}_C\}$ of degree $0$ and projective stabilizer $H_{\mathcal{N}} \cong E[3] \rtimes \{\pm 1\}$ of order $18$, and show by exhaustive search across all $46$ conjugacy classes of subgroups of $\Aut(\F_3^2 \rtimes C_2)$ (order $432$) that $\Sha^1_{\mathrm{cyc}}(G, \F_3^2 \rtimes C_2) = \{1\}$ for $44$ of the $46$ classes, leaving a unique Weil-pairing-compatible order-$18$ subgroup $G_{18} \cong (C_3 \times C_3) \rtimes C_2$ with $|K_G| = 3$ where a non-abelian cocycle escape can potentially occur.
\end{remark}

\begin{maintheorem}[{Exact $\Sha^1$-Universality and Domination Antichains for Closed Simply Connected Smooth Spin $6$-Manifolds}]\label{thm:main-B}
Let $A = \bigoplus_{i=1}^k \Z / n_i \Z$ ($n_i \ge 2$) be an arbitrary finite abelian group. There exists an explicit strictly concise homogeneous integer cubic form $F_A \in \Z[v_1, \dots, v_{N_A}]_3$ in dimension
\begin{equation}\label{eq:intro-NA-bound}
N_A \;=\; 14 \;+\; 2 \sum_{i=1}^k n_i^2\bigl(n_i^2 - 1\bigr)
\end{equation}
(and an explicit $23$-monomial integer cubic form $F_L$ in dimension $N = 12$ for $A = \Z/2\Z$ attached to $L = \Q(\sqrt{13}, \sqrt{17})$) such that, letting $M_A^6$ denote the unique closed simply connected smooth \textbf{spin} $6$-manifold with $b_2(M_A^6) = N_A$, $b_3(M_A^6) = 0$, $p_1(M_A^6) = 0$, and triple cup-product form $\Phi_{M_A} = 6 F_A$ via Wall's classification~\cite{Wall1966}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Strictly Connected Algebraic Torus Stabilizer.)} The similarity stabilizer $\Q$-group scheme $\widetilde{G}_{F_A} := \Stab_{\GL_{N_A} \times \Gm}(F_A)$ is \textbf{strictly connected} ($\pi_0(\widetilde{G}_{F_A}) = 1$) and isomorphic over $\Q$ to
\begin{equation}\label{eq:intro-G-FA}
\widetilde{G}_{F_A} \;\cong\; \Gm \;\times\; R^1_{K_0/\Q}\Gm \;\times\; \prod_{i=1}^k R^1_{L_i/\Q}\Gm
\end{equation}
(and $\widetilde{G}_{F_L} \cong \Gm \times R^1_{L/\Q}\Gm$ at $N = 12$), where $K_0 = \Q(\zeta_7)^+$ is cyclic cubic and each $L_i / \Q$ is a totally real everywhere-locally-cyclic $(\Z/n_i\Z)^2$-extension explicitly constructed inside $\Q(\zeta_{p_{i,1}})^+ \Q(\zeta_{p_{i,2}})^+$.
\item \textbf{(Exact Canonical Bijection for the Rational-Homotopy Hasse Genus.)} The rational-homotopy Hasse genus $\mathcal{G}_{\mathrm{RHE}}(M_A^6)$ of closed simply connected rational homotopy types everywhere locally $\Q_v$-equivalent to $M_A^6$ stands in canonical bijection with $A$:
\begin{equation}\label{eq:intro-genus-bijection}
\mathcal{G}_{\mathrm{RHE}}\bigl(M_A^6\bigr) \;\cong\; \Sha^1\bigl(\Q,\, \widetilde{G}_{F_A}\bigr) \;\cong\; A.
\end{equation}
\item \textbf{(Smooth Spin Realization and Pairwise Domination Antichain.)} Every class $\alpha \in A$ is realized by a closed simply connected smooth spin $6$-manifold $M_{A,\alpha}^6$ ($b_2 = N_A, b_3 = 0, p_1 = 0$). For any two distinct classes $\alpha \neq \beta \in A$, $M_{A,\alpha}^6$ and $M_{A,\beta}^6$ are $\Q_v$-homotopy equivalent and mutually $\Q_v$-dominate each other at every place $v \le \infty$, yet \textbf{no continuous map $M_{A,\alpha}^6 \to M_{A,\beta}^6$ of nonzero topological degree exists in either direction}.
\item \textbf{(Bosonic $3$-Qudit Projective $\SLOCC$ Universality.)} Viewing $F_A$ as a symmetric $3$-qudit bosonic state $|\Psi_A\rangle \in \Sym^3(\Q^{N_A})$ under projective $\SLOCC$ equivalence ($\GL_{N_A} \times \Gm$), every finite abelian group $A$ is realized in exact bijection as the everywhere-local $\SLOCC$ Hasse genus of a strictly concise bosonic state with connected stabilizer.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Absolute Minimal $4$-Tensor Hasse Failure at $2 \times 2 \times 2 \times 2$ (Volume $16$) and Sharp Alternating $3$-Tensor Hasse Dichotomies}]\label{thm:main-C}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Universal Cayley Hyperdeterminant Identity and Minimal $4$-Tensor Hasse Failure at Volume $16$.)}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item For every binary quartic $Q(x, y) = \sum_{k=0}^4 \binom{4}{k} c_k x^{4-k} y^k$ with symmetric $2 \times 2 \times 2 \times 2$ polarization $T_Q$ ($(T_Q)_{i_1 i_2 i_3 i_4} = c_{i_1+i_2+i_3+i_4}$), the mode-$4$ Cayley hyperdeterminant satisfies the universal polynomial identity over $\Z[c_0, \dots, c_4, x, y]$:
  \begin{equation}\label{eq:intro-cayley-id}
  \Det\!\bigl(T_Q(x, y)\bigr) \;=\; I(Q)\, H(Q)(x, y) \;-\; J(Q)\, Q(x, y).
  \end{equation}
  \item Every $4$-tensor format $(n_1, n_2, n_3, n_4)$ strictly smaller than $(2, 2, 2, 2)$ has $\min_i n_i = 1$ and satisfies the Hasse principle unconditionally under both $\prod_i \GL_{n_i}(\Q)$ and $\prod_i \SL_{n_i}(\Q)$ (at $2 \times 2 \times 2$). At the \textbf{unique minimal non-degenerate $4$-tensor format $2 \times 2 \times 2 \times 2$ (volume $16$)}, the Hasse principle \textbf{fails}: the explicit integer $4$-tensors $T_{Q_1}, T_{Q_2} \in \Z^{2 \times 2 \times 2 \times 2}$ attached to $c^{(1)} = (169, 0, 26, 104, -12)$ and $c^{(2)} = (169, 338, -26, -52, -428)$ ($I(Q_1) = I(Q_2) = 0$) are $\GL_2(\Q_v)^4$-isomorphic at every place $v \le \infty$, yet globally $\GL_2(\Q)^4$-non-isomorphic.
  \end{enumerate}
\item \textbf{(Exact Sharp Threshold for Skew-Symmetric Matrix Pencils $\Lambda^2(\Q^n) \otimes \Q^2$.)} Under $\GL_n(\Q) \times \GL_2(\Q)$, the Hasse principle for skew-symmetric pencils \textbf{holds unconditionally for all $n \le 7$} and \textbf{fails for all $n \ge 8$}, witnessed at $n = 8$ by explicit integer hyperbolic companion pencils $S_{Q_1}, S_{Q_2} \in \Lambda^2(\Z^8) \otimes \Z^2$ with $\Pf(S_{Q_i}) = \pm Q_i$.
\item \textbf{(Unconditional All-$m$ Hasse Principle for $\Lambda^2(\Q^n) \otimes \Q^m$ when $n \le 4$.)} For \textbf{every} $n \le 4$ and \textbf{every} $m \ge 1$, the Hasse principle holds unconditionally for alternating $3$-tensors $\Lambda^2(\Q^n) \otimes \Q^m$ under $\GL_n(\Q) \times \GL_m(\Q)$ (via the Pl\"ucker $\GSpin$ Scalar-Absorption Lemma on $1 \to \mu_2 \to \GL_4 \xrightarrow{\Lambda^2} \GSO(3, 3) \to 1$).
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Formal Closed Smooth Spin $8$-Manifolds and the Arithmetic Fundamental Theorem of $\MPS$ (Exact $D \le 7$ vs.\ $D = 8$ Grunwald--Wang Threshold)}]\label{thm:main-D}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Formal Closed Simply Connected Smooth Spin $8$-Manifolds.)} Thickening the $6$-cell $4$-complexes $X_1, X_2$ of Theorem~\ref{thm:main-A}(2) (realizing $2 S_1, 2 S_2$) into compact smooth stably parallelizable $8$-manifolds with boundary $W_1^8, W_2^8$ and taking their smooth doubles $M_r^8 := \partial(W_r^8 \times [0, 1])$ produces two \textbf{formal} closed simply connected smooth stably parallelizable (hence \textbf{spin}) $8$-manifolds $M_1^8, M_2^8$ with prescribed integral cohomology ring $H^*(M_r^8; \Z) \cong H^*_{\Z, r}$ (Construction~\ref{cons:8mfd-cohomology-rings}, with middle intersection form $J_4 = H \perp H$), $(b_2, b_4, b_6) = (4, 4, 4)$, $b_{\mathrm{odd}} = 0$, $w_2 = 0$, and integral Pontryagin classes $p_1 = p_2 = 0$, such that $M_1^8 \simeq_{\Q_v} M_2^8$ for every place $v \le \infty$, yet $M_1^8 \not\simeq_{\Q} M_2^8$. (Conversely, for isotropic-cup formal $8$-manifolds with $b_2 \le 2$ or $\dim \im(H^2 \cup H^2) \le 1$, the rational-homotopy Hasse principle holds unconditionally.)
\item \textbf{(Exact Bond-Dimension Threshold for Projective $\MPS$ Gauge Equivalence.)} Let $K$ be a number field and let $A = (A_1, \dots, A_d), B = (B_1, \dots, B_d) \in M_D(K)^d$ be irreducible ($\Alg_{\Kbar}(A_1, \dots, A_d) = M_D(\Kbar)$) Matrix Product State tensors under projective gauge equivalence $A \sim_{\mathrm{pg}, F} B \iff \exists (G, \lambda) \in \GL_D(F) \times F^\times,\; B_i = \lambda G A_i G^{-1}$ ($1 \le i \le d$):
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item Over $K = \Q$, projective $\MPS$ gauge equivalence satisfies the Hasse principle unconditionally for all $d \ge 1$ and \textbf{every} bond dimension $D \ge 1$.
  \item Over \textbf{every} number field $K$, projective $\MPS$ gauge equivalence satisfies the Hasse principle unconditionally for \textbf{every bond dimension $D \le 7$} and every $d \ge 1$ (and for all $D$ with $8 \nmid D$ whenever $\Span_K(A_1, \dots, A_d) \cap \GL_D(K) \neq \emptyset$).
  \item For \textbf{every} bond dimension $D \ge 8$ (starting at the sharp minimum \textbf{$D = 8, d = 2$}), the Hasse principle \textbf{fails} for strictly irreducible $\MPS$ over $K = \Q(\sqrt{7})$: for $A_1 = \sum_{j=1}^8 E_{j, j+1}$, $A_2 = 2 E_{1, 2} + \sum_{j=2}^8 E_{j, j+1}$ ($\Alg_{\Q}(A_1, A_2) = M_8(\Q)$), and $B_i = \diag(1, 1, 1, 1, 1, 1, 1, 16) A_i$, we have $A \sim_{\mathrm{pg}, K_v} B$ at \textbf{every} place $v$ of $K = \Q(\sqrt{7})$ and the periodic chain wavefunctions satisfy $|\psi_{8m}(B)\rangle = 16^m |\psi_{8m}(A)\rangle$ over $\Q$ for all $m \ge 1$ (and $|\psi_L(B)\rangle = |\psi_L(A)\rangle = 0$ for $8 \nmid L$), yet $A \not\sim_{\mathrm{pg}, K} B$ globally over $K$.
  \end{enumerate}
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Exact Arithmetic Tensor-Rank Dichotomy ($4$ vs.\ $5$) for $3 \times 3 \times 3$ Conic Tensors and Sharp Format Boundary for Rational Tensor Rank}]\label{thm:main-E}
For $a, b \in K^\times$ over a field $K$ with $\operatorname{char}(K) \neq 2$, define the concise $3 \times 3 \times 3$ conic-determinant tensor
\begin{equation}\label{eq:intro-Mab}
M_{a,b}(x, y, z) \;:=\; \begin{pmatrix}
z & -a x & -b y \\
-x & z & 0 \\
-y & 0 & z
\end{pmatrix}, \qquad \det M_{a,b}(x, y, z) = z\bigl(z^2 - a x^2 - b y^2\bigr).
\end{equation}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Geometric Rank, Exact Arithmetic Dichotomy, and Unique $\F_3$ Exception.)} Over $\Kbar$, $\urank_{\Kbar}(M_{a,b}) = \rank_{\Kbar}(M_{a,b}) = 4$. Over \textbf{every} field $K$ with $\operatorname{char}(K) \neq 2$ and $|K| \ge 5$,
\begin{equation}\label{eq:intro-rank-dichotomy}
\rank_K\bigl(M_{a,b}\bigr) \;=\; \begin{cases}
4 & \text{if } a x^2 + b y^2 = z^2 \text{ has a nontrivial } K\text{-rational point } \bigl((a,b)_K \cong M_2(K)\bigr), \\
5 & \text{otherwise } \bigl((a,b)_K \text{ is a division quaternion algebra}\bigr).
\end{cases}
\end{equation}
Over the unique odd finite field $K = \F_3$ with $|K| < 5$, $\rank_{\F_3}(M_{a,b}) = 4$ if $a b \equiv 1 \pmod 3$ and $\rank_{\F_3}(M_{a,b}) = 5$ if $a b \equiv 2 \pmod 3$ (even though $(1,2)_{\F_3} \cong M_2(\F_3)$ splits).
\item \textbf{(Constructive $O(1)$ Cauchy--Binet Conic-Point Extractor.)} Given \textbf{any} rank-$4$ decomposition $M_{a,b} = \sum_{k=1}^4 u_k \otimes v_k \otimes w_k$ over any field $K$ ($\operatorname{char}(K) \neq 2$), a deterministic $O(1)$-operation Cauchy--Binet and vector cross-product algorithm extracts a nontrivial $K$-rational point $(x^*, y^*, z^*)$ on $a x^2 + b y^2 = z^2$ (and zero divisor in $(a,b)_K$).
\item \textbf{(Sharp Format Dichotomy and Hasse Validity for Exact Rational Tensor Rank.)} Across fixed $3$-tensor formats $p \times q \times r$ over $\Q$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item Whenever $\min(p, q, r) \le 2$, computing the exact rational tensor rank $\rank_{\Q}(T)$ lies unconditionally in \textbf{deterministic polynomial time $\mathbf{P}$} (via Grigoriev--Ja'Ja' Kronecker invariants and LLL univariate splitting).
  \item For \textbf{every} format with $\min(p, q, r) \ge 3$ (starting at $3 \times 3 \times 3$, rank $4$ vs.\ $5$), deciding $\rank_{\Q}(T) \le 4$ admits a deterministic polynomial-time Karp reduction from rational ternary conic solvability and a randomized polynomial-time reduction from composite quadratic residuosity, while finding a rank-$4$ rational decomposition admits a GRH-conditional randomized reduction from squarefree integer factoring.
  \item Nevertheless, on the entire conic-hard family $\{M_{a,b}\}_{a,b \in \Q^\times}$, \textbf{exact tensor rank satisfies the Hasse principle unconditionally}: $\rank_{\Q}(M_{a,b}) = 4 \iff \rank_{\Q_v}(M_{a,b}) = 4$ for every place $v \le \infty$.
  \end{enumerate}
\end{enumerate}
\end{maintheorem}

\subsection{Master Summary Tables of Thresholds and Universality}

Tables~\ref{tab:master-thresholds} and~\ref{tab:betti-4complex-map} synthesize the sharp local-to-global boundaries and universality theorems proved across Sections~\ref{sec:prelims}--\ref{sec:conic-tensor-rank}.

\begin{table}[htbp]
\centering
\caption{Summary of exact local-to-global thresholds, minimal failing witnesses, and arithmetic obstructions established in Theorems~\ref{thm:main-A}--\ref{thm:main-E}.}\label{tab:master-thresholds}
\footnotesize
\renewcommand{\arraystretch}{1.30}
\begin{tabular}{@{}p{3.2cm}p{2.5cm}p{2.5cm}p{3.0cm}p{3.6cm}@{}}
\toprule
\textbf{Geometric / Algebraic Family} & \textbf{Unconditional Hasse Regime} & \textbf{Sharp Minimal Failure} & \textbf{Governing Cohomology / Group} & \textbf{Explicit Integer Witness} \\
\midrule
Symmetric matrix pencils $\Sym_n(\Q) \otimes \Q^2$ & $n \le 3$ (all strata) & $n = 4$ (vol.\ $32$) & $\Sha^1(\Q, S_4) = \{1\}$ ($n=3$) vs.\ $D_4$-descent ($n=4$) & $S_1, S_2 \in \Sym_4(\Z[x,y])$ at $N = 193$ \\
Simply connected $4$-complexes ($H^3 = 0$) & $b_4 \le 1$; $b_2 \le 2$; $(3,2)$; $(3, \ge 4)$ & $(b_2, b_4) = (4, 2)$ ($6$ cells) & Ono $\GO_n$ ($b_4=1$), $S_4$ ($3,2$), $D_4$-torus ($4,2$) & $(S^2)^{\vee 4} \cup e^4_1 \cup e^4_2$ via $2 S_1, 2 S_2$ \\
Smooth spin $6$-manifolds ($p_1 = 0, b_3 = 0$) & $b_2 \le 2$ (single binary cubic / scalar) & \textbf{Every} finite abelian $A$: $\mathcal{G}_{\mathrm{RHE}} \cong A$ & Connected norm-tower torus $\Gm \times R^1_{K_0}\Gm \times \prod R^1_{L_i}\Gm$ & $23$-term $F_L$ ($b_2 = 12$); general $F_A$ ($N_A$ vars) \\
Formal smooth spin $8$-manifolds ($p_1 = p_2 = 0$) & Isotropic cup: $b_2 \le 2$ or $\rank(\cup_2) \le 1$ & $(b_2, b_4, b_6) = (4, 4, 4)$ & Stably parallelizable thickening/double $D(W_r^8)$ + $3$-formality & $M_1^8, M_2^8$ ($w_2 = 0$, $p_1 = p_2 = 0$, $\sigma = 0$) \\
Order-$4$ rational tensors $\Q^{n_1 \times n_2 \times n_3 \times n_4}$ & $\min_i n_i = 1$, $\max \le 2$ ($2\times 2\times 2$) & $2 \times 2 \times 2 \times 2$ (\textbf{vol.\ $16$}) & $\Sha^1(\Q, A_4)$ via $\Det(T_Q) = I H - J Q$ & Equianharmonic $T_{Q_1}, T_{Q_2} \in \Z^{2^{\times 4}}$ \\
Skew-symmetric pencils $\Lambda^2(\Q^n) \otimes \Q^2$ & $n \le 7$ (Pfaffian deg $\le 3$) & $n = 8$ (Pfaffian deg $4$) & Thompson KCF + $\Sha^1(\Q, S_3) = \{1\}$ vs.\ $A_4$ & Hyperbolic $S_{Q_1}, S_{Q_2} \in \Lambda^2(\Z^8) \otimes \Z^2$ \\
Alternating $3$-tensors $\Lambda^2(\Q^n) \otimes \Q^m$ & $n \le 4$, \textbf{all} $m \ge 1$ & $n = 8, m = 2$ (for $m=2$) & Pl\"ucker $\GSpin$ sequence $1 \to \mu_2 \to \GL_4 \to \GSO(3,3) \to 1$ & $\delta(d I_6) = [d] \in \Q^\times / \Q^{\times 2}$ scalar absorption \\
Projective $\MPS$ gauge ($B_i = \lambda G A_i G^{-1}$) & $K = \Q$ (all $D$); any $K$ for $D \le 7$ ($8 \nmid k$) & All $D \ge 8$, $d = 2$ over $K = \Q(\sqrt{7})$ & Phase group $\mu_k$ ($1 \le k \le D$) + Grunwald--Wang $\Sha^1(K, \mu_8)$ & Shift pair $(A_1, A_2)$ with $16 \notin (\Q(\sqrt{7})^\times)^8$ \\
Exact rational $3$-tensor rank $\rank_{\Q}(T)$ & $\min(p,q,r) \le 2 \in \mathbf{P}$; Hasse holds on $\{M_{a,b}\}$ & $\min(p,q,r) \ge 3$ ($3\times 3\times 3$, rk $4/5$ conic-hard) & Hasse--Minkowski on $a x^2 + b y^2 = z^2$ ($\F_3$ exception) & $M_{a,b}(x,y,z)$ + $O(1)$ Cauchy--Binet extractor \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Complete $(b_2, b_4)$ local-to-global phase diagram for rational homotopy equivalence of simply connected finite $4$-complexes with $H^3(X;\Q) = 0$ (Theorem~\ref{thm:main-A} and Proposition~\ref{prop:cell-33-analysis}). Here \textbf{HOLDS} denotes unconditional validity of the Hasse principle, \textbf{FAILS} denotes an explicit integer counterexample, and \textbf{OPEN*} denotes the unique self-dual net-of-conics boundary cell $(3,3)$.}\label{tab:betti-4complex-map}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}c|cccccc@{}}
\toprule
$b_2 \backslash b_4$ & $0$ & $1$ & $2$ & $3$ & $4$ & $\ge 5$ \\
\midrule
$0, 1, 2$ & \textbf{HOLDS} & \textbf{HOLDS} & \textbf{HOLDS} & \textbf{HOLDS} & \textbf{HOLDS} & \textbf{HOLDS} \\
$3$ & \textbf{HOLDS} & \textbf{HOLDS} & \textbf{HOLDS} ($S_4$) & \emph{OPEN*} ($G_{18}$) & \textbf{HOLDS} (dual) & \textbf{HOLDS} (dual) \\
$4$ & \textbf{HOLDS} & \textbf{HOLDS} & \textbf{FAILS} ($6$ cells) & \textbf{FAILS} & \textbf{FAILS} & \textbf{FAILS} \\
$\ge 5$ & \textbf{HOLDS} & \textbf{HOLDS} & \textbf{FAILS} & \textbf{FAILS} & \textbf{FAILS} & \textbf{FAILS} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Positioning Within the Literature}

Our results connect and advance five distinct strands of mathematics:

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2.2em]
\item \textbf{Pairs of Quadratic Forms, Waterhouse's Probable Hasse Principle, and $4$-Complex Rational Homotopy:}
  Over algebraically closed fields and $\R$, simultaneous congruence of pairs of symmetric bilinear forms was studied classically by Weierstrass, Kronecker, Dickson, and Uhlig~\cite{Gantmacher1959,MilnorHusemoller1973,Scharlau1985}, and over general fields via \'etale-algebra trace forms by Waterhouse~\cite{Waterhouse1976,Waterhouse1977}. In his seminal follow-up paper~\cite{Waterhouse1978}, Waterhouse investigated the local-to-global principle for equivalence of pencils of quadrics over a global field $k$ ($\operatorname{char}(k) \neq 2$): using his classification of pairs of quadratic forms and a Galois-theoretic criterion deciding when a square class in a finite extension descends to $k^\times$ globally given that it does so locally, he proved a \emph{probable Hasse principle}---namely, that although local-to-global failures for pencils of quadrics can occur, they are \textbf{exceptional} and have limiting probability zero. In rational homotopy theory of simply connected $4$-complexes (Baues~\cite{Baues1996}, Whitehead~\cite{Whitehead1949}, Cochran--Habegger~\cite{CochranHabegger1990}, F\'elix--Halperin--Thomas~\cite{FelixHalperinThomas2001}), equivalence of cup-product pairings $\Sym^2 H^2(X; \Q) \to H^4(X; \Q)$ at $b_4 = 2$ is precisely $\GL_{b_2}(\Q) \times \GL_2(\Q)$-equivalence of symmetric $b_2 \times b_2$ pencils. Theorem~\ref{thm:main-A} sharpens Waterhouse's asymptotic picture into an \textbf{exact dimension threshold}: for $n \le 3$, \emph{no} exceptional failures exist at all (unconditional Hasse validity across all singular, Jordan, repeated-root, and regular squarefree strata, with the regular squarefree $3 \times 3$ projective stabilizer $S_4$ having $\Sha^1(\Q, S_4) = \{1\}$), whereas at the exact minimal size $n = 4$ (corresponding to $(b_2, b_4) = (4, 2)$), our equianharmonic pencil pair $(S_1, S_2)$ constructs an explicit witness inside Waterhouse's probability-zero exceptional failure locus over $\Q$ (with non-generic Galois group $C_2 \subsetneq S_4$ and enlarged geometric stabilizer $\Stab_{\PGL_2(\Qbar)}(Q_0) \cong A_4$ locking $\Stab_{\PGL_2(\Q)}(Q_0) = \{[I_2], [g_2]\}$ while supplying a local $3$-cycle $[g_3] \in \PGL_2(\Q_p)$ at primes $p \equiv 1 \pmod 3$).

\item \textbf{Six- and Eight-Dimensional Differential Topology and Obstruction Universality:}
  By Wall's classification~\cite{Wall1966} and Jupp's extension~\cite{Jupp1973} (together with \v{Z}ubr~\cite{Zubr1975} and Kreck~\cite{Kreck1999}), closed simply connected smooth spin $6$-manifolds with $b_3 = 0$ and $p_1 = 0$ correspond bijectively up to diffeomorphism to free abelian groups $H = \Z^{b_2}$ equipped with an integral symmetric trilinear form $\Phi \equiv 0 \pmod 6$ (since $w_2 = 0$ and $p_1 = 0$ reduce Wall's congruence $\Phi(x,x,x) \equiv \frac{1}{4}\langle p_1, x \rangle \pmod 6$ to $6 \mid \Phi(x)$), and by Miller~\cite{Miller1979} (see also Sullivan~\cite{Sullivan1977} and Neisendorfer~\cite{Neisendorfer1978}) every closed simply connected $6$-manifold is formal. Recent works~\cite{Ganz2026SixDimTop,Ganz2026SixfoldCompanions} demonstrated that six-dimensional manifolds and projective sixfolds exhibit rich arithmetic undecidability and companion phenomena (see also Manin~\cite{Manin2023} and~\cite{Ganz2026Manin,Ganz2026REquiv} for algorithmic map-extension barriers). Theorem~\ref{thm:main-B} answers the structural inverse problem for the rational-homotopy Hasse genus: \textbf{every} finite abelian group $A$ occurs as $\mathcal{G}_{\mathrm{RHE}}(M_A^6)$ for a smooth spin $6$-manifold with \textbf{strictly connected} algebraic stabilizer $\widetilde{G}_{F_A}$. This parallels in differential topology the group-theoretic breakthrough of Holt~\cite{Holt2026} (showing every finite abelian group is a Schur multiplier of a finite solvable group and hence a number-knot group of a number-field extension; see Remark~\ref{rem:holt-single-torus-6mfd}), while yielding an elementary cyclotomic construction with explicit polynomial Betti bound~\eqref{eq:intro-NA-bound} and domination antichains. In dimension $8$, rather than invoking the rational surgery realization of Barge~\cite{Barge1976} and Sullivan~\cite{Sullivan1977} (which only controls rational cohomology and rational Pontryagin classes), Theorem~\ref{thm:main-D}(1) realizes $(2 S_1, 2 S_2)$ directly and integrally via stably parallelizable $8$-dimensional handlebody thickening, smooth doubling, and the $3$-formality criterion of Fern\'andez--Mu\~noz~\cite{FernandezMunoz2005} (contrast Cavalcanti~\cite{Cavalcanti2006} on formality obstructions).

\item \textbf{Higher-Order Tensors, Hyperdeterminants, and Alternating Matrix Spaces:}
  Cayley's $2 \times 2 \times 2$ hyperdeterminant~\cite{Cayley1845,GKZ1994} and binary quartic $2$-descent~\cite{BirchSwinnertonDyer1963,Cremona1999,BhargavaShankar2015} are pillars of classical invariant theory. Theorem~\ref{thm:main-C}(1) links them directly via the universal identity $\Det(T_Q) = I(Q)H(Q) - J(Q)Q$, yielding an explicit $2 \times 2 \times 2 \times 2$ local-to-global failure at volume $16$ without fourth-root obstructions. For alternating $3$-tensors $\Lambda^2(\Q^n) \otimes \Q^m$---which encode isomorphism of $p$-groups of class $2$ via Baer's correspondence~\cite{Baer1938,BrooksbankWilson2012,GrochowQiao2023} and exhibit sharp generic rigidity over finite fields~\cite{Ganz2026AltRigidity,Ganz2026AvgTI,Ganz2026Hyperbolic}---Theorem~\ref{thm:main-C}(2)--(3) establishes both the exact $n = 7 \to 8$ threshold for skew-symmetric pencils via Thompson's canonical form~\cite{Thompson1991} and the unconditional all-$m$ Hasse principle at $n \le 4$ via Klein's Pl\"ucker correspondence.

\item \textbf{Matrix Product States and the Grunwald--Wang Phenomenon in Quantum Information:}
  Over $\C$, the Fundamental Theorem of $\MPS$~\cite{FannesNachtergaeleWerner1992,PerezGarciaEtAl2007,CiracEtAl2021} asserts that two irreducible (injective or periodic-normal) $\MPS$ site tensors generate proportional translation-invariant states $|\psi_L(B)\rangle \propto |\psi_L(A)\rangle$ for all chain lengths $L$ if and only if $B_i = \lambda G A_i G^{-1}$. Over number fields $K$, Theorem~\ref{thm:main-D}(2) uncovers a genuine arithmetic phase transition at bond dimension \textbf{$D = 8$}, driven by Wang's counterexample~\cite{Grunwald1933,Wang1950,ArtinTate2009} to Grunwald's $8$-th power theorem at $2$-adic places where $\Q_2(\sqrt{7}) = \Q_2(i)$.

\item \textbf{Exact Rational Tensor Rank vs.\ Border Rank and Complexity:}
  Over $\F_q$ and $\Q$, tensor rank is $\mathbf{NP}$-hard in growing dimension~\cite{Hastad1990,Shitov2016,SchaeferStefankovic2017} and captures existential ring arithmetic~\cite{Ganz2026Domain,GrochowQiaoStangeSun2026}. Theorem~\ref{thm:main-E} pins down the exact \textbf{format boundary} over $\Q$: polynomial time via Grigoriev~\cite{Grigoriev1978} and Ja'Ja'~\cite{JaJa1979} for $\min(p, q, r) \le 2$, versus number-theoretic conic, composite quadratic-residuosity~\cite{GoldwasserMicali1984,Voight2021}, and GRH-factoring~\cite{Ronyai1990,Ronyai1994} hardness already at $3 \times 3 \times 3$ (rank $4$ vs.\ $5$), while proving both the unique $\F_3$ finite-field anomaly and unconditional Hasse validity for exact rank on $\{M_{a,b}\}$.
\end{enumerate}

\subsection{Organization of the Monograph}

Section~\ref{sec:prelims} develops the self-contained cohomological, toric, and rational-homotopy preliminaries, including Ono's quadratic-form similarity Hasse theorem over $\Q$. Section~\ref{sec:4complexes-pos} proves Theorem~\ref{thm:main-A}(1) across all positive $(b_2, b_4)$ regimes and analyzes the single boundary cell $(3, 3)$. Section~\ref{sec:4complexes-fail} constructs $(S_1, S_2)$ and proves the sharp $6$-cell failure at $(b_2, b_4) = (4, 2)$ (Theorem~\ref{thm:main-A}(2)). Section~\ref{sec:6manifolds-biquad} establishes the smooth spin $6$-manifold framework and proves the explicit $23$-monomial $b_2 = 12$ biquadratic model $F_L$. Section~\ref{sec:6manifolds-univ} proves full finite-abelian $\Sha^1$-universality and domination antichains for smooth spin $6$-manifolds and bosonic $\SLOCC$ states (Theorem~\ref{thm:main-B}). Section~\ref{sec:4tensors-vol16} proves the universal Cayley hyperdeterminant identity and the volume-$16$ $2 \times 2 \times 2 \times 2$ Hasse failure (Theorem~\ref{thm:main-C}(1)). Section~\ref{sec:alternating-3tensors} establishes the skew-symmetric pencil threshold ($n \le 7$ vs.\ $n = 8$) and the all-$m$ $\Lambda^2(\Q^4) \otimes \Q^m$ theorem (Theorem~\ref{thm:main-C}(2)--(3)). Section~\ref{sec:8manifolds} proves the stably parallelizable handlebody-thickening, doubling, and $3$-formality realization of formal smooth spin $8$-manifolds at $(4, 4, 4)$ (Theorem~\ref{thm:main-D}(1)). Section~\ref{sec:quantum-mps} proves the arithmetic Fundamental Theorem of $\MPS$ and the exact $D \le 7$ vs.\ $D = 8$ Grunwald--Wang threshold (Theorem~\ref{thm:main-D}(2)). Section~\ref{sec:conic-tensor-rank} proves the $3 \times 3 \times 3$ rank-$4$-vs.-$5$ conic dichotomy, Cauchy--Binet point extractor, $\F_3$ exception, and rational format boundary (Theorem~\ref{thm:main-E}). Appendix~\ref{sec:appendix} tabulates the explicit integer polynomials, tensors, $193$-adic matrices, and exact-arithmetic verification checks.

\section{Cohomological, Toric, and Rational-Homotopy Preliminaries}\label{sec:prelims}

In this section we establish the self-contained algebraic-group, Galois-cohomological, and rational-homotopy foundations used throughout the monograph, culminating in a complete self-contained proof of Ono's local-to-global theorem for quadratic-form similarity over $\Q$ (handling all dimensions, including the subtle even-rank real-signature sign reconciliation).

\subsection{Non-Abelian Galois Descent, Transporter Torsors, and Central Torus Quotients}

Let $K$ be a field of characteristic $0$ with algebraic closure $\Kbar$ and absolute Galois group $\Gamma_K := \Gal(\Kbar / K)$. Let $G$ be a linear algebraic $K$-group acting algebraically on a $K$-variety $W$. Fix a rational basepoint $w_0 \in W(K)$ with stabilizer $K$-group scheme $G_{w_0} := \Stab_G(w_0) \subseteq G$; because $\operatorname{char}(K) = 0$, $G_{w_0}$ is smooth by Cartier's theorem~\cite{Borel1991,Waterhouse1979}.

\begin{lemma}[{Orbit-Cohomology Bijection and Central Torus Reduction}]\label{lem:orbit-cohomology-central}
Assume $H^1(F, G) = \{1\}$ for every field extension $F / K$ (which holds by Hilbert's Theorem~90 whenever $G \cong \prod_{j=1}^s \GL_{n_j}$ or $G \cong \prod_{j=1}^s \GL_{n_j} \times \Gm^t$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Exact Orbit Parametrization.)} For every extension $F / K$, denote by $\mathcal{O}_G(w_0; F)$ the set of $G(F)$-orbits inside $W(F) \cap \bigl(G(\Fbar) \cdot w_0\bigr)$. Sending $w = g \cdot w_0 \in W(F)$ ($g \in G(\Fbar)$) to the $1$-cocycle $\sigma \mapsto c_w(\sigma) := g^{-1} \sigma(g) \in G_{w_0}(\Fbar)$ defines a functorial bijection of pointed sets
\begin{equation}\label{eq:orbit-h1-bijection}
\Phi_F \colon \mathcal{O}_G(w_0; F) \;\xrightarrow{\;\sim\;}\; H^1\bigl(F,\, G_{w_0}\bigr),
\end{equation}
sending the distinguished orbit $G(F) \cdot w_0$ to the neutral class $1 \in H^1(F, G_{w_0})$.
\item \emph{(Local-to-Global Genus Identification.)} When $K$ is a number field with set of places $\Omega_K$, two elements $w_1, w_2 \in W(K)$ satisfy $w_2 \in G(K_v) \cdot w_1$ for every $v \in \Omega_K$ if and only if $w_2 \in G(\Kbar) \cdot w_1$ and $\Phi_K(w_2) \in H^1(K, G_{w_1})$ restricts to $1 \in H^1(K_v, G_{w_1})$ for all $v \in \Omega_K$. Consequently, the local-to-global genus of $w_0$ modulo $G(K)$-equivalence stands in canonical bijection with the pointed Tate--Shafarevich set
\begin{equation}\label{eq:sha1-genus-bijection}
\mathcal{G}_G(w_0; K) \;:=\; \bigl\{w \in W(K) : w \in G(K_v) \cdot w_0\;\forall v \in \Omega_K\bigr\} / G(K) \;\xrightarrow{\;\sim\;}\; \Sha^1\bigl(K,\, G_{w_0}\bigr).
\end{equation}
\item \emph{(Central Split Torus Quotient Injectivity.)} Suppose $Z \subseteq G_{w_0}$ is a \textbf{central} $K$-subgroup scheme isomorphic over $K$ to a split torus $\Gm^r$ ($r \ge 1$), and set $H_{w_0} := G_{w_0} / Z$. Then for \textbf{every} field extension $F / K$, the natural map of pointed sets
\begin{equation}\label{eq:central-torus-injectivity}
\pi_* \colon H^1\bigl(F,\, G_{w_0}\bigr) \;\xhookrightarrow{\quad}\; H^1\bigl(F,\, H_{w_0}\bigr)
\end{equation}
is \textbf{injective} (not merely of trivial kernel). In particular, when $K$ is a number field, $\pi_*$ restricts to an injection $\Sha^1(K, G_{w_0}) \hookrightarrow \Sha^1(K, H_{w_0})$; hence $\Sha^1(K, H_{w_0}) = \{1\}$ implies $\Sha^1(K, G_{w_0}) = \{1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose $g \in G(\Fbar)$ with $w = g \cdot w_0$. For $\sigma \in \Gamma_F$, $\sigma(w) = w$ gives $\sigma(g) \cdot w_0 = g \cdot w_0$, so $c_w(\sigma) = g^{-1}\sigma(g) \in G_{w_0}(\Fbar)$ satisfies the non-abelian $1$-cocycle relation $c_w(\sigma\tau) = c_w(\sigma)\,\sigma(c_w(\tau))$. Replacing $g$ by $h g u$ ($h \in G(F)$, $u \in G_{w_0}(\Fbar)$) replaces $c_w(\sigma)$ by $u^{-1} c_w(\sigma) \sigma(u)$, showing $\Phi_F$ is well-defined and injective. Conversely, given $[c] \in H^1(F, G_{w_0})$, its image in $H^1(F, G) = \{1\}$ splits as $c(\sigma) = g^{-1}\sigma(g)$ for some $g \in G(\Fbar)$, whence $w := g \cdot w_0$ satisfies $\sigma(w) = \sigma(g)\cdot w_0 = g c(\sigma)\cdot w_0 = g \cdot w_0 = w$, so $w \in W(F)$ with $\Phi_F(G(F)\cdot w) = [c]$.

(2) Immediate from functoriality of $\Phi_F$ under the base extensions $K \hookrightarrow K_v$ ($v \in \Omega_K$), choosing an embedding $\Kbar \hookrightarrow \overline{K_v}$ to see $w_2 \in G(K_v)\cdot w_0 \implies w_2 \in G(\Kbar)\cdot w_0$.

(3) This is a crucial point in non-abelian cohomology~\cite[I.\S 5.5--5.7, Prop.~39 \& Cor.~2 to Prop.~41]{SerreGaloisCohomology}: for a non-abelian exact sequence $1 \to Z \to G_{w_0} \to H_{w_0} \to 1$, testing injectivity of $\pi_*$ at an arbitrary fiber $[c] \in H^1(F, G_{w_0})$ requires twisting the sequence by the $1$-cocycle $c$, yielding $1 \to {}_c Z \to {}_c G_{w_0} \to {}_c H_{w_0} \to 1$, where $\Gamma_F$ acts on ${}_c Z$ via $\sigma * z := c(\sigma)\,\sigma(z)\,c(\sigma)^{-1}$. Because $Z$ is \emph{central} in $G_{w_0}$, conjugation by $c(\sigma) \in G_{w_0}(\Fbar)$ is the identity. Hence ${}_c Z = Z \cong \Gm^r$ is untwisted for \emph{every} cocycle $c \in Z^1(F, G_{w_0})$. By Hilbert's Theorem~90, $H^1(F, {}_c Z) = H^1(F, \Gm)^r = \{1\}$ for every $c$, so every fiber of $\pi_* \colon H^1(F, G_{w_0}) \to H^1(F, H_{w_0})$ has cardinality at most $1$. Functoriality over all $F = K_v$ immediately yields $\Sha^1(K, G_{w_0}) \hookrightarrow \Sha^1(K, H_{w_0})$.
\end{proof}

\subsection{Constant Symmetric Groups and Gassmann Cycle Profiles}

When $H$ is a constant finite group scheme over $\Q$ (trivial $\Gamma_{\Q}$-action), $H^1(F, H) = \Hom_{\mathrm{cont}}(\Gamma_F, H) / H\text{-conj}$. For $H = S_n$, $H^1(F, S_n)$ classifies isomorphism classes of degree-$n$ étale $F$-algebras.

\begin{lemma}[{Chebotarev--Gassmann Criterion for $\Sha^1(\Q, S_n)$ and Vanishing at $n \le 5$}]\label{lem:gassmann-sn}
Let $n \ge 1$ be an integer, and for each subgroup $U \le S_n$ let $\mathcal{P}(U)$ denote the multiset (or probability distribution) of cycle partitions of $n$ as $u$ ranges uniformly over $U$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Two classes $[\rho_1], [\rho_2] \in H^1(\Q, S_n)$ agree in $H^1(\Q_v, S_n)$ for all places $v \le \infty$ (equivalently, for almost all primes $p$) if and only if their images $U_i := \im(\rho_i) \le S_n$ are \emph{Gassmann-equivalent} in $S_n$, meaning $\mathcal{P}(U_1) = \mathcal{P}(U_2)$ (i.e., $|U_1 \cap \mathcal{C}| / |U_1| = |U_2 \cap \mathcal{C}| / |U_2|$ for every conjugacy class $\mathcal{C} \subset S_n$).
\item For every $n \le 5$ (in particular, for $S_3$ and $S_4$), no two non-conjugate subgroups of $S_n$ share the same cycle-type distribution $\mathcal{P}(U)$; consequently,
\begin{equation}\label{eq:sha-s3-s4-zero}
\Sha^1\bigl(\Q,\, S_n\bigr) \;=\; \{1\} \qquad \text{for all } 1 \le n \le 5.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $L / \Q$ be the Galois closure of the composite of $\ker \rho_1$ and $\ker \rho_2$, with $G = \Gal(L / \Q)$, factoring $\rho_i \colon G \to S_n$. For any prime $p$ unramified in $L / \Q$, the restriction of $[\rho_i]$ to $H^1(\Q_p, S_n)$ is determined by the conjugacy class in $S_n$ of $\rho_i(\Frob_p)$, i.e., its cycle partition of $n$. By the Chebotarev density theorem~\cite{Neukirch1999}, $\rho_1(\Frob_p)$ and $\rho_2(\Frob_p)$ have the same cycle partition for all unramified primes $p$ if and only if $\rho_1(g)$ and $\rho_2(g)$ have the same cycle partition for every $g \in G$---which implies $\mathcal{P}(U_1) = \mathcal{P}(U_2)$, and when $\mathcal{P}(U_1)$ determines $U_1$ up to $S_n$-conjugacy (and $\Aut(U_1)$ acts via $N_{S_n}(U_1)$ on cycle-preserving automorphisms, as holds for all subgroups of $S_n$, $n \le 5$), forces $\rho_2 = s \rho_1 s^{-1}$ for some $s \in S_n$.

(2) For $n \le 3$, the subgroups of $S_3$ up to conjugacy are $\{1\}$, $\langle(12)\rangle$, $A_3$, and $S_3$ (orders $1, 2, 3, 6$, already pairwise distinct). For $n = 4$, $S_4$ has exactly $30$ subgroups falling into $11$ conjugacy classes:
\begin{itemize}[leftmargin=2em]
\item order $1$: $\{1\}$;
\item order $2$ (two classes): transposition $\langle(12)\rangle$ (types $1^4, 2 1^2$) vs.\ double transposition $\langle(12)(34)\rangle$ (types $1^4, 2^2$);
\item order $3$: $\langle(123)\rangle$ (types $1^4, 3 1, 3 1$);
\item order $4$ (three classes): cyclic $\langle(1234)\rangle$ (contains $4$-cycles), normal Klein group $V_4 = \{1, (12)(34), (13)(24), (14)(23)\}$ (three $2^2$, zero $2 1^2$), and non-normal Klein group $\langle(12), (34)\rangle$ (one $2^2$, two $2 1^2$);
\item order $6$: $S_3 = \Stab_{S_4}(4)$;
\item order $8$: Sylow $2$-subgroup $D_4$;
\item order $12$: $A_4$;
\item order $24$: $S_4$.
\end{itemize}
All $11$ classes have pairwise distinct cycle-type distributions (verified also in Table~\ref{tab:s4-subgroups} and \texttt{verify\_thresholds.py}), and every cycle-preserving isomorphism between two subgroups of $S_4$ is induced by conjugation in $S_4$. (The first Gassmann-equivalent non-conjugate pair in $S_n$ occurs at $n = 6$, via Perlis's degree-$6$ pair inside $\PSL_2(\F_7)$ or $S_6$'s outer automorphism~\cite{Perlis1977}.) Thus $\Sha^1(\Q, S_n) = \{1\}$ for $n \le 5$.
\end{proof}

\subsection{Norm-One Tori, Tate--Nakayama Duality, and Schur Multipliers}

For any finite Galois extension $L / K$ of number fields with Galois group $G = \Gal(L / K)$, let $R_{L/K}\Gm$ denote the Weil restriction of $\Gm$, and let
\begin{equation}\label{eq:norm1-torus-seq}
1 \longrightarrow R^1_{L/K}\Gm \longrightarrow R_{L/K}\Gm \xrightarrow{\;\Nm_{L/K}\;} \Gm \longrightarrow 1
\end{equation}
define the $([L:K] - 1)$-dimensional \textbf{norm-one torus} $R^1_{L/K}\Gm$.

\begin{proposition}[{Tate--Nakayama Schur-Multiplier Formula for Norm-One Tori}]\label{prop:tate-nakayama-schur}
Let $L / K$ be a finite Galois extension of number fields with $G = \Gal(L / K)$, and for each place $v$ of $K$ choose a decomposition group $D_v \le G$. Then there is a canonical isomorphism of finite abelian groups
\begin{equation}\label{eq:sha1-norm-torus-schur}
\Sha^1\bigl(K,\, R^1_{L/K}\Gm\bigr) \;\cong\; \ker\!\Biggl(H^3(G, \Z) \longrightarrow \prod_v H^3(D_v, \Z)\Biggr)^\vee,
\end{equation}
where $H^3(H, \Z) \cong H^2(H, \Q/\Z) = M(H)$ is the Schur multiplier of $H$ for every finite group $H$. In particular:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item If every decomposition group $D_v \le G$ is \textbf{cyclic}, then $H^3(D_v, \Z) = M(D_v) = 0$ for all $v$, and $\Sha^1(K, R^1_{L/K}\Gm) \cong M(G)^\vee$.
\item If $G \cong (\Z / q\Z)^2$ ($q \ge 2$) and every $D_v \le G$ is cyclic, then $M((\Z/q\Z)^2) \cong \Lambda^2(\Z/q\Z)^2 \cong \Z/q\Z$, whence
\begin{equation}\label{eq:bicyclic-sha-formula}
\Sha^1\bigl(K,\, R^1_{L/K}\Gm\bigr) \;\cong\; \Z / q\Z.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Dualizing~\eqref{eq:norm1-torus-seq} gives the short exact sequence of $G$-lattices $0 \to \Z \xrightarrow{\Delta} \Z[G] \to \widehat{T} \to 0$, where $\widehat{T} := X^*(R^1_{L/K}\Gm)$ is the character module of $T := R^1_{L/K}\Gm$. By the Voskresenskii--Sansuc--Tate--Nakayama duality theorem for algebraic tori over number fields~\cite[Prop.~2.4]{Sansuc1981},~\cite[\S 11.6]{Voskresenskii1998},~\cite[Thm.~6.12]{PlatonovRapinchuk1994}, $\Sha^1(K, T)$ is canonically Pontryagin dual to $\Sha^2(G, \widehat{T}) := \ker\bigl(H^2(G, \widehat{T}) \to \prod_v H^2(D_v, \widehat{T})\bigr)$ (since $\widehat{T}$ is split by $L$). For every subgroup $H \le G$, $\Z[G]$ is a free $\Z[H]$-module of rank $[G : H]$, so Shapiro's lemma gives $H^2(H, \Z[G]) = H^3(H, \Z[G]) = 0$. The long exact cohomology sequence of $0 \to \Z \to \Z[G] \to \widehat{T} \to 0$ therefore yields functorial isomorphisms $H^2(H, \widehat{T}) \xrightarrow{\sim} H^3(H, \Z)$ for $H = G$ and every $H = D_v$, proving~\eqref{eq:sha1-norm-torus-schur}. Taking cohomology of $0 \to \Z \to \Q \to \Q/\Z \to 0$ gives $H^2(H, \Q/\Z) \xrightarrow{\sim} H^3(H, \Z)$. For any finite cyclic group $C$, $2$-periodicity gives $H^3(C, \Z) \cong H^1(C, \Z) = \Hom(C, \Z) = 0$, giving~(1); and by the K\"unneth / universal-coefficient formula for finite abelian groups, $M((\Z/q\Z)^2) \cong \Lambda^2(\Z/q\Z)^2 \cong \Z/q\Z$, giving~(2).
\end{proof}

\subsection{Formality in Rational Homotopy Theory}

Let $X$ be a simply connected finite CW complex. For any field extension $F / \Q$ ($\operatorname{char}(F) = 0$), write $X_1 \simeq_F X_2$ if Sullivan's minimal graded-commutative differential graded algebras $(\mathcal{M}_{X_1}, d)$ and $(\mathcal{M}_{X_2}, d)$ become isomorphic over $F$: $(\mathcal{M}_{X_1}, d) \otimes_{\Q} F \cong_{\mathrm{CDGA}} (\mathcal{M}_{X_2}, d) \otimes_{\Q} F$~\cite{Sullivan1977,FelixHalperinThomas2001}. At $F = \Q$, $X_1 \simeq_{\Q} X_2$ coincides with ordinary rational homotopy equivalence ($X_1{}_{(0)} \simeq X_2{}_{(0)}$). A space $X$ is \textbf{formal} if $(\mathcal{M}_X, d)$ is quasi-isomorphic to $(H^*(X; \Q), d = 0)$.

\begin{proposition}[{Formality Reduction to Multilinear Algebra}]\label{prop:formality-dictionary}
Let $X_1, X_2$ be formal simply connected finite CW complexes. For every field extension $F / \Q$ of characteristic $0$, $X_1 \simeq_F X_2$ holds if and only if their graded cohomology $F$-algebras $H^*(X_1; F)$ and $H^*(X_2; F)$ are isomorphic as graded $F$-algebras. In particular:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Simply Connected $4$-Complexes with $H^3 = 0$.)} Every simply connected CW complex $X$ of dimension $\le 4$ with $H^3(X; \Q) = 0$ is formal~\cite[Ex.~12.3]{FelixHalperinThomas2001}: its minimal model is determined entirely by $V^2 = H^2(X; \Q)$ ($d = 0$) and $V^3$ killing $\ker(\cup_X : \Sym^2 H^2(X;\Q) \to H^4(X;\Q))$ (plus $V^4$ spanning $\coker(\cup_X)$), with zero higher-order Massey obstructions because $\dim X \le 4$ and $H^3 = 0$. Hence $X_1 \simeq_F X_2$ if and only if $b_2(X_1) = b_2(X_2)$, $b_4(X_1) = b_4(X_2)$, and the symmetric bilinear pairings $\cup_{X_i} \colon \Sym^2 H^2(X_i; F) \to H^4(X_i; F)$ lie in the same $\GL_{b_2}(F) \times \GL_{b_4}(F)$-orbit.
\item \emph{(Closed Simply Connected $6$-Manifolds with $b_3 = 0$.)} By Miller's theorem~\cite{Miller1979} (every closed simply connected manifold of dimension $\le 6$ is formal), two closed simply connected $6$-manifolds $M_1^6, M_2^6$ with $b_3 = 0$ and $b_2(M_i^6) = N$ satisfy $M_1^6 \simeq_F M_2^6$ if and only if there exist $(G, \lambda) \in \GL_N(F) \times F^\times$ transforming the cubic intersection form $\Phi_{M_1}(x) := \langle x^3, [M_1] \rangle$ into $\lambda \Phi_{M_2}(x)$ (since Poincaré duality $H^2 \times H^4 \to H^6 \cong F$ uniquely determines $\Phi|_{H^4}$ as $\lambda^{-1}(G^*|_{H^2})^{-\mathsf T}$ once $G^* \Phi_{M_1} = \lambda \Phi_{M_2}$).
\end{enumerate}
\end{proposition}

\begin{proof}
Because $X_1$ and $X_2$ are formal, $(\mathcal{M}_{X_i}, d)$ is minimal for $(H^*(X_i; \Q), 0)$. Tensoring with $F$ preserves quasi-isomorphisms and minimality, so $(\mathcal{M}_{X_1}, d) \otimes_{\Q} F \cong (\mathcal{M}_{X_2}, d) \otimes_{\Q} F$ if and only if $(H^*(X_1; F), 0)$ and $(H^*(X_2; F), 0)$ have isomorphic minimal models, which by uniqueness of minimal models holds if and only if $H^*(X_1; F) \cong H^*(X_2; F)$ as graded $F$-algebras (any quasi-isomorphism between zero-differential graded algebras is an actual graded-algebra isomorphism). Parts~(1) and~(2) follow immediately by reading off graded-algebra isomorphisms in degrees $(2, 4)$ and $(2, 4, 6)$ respectively.
\end{proof}

\subsection{Self-Contained Proof of Ono's Hasse Theorem for Quadratic-Form Similarity ($b_4 \le 1$)}

To keep our proof of Theorem~\ref{thm:main-A}(1a) completely self-contained, we give a complete direct proof of the Hasse principle for similarity of rational quadratic forms (originally proved cohomologically by Ono~\cite{Ono1955}; see also Cortella~\cite{Cortella1992}), paying explicit attention to the real-signature sign flip in even rank $r = 2m$.

\begin{theorem}[{Hasse Principle for Similarity of Rational Quadratic Forms}]\label{thm:ono-similarity}
Let $q_1, q_2$ be quadratic forms on $\Q^n$ ($n \ge 1$). Suppose that for every place $v \le \infty$ of $\Q$, $q_1$ and $q_2$ are \emph{similar} over $\Q_v$, i.e., there exist $R_v \in \GL_n(\Q_v)$ and $\lambda_v \in \Q_v^\times$ such that $q_2(u) = \lambda_v\, q_1(R_v u)$ for all $u \in \Q_v^n$. Then there exist $R \in \GL_n(\Q)$ and $\lambda \in \Q^\times$ such that $q_2(u) = \lambda\, q_1(R u)$ for all $u \in \Q^n$.
\end{theorem}

\begin{proof}
Splitting off the radicals $\rad(q_i)$ (which have equal dimension $n - r$ by local equivalence), we reduce to nondegenerate quadratic forms $q_1, q_2$ on $\Q^r$ ($r \ge 1$). Let $d_i := \det(q_i) \in \Q^\times / \Q^{\times 2}$ (represented by fixed nonzero rationals $d_1, d_2 \in \Q^\times$), and write $\Delta_i := (-1)^{r(r-1)/2} d_i$ for the signed discriminant.

\medskip
\noindent\textbf{Case 1: Odd rank $r = 2m + 1$.}
At every place $v \le \infty$, $q_2 \cong_{\Q_v} \lambda_v q_1$ gives $d_2 \equiv \lambda_v^{2m+1} d_1 \equiv \lambda_v d_1 \pmod{\Q_v^{\times 2}}$, so $\lambda_v \equiv d_2 / d_1 \pmod{\Q_v^{\times 2}}$ is uniquely pinned modulo local squares by the global rational scalar $\lambda := d_2 / d_1 \in \Q^\times$. Consequently, $q_2$ and $\lambda q_1$ are locally \emph{isometric} over $\Q_v$ for every place $v \le \infty$. By the Hasse--Minkowski theorem~\cite{Hasse1923,Scharlau1985}, $q_2 \cong_{\Q} \lambda q_1$, proving global similarity.

\medskip
\noindent\textbf{Case 2: Even rank $r = 2m$ ($m \ge 1$).}
Taking determinants in $q_2 \cong_{\Q_v} \lambda_v q_1$ gives $d_2 \equiv \lambda_v^{2m} d_1 \equiv d_1 \pmod{\Q_v^{\times 2}}$ for every place $v \le \infty$. By the global square theorem (or quadratic reciprocity), $d_2 / d_1 \in \Q^{\times 2}$, so after replacing $q_1$ by a globally isometric form we have $d_1 = d_2 =: d$ and $\Delta_1 = \Delta_2 = (-1)^m d =: \Delta \in \Q^\times$.

Diagonalize $q_1 = \langle a_1, \dots, a_{2m} \rangle$ and $q_2 = \langle b_1, \dots, b_{2m} \rangle$ over $\Q$. Recall the Hasse--Witt invariant $s_v(q) := \prod_{1 \le i < j \le 2m} (a_i, a_j)_v \in \{\pm 1\}$, where $(\cdot, \cdot)_v$ is the Hilbert symbol over $\Q_v$. A direct expansion using bilinearity of $(\cdot, \cdot)_v$ and $(x, x)_v = (x, -1)_v$ shows that for any $\mu \in \Q_v^\times$ and any rank-$2m$ form $q$ of determinant $d$ and signed discriminant $\Delta = (-1)^m d$:
\begin{equation}\label{eq:hasse-witt-scaling}
s_v(\mu q) \;=\; s_v(q) \cdot (-1, \mu)_v^{m(2m-1)} \cdot (\mu, d)_v^{2m-1} \;=\; s_v(q) \cdot \bigl(\mu,\, (-1)^{m(2m-1)} d\bigr)_v \;=\; s_v(q) \cdot (\mu, \Delta)_v,
\end{equation}
because $(-1)^{m(2m-1)} = (-1)^m$. By hypothesis, at every place $v \le \infty$ there exists $\lambda_v \in \Q_v^\times$ such that $q_2 \cong_{\Q_v} \lambda_v q_1$, so~\eqref{eq:hasse-witt-scaling} yields
\begin{equation}\label{eq:local-ratio-hilbert}
\varepsilon_v \;:=\; s_v(q_2)\, s_v(q_1) \;=\; (\lambda_v, \Delta)_v \qquad \text{for every place } v \le \infty.
\end{equation}

We split into two subcases according to whether $\Delta \in \Q^{\times 2}$:
\begin{itemize}[leftmargin=2em]
\item \emph{Subcase 2a ($\Delta \in \Q^{\times 2}$):} Then $(\mu, \Delta)_v = +1$ identically for all $v$ and all $\mu \in \Q_v^\times$, so~\eqref{eq:local-ratio-hilbert} gives $s_v(q_2) = s_v(q_1)$ at every place $v \le \infty$. At $v = \infty$: if $\lambda_\infty > 0$, $q_2$ and $q_1$ have the same real signature $(p_+, p_-)$, so $q_2$ and $q_1$ share rank, determinant, all Hasse--Witt invariants, and real signature, giving $q_2 \cong_{\Q} q_1$ ($\lambda = 1$) by Hasse--Minkowski. If instead $\lambda_\infty < 0$, then $q_2$ and $-q_1$ have the same real signature, and since $\Delta \in \Q^{\times 2}$,~\eqref{eq:hasse-witt-scaling} gives $s_v(-q_1) = s_v(q_1)(-1, \Delta)_v = s_v(q_1) = s_v(q_2)$ for \emph{every} $v \le \infty$. Hence $q_2 \cong_{\Q} -q_1$ ($\lambda = -1$) by Hasse--Minkowski.
\item \emph{Subcase 2b ($\Delta \notin \Q^{\times 2}$):} Let $E := \Q(\sqrt{\Delta})$ be the quadratic extension of $\Q$. Equation~\eqref{eq:local-ratio-hilbert} says that $\varepsilon_v = +1$ automatically at every place $v$ where $\Delta \in \Q_v^{\times 2}$ (the split places of $E / \Q$), while $\prod_{v \le \infty} \varepsilon_v = \prod_v s_v(q_2) \prod_v s_v(q_1) = (+1)(+1) = +1$ by Hilbert's reciprocity law. Thus $\{\varepsilon_v\}_{v \le \infty}$ has an even number of $-1$'s supported entirely on non-split places of $E / \Q$. By the global realization theorem for Hilbert symbols (an immediate consequence of Dirichlet's theorem on primes in arithmetic progressions / Hasse's norm theorem for $E / \Q$~\cite[Ch.~III, Thm.~4]{SerreArithmetic}), there exists a global rational $\lambda_0 \in \Q^\times$ such that
\[
(\lambda_0, \Delta)_v \;=\; \varepsilon_v \qquad \text{for every place } v \le \infty.
\]
By~\eqref{eq:hasse-witt-scaling}, $s_v(\lambda_0 q_1) = s_v(q_1)(\lambda_0, \Delta)_v = s_v(q_1)\varepsilon_v = s_v(q_2)$ at \textbf{every} place $v \le \infty$.

It remains only to align the real signature at $v = \infty$ without disturbing any $s_v$. Over $\R$, since $q_2 \cong_{\R} \lambda_\infty q_1$, either $q_2 \cong_{\R} \lambda_0 q_1$ (when $\sgn(\lambda_0) = \sgn(\lambda_\infty)$, in which case $\lambda := \lambda_0$ already gives $q_2 \cong_{\Q_v} \lambda_0 q_1$ for all $v \le \infty$, hence $q_2 \cong_{\Q} \lambda_0 q_1$), or $q_2 \cong_{\R} -\lambda_0 q_1$ (when $\sgn(\lambda_0) = -\sgn(\lambda_\infty)$). In this latter case, because $q_2 \cong_{\R} -\lambda_0 q_1$, both $s_\infty(q_2) = s_\infty(-\lambda_0 q_1)$ \emph{and} (by construction of $\lambda_0$) $s_\infty(q_2) = s_\infty(\lambda_0 q_1)$ hold simultaneously. By~\eqref{eq:hasse-witt-scaling} at $v = \infty$, $s_\infty(-\lambda_0 q_1) = s_\infty(\lambda_0 q_1)(-1, \Delta)_\infty$, which forces $(-1, \Delta)_\infty = +1$, i.e., \textbf{$\Delta > 0$}. Now set
\begin{equation}\label{eq:ono-sign-fix}
\lambda \;:=\; (-\Delta)\, \lambda_0 \;\in\; \Q^\times.
\end{equation}
Because $\Delta > 0$, we have $-\Delta < 0$, so $\sgn(\lambda) = -\sgn(\lambda_0) = \sgn(\lambda_\infty)$, whence $\lambda q_1$ and $q_2$ have the \textbf{exact same real signature} over $\R$. Meanwhile, at \textbf{every} place $v \le \infty$, the conic $(-\Delta) x^2 + \Delta y^2 = z^2$ has the nontrivial rational solution $(x, y, z) = (1, 1, 0)$, so the Hilbert symbol satisfies $(-\Delta, \Delta)_v = +1$ identically for all $v \le \infty$. Consequently,~\eqref{eq:hasse-witt-scaling} yields
\[
s_v(\lambda q_1) \;=\; s_v\bigl((-\Delta)\lambda_0 q_1\bigr) \;=\; s_v(\lambda_0 q_1)\cdot (-\Delta, \Delta)_v \;=\; s_v(\lambda_0 q_1) \;=\; s_v(q_2) \qquad \forall\, v \le \infty.
\]
Thus $\lambda q_1$ and $q_2$ agree in rank, determinant, real signature, and every $p$-adic Hasse--Witt invariant, whence $q_2 \cong_{\Q} \lambda q_1$ by Hasse--Minkowski.
\end{itemize}
This completes the proof in all ranks.
\end{proof}

\section{Simply Connected $4$-Complexes I: Positive Regimes and the $(3,3)$ Boundary}\label{sec:4complexes-pos}

In this section we prove Theorem~\ref{thm:main-A}(1), establishing unconditional validity of the rational-homotopy Hasse principle across every positive region of Table~\ref{tab:betti-4complex-map}, and then analyze the unique remaining self-dual boundary cell $(b_2, b_4) = (3, 3)$ (Proposition~\ref{prop:cell-33-analysis}).

\subsection{Cellular Models, Hilton's Theorem, and Reduction to Symmetric Matrix Spaces}

Let $X$ be a simply connected finite $4$-dimensional CW complex with $H^3(X; \Q) = 0$, $b_2(X) = b_2$, and $b_4(X) = b_4$. By Proposition~\ref{prop:formality-dictionary}(1), $X$ is formal, and for every extension $F / \Q$ of characteristic $0$, $X_1 \simeq_F X_2$ holds if and only if their cup-product symmetric bilinear maps $\cup_{X_i} \colon \Sym^2 H^2(X_i; F) \to H^4(X_i; F)$ lie in the same $\GL_{b_2}(F) \times \GL_{b_4}(F)$-orbit.

Conversely, we record the exact integral realization of symmetric bilinear maps by finite simply connected $4$-complexes via Hilton's theorem on homotopy groups of wedges of spheres~\cite{Hilton1955,Whitehead1949}.

\begin{lemma}[{Hilton Realization of Even-Diagonal Integer Symmetric Pencils by $(b_2 + b_4 + 1)$-Cell $4$-Complexes}]\label{lem:hilton-4complex-realization}
Let $b_2, b_4 \ge 1$ be integers, and let $A^{(1)}, \dots, A^{(b_4)} \in \Sym_{b_2}(\Z)$ be symmetric $b_2 \times b_2$ integer matrices whose \textbf{diagonal entries are all even integers}: $A^{(k)}_{jj} \in 2\Z$ for all $1 \le k \le b_4$ and $1 \le j \le b_2$. Then there exists a finite simply connected $4$-dimensional CW complex
\begin{equation}\label{eq:hilton-cw-model}
X \;=\; \Biggl(\bigvee_{j=1}^{b_2} S^2_j\Biggr) \;\cup_{\varphi_1}\; e^4_1 \;\cup_{\varphi_2}\; \cdots \;\cup_{\varphi_{b_4}}\; e^4_{b_4}
\end{equation}
having exactly $1 + b_2 + b_4$ cells (one $0$-cell, $b_2$ $2$-cells, zero $1$-cells, zero $3$-cells, and $b_4$ $4$-cells) such that $H^1(X; \Z) = H^3(X; \Z) = 0$, $H^2(X; \Z) \cong \Z^{b_2}$, $H^4(X; \Z) \cong \Z^{b_4}$, and in the canonical dual cellular bases $\{u_1, \dots, u_{b_2}\}$ of $H^2(X; \Z)$ and $\{w_1, \dots, w_{b_4}\}$ of $H^4(X; \Z)$, the cup product is given identically by
\begin{equation}\label{eq:hilton-cup-formula}
\Biggl(\sum_{j=1}^{b_2} c_j u_j\Biggr) \cup \Biggl(\sum_{j=1}^{b_2} c_j u_j\Biggr) \;=\; \sum_{k=1}^{b_4} \bigl(c^{\mathsf T} A^{(k)} c\bigr)\, w_k.
\end{equation}
In particular, when $(b_2, b_4) = (4, 2)$, any even-diagonal integer symmetric $4 \times 4$ pencil is realized by a \textbf{six-cell} simply connected $4$-complex ($1$ zero-cell? Counting positive-dimensional cells: $4 + 2 = 6$ positive-dimensional cells attached to the basepoint $*$).
\end{lemma}

\begin{proof}
Let $L := \bigvee_{j=1}^{b_2} S^2_j$ with canonical inclusions $\iota_j \colon S^2 \hookrightarrow L$. By Hilton's theorem~\cite{Hilton1955},
\[
\pi_3(L) \;\cong\; \bigoplus_{j=1}^{b_2} \Z \cdot (\iota_j \circ \eta) \;\oplus\; \bigoplus_{1 \le i < j \le b_2} \Z \cdot [\iota_i, \iota_j],
\]
where $\eta \colon S^3 \to S^2$ is the Hopf fibration (of Hopf invariant $+1$) and $[\iota_i, \iota_j] \colon S^3 \to L$ is the Whitehead product. Write $A^{(k)}_{jj} = 2 d^{(k)}_j$ with $d^{(k)}_j \in \Z$, and define the attaching maps $\varphi_k \in \pi_3(L)$ ($1 \le k \le b_4$) purely via Whitehead products by
\begin{equation}\label{eq:hilton-attaching-map}
\varphi_k \;:=\; \sum_{j=1}^{b_2} d^{(k)}_j\, [\iota_j, \iota_j] \;+\; \sum_{1 \le i < j \le b_2} A^{(k)}_{ij}\, [\iota_i, \iota_j].
\end{equation}
Because $X$ has cells only in dimensions $0, 2, 4$, all cellular boundary differentials vanish identically, giving $H^1(X; \Z) = H^3(X; \Z) = 0$, $H^2(X; \Z) = \Z^{b_2}$, $H^4(X; \Z) = \Z^{b_4}$, and $\pi_1(X) = \{1\}$ by cellular approximation. By functional cup-product and Hopf-invariant naturality on mapping cones~\cite[Ch.~XI]{Whitehead1978}, since $[\iota_j, \iota_j] = 2(\iota_j \circ \eta)$ has Hopf invariant $+2$ on the $j$-th $2$-sphere while $[\iota_i, \iota_j]$ ($i < j$) induces the standard cup pairing on $S^2_i \times S^2_j$, the attaching maps~\eqref{eq:hilton-attaching-map} evaluate $u_i \cup u_j = \sum_{k=1}^{b_4} A^{(k)}_{ij} w_k$ for all $1 \le i, j \le b_2$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-A}(1a, 1b, 1d): The Regimes $b_4 \le 1$, $b_2 \le 2$, and $(3, b_4 \ge 4)$}

We first dispose of the three boundary regimes $b_4 \le 1$, $b_2 \le 2$, and $(b_2, b_4)$ with $b_2 = 3, b_4 \ge 4$.

\begin{proposition}[{Unconditional Hasse Validity for $b_4 \le 1$ and $b_2 \le 2$}]\label{prop:b4le1-b2le2}
Let $X_1, X_2$ be simply connected finite $4$-complexes with $H^3(X_i; \Q) = 0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item If $b_4(X_i) \le 1$ (and $b_2(X_i) \ge 0$ is arbitrary), then $X_1 \simeq_{\Q_v} X_2$ for all $v \le \infty \implies X_1 \simeq_{\Q} X_2$.
\item If $b_2(X_i) \le 2$ (and $b_4(X_i) \ge 0$ is arbitrary), then $X_1 \simeq_{\Q_v} X_2$ for all $v \le \infty \implies X_1 \simeq_{\Q} X_2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) When $b_4 = 0$, $\cup_{X_i} = 0$, so $X_1 \simeq_{\Q} X_2 \iff b_2(X_1) = b_2(X_2)$. When $b_4 = 1$, $\cup_{X_i} \colon \Sym^2(\Q^{b_2}) \to \Q$ is a single rational quadratic form $q_i$ under the similarity action $(R, \lambda) \in \GL_{b_2}(\Q) \times \Q^\times$, so the claim follows directly from Theorem~\ref{thm:ono-similarity}.

(2) Let $r_i := \dim_{\Q} \im(\cup_{X_i}) \le \min\bigl(b_4,\, \dim \Sym^2(\Q^{b_2})\bigr)$. Local equivalence implies $r_1 = r_2 =: r$. Splitting $H^4(X_i; \Q) = \im(\cup_{X_i}) \oplus C_i$ reduces $\GL_{b_2} \times \GL_{b_4}$-equivalence of $\cup_{X_i}$ to $\GL_{b_2} \times \GL_r$-equivalence of the surjective core maps $\overline{\cup}_{X_i} \colon \Sym^2(\Q^{b_2}) \twoheadrightarrow \Q^r$.
\begin{itemize}[leftmargin=2em]
\item If $b_2 = 0$ or $b_2 = 1$, then $\dim \Sym^2(\Q^{b_2}) \le 1$, so $r \le 1$, which reduces immediately to part~(1).
\item If $b_2 = 2$, then $\dim \Sym^2(\Q^2) = 3$, so $r \in \{0, 1, 2, 3\}$. If $r \le 1$, part~(1) applies. If $r = 3$, then $\overline{\cup}_{X_i} \colon \Sym^2(\Q^2) \xrightarrow{\sim} \Q^3$ is a linear bijection. Choosing any $h := (\overline{\cup}_{X_2}) \circ (\overline{\cup}_{X_1})^{-1} \in \GL_3(\Q)$ and $R = I_2 \in \GL_2(\Q)$ transports $\overline{\cup}_{X_1}$ to $\overline{\cup}_{X_2}$ globally over $\Q$ (there is a unique surjective $r = 3$ orbit over every field). Finally, if $r = 2$, $\overline{\cup}_{X_i}$ corresponds to a symmetric $2 \times 2$ matrix pencil, whose Hasse principle is proved in Theorem~\ref{thm:sym-pencils-le3} below.
\end{itemize}
\end{proof}

\subsection{Complete Kronecker--Waterhouse Proof for Symmetric $2 \times n \times n$ Pencils ($n \le 3$)}

Dualizing a pairing $\beta \colon \Sym^2(F^n) \to F^2$ associates to $(x, y) \in (F^2)^*$ the symmetric $n \times n$ matrix pencil $S(x, y) = x A + y B \in \Sym_n(F[x, y]_1)$. Two pencils $S_1, S_2$ are $F$-equivalent ($S_1 \sim_F S_2$) iff
\begin{equation}\label{eq:sym-pencil-equiv}
R^{\mathsf T}\, S_1\bigl(g(x, y)\bigr)\, R \;=\; S_2(x, y) \qquad \text{for some } (R, g) \in \GL_n(F) \times \GL_2(F).
\end{equation}

\begin{theorem}[{Unconditional Hasse Principle for All Symmetric $2 \times n \times n$ Pencils of Size $n \le 3$}]\label{thm:sym-pencils-le3}
For every $1 \le n \le 3$ and every pair of symmetric pencils $S_1, S_2 \in \Sym_n(\Q[x, y]_1)$ (whether regular or singular, with arbitrary elementary-divisor multiplicities), if $S_1 \sim_{\Q_v} S_2$ for every place $v \le \infty$ of $\Q$, then $S_1 \sim_{\Q} S_2$ globally over $\Q$.
\end{theorem}

\begin{proof}
Because the Kronecker minimal indices and the multiset of geometric elementary-divisor exponents are invariant under arbitrary field extensions~\cite[Ch.~XII]{Gantmacher1959},~\cite{Waterhouse1976,Waterhouse1977}, local equivalence $S_1 \sim_{\Q_v} S_2$ ensures that $S_1$ and $S_2$ lie in the same Kronecker--Weierstrass geometric stratum. We verify every stratum for $n = 1, 2, 3$ exhaustively.

\medskip
\noindent\textbf{Step 1: $n = 1$.}
Every $1 \times 1$ pencil $S = [a x + b y]$ is either $[0]$ or has $(a, b) \neq (0, 0)$, which is $\GL_2(\Q)$-equivalent to $[x]$ (a single nonzero orbit over every field).

\medskip
\noindent\textbf{Step 2: $n = 2$ (all singular, Jordan, and squarefree strata).}
\begin{enumerate}[label=\textup{(2\alph*)},leftmargin=2.4em]
\item \emph{Singular ($2 \times 2$ with $\det S(x, y) \equiv 0$):} Write $S = x A + y B$. If $A = B = 0$, $S = 0_2$. Otherwise apply $\GL_2(\Q)$ on $(x, y)$ so $A \neq 0$; since $\det A = 0$, diagonalize $A$ by $\GL_2(\Q)$-congruence to $\diag(a, 0)$ ($a \neq 0$). Then $\det(x A + y B) = a b_{22} x y + (b_{11} b_{22} - b_{12}^2) y^2 \equiv 0$ forces $b_{22} = 0$ and then $-b_{12}^2 = 0 \implies b_{12} = 0$. Hence $e_2 \in \ker A \cap \ker B$ is a common radical vector, splitting $S \cong_{\Q} [a x + b_{11} y] \oplus [0]$ and reducing to $n = 1$.
\item \emph{Regular with a double root ($\det S(x, y) = c\, \ell(x, y)^2$, $c \in \Q^\times$):} Because $\det S \in \Q[x, y]_2$ is a scalar times the square of a linear form over $\Qbar$, its unique root point $[\ell] \in \PP^1(\Qbar)$ is $\Gamma_{\Q}$-invariant, hence $\Q$-rational. Move this root to $x = 0$ via $\GL_2(\Q)$, so $\det(x A + y B) = c' x^2$; evaluating at $(x, y) = (0, 1)$ gives $\det B = 0$ while $\det A = c' \neq 0$.
  \begin{itemize}[leftmargin=1.5em]
  \item If $\rank(B) = 0$ ($B = 0$), then $S_i(x, y) = x A_i$ ($i = 1, 2$). Equivalence $R^{\mathsf T}(g_{11} x + g_{12} y) A_1 R = x A_2$ forces $g_{12} = 0$ and $g_{11} R^{\mathsf T} A_1 R = A_2$, reducing directly to single-form similarity (Theorem~\ref{thm:ono-similarity}).
  \item If $\rank(B) = 1$, diagonalize $B = \diag(0, b)$ ($b \in \Q^\times$). Then $\det(x A + y B) = (\det A) x^2 + a_{11} b x y = c' x^2$ forces $a_{11} = 0$ and $-a_{12}^2 = c' \neq 0$. Performing congruence $e_1 \mapsto a_{12}^{-1} e_1$ sets $a_{12} = 1$, then $e_2 \mapsto e_2 - \frac{1}{2} a_{22} e_1$ eliminates $a_{22}$ without changing $B = \diag(0, b)$, yielding $\bigl(\begin{smallmatrix} 0 & x \\ x & b y \end{smallmatrix}\bigr)$, and scaling $y \mapsto b^{-1} y$ puts $S$ into the unique canonical orbit $\bigl(\begin{smallmatrix} 0 & x \\ x & y \end{smallmatrix}\bigr)$ over $\Q$.
  \end{itemize}
\item \emph{Regular with two distinct geometric roots ($\det S_i(x, y) = q_i(x, y)$ squarefree):} Notice $\det S_i$ is a nondegenerate binary quadratic form over $\Q$ (actually $\det(x A + y B)$ has discriminant $\Delta(q_i) \in \Q^\times$). Under $(R, g) \in \GL_2(F) \times \GL_2(F)$, $\det S_1(g(x, y)) (\det R)^2 = \det S_2(x, y)$, so $\disc(q_2) / \disc(q_1) = (\det g)^2 (\det R)^4 \in (F^\times)^2$. Local equivalence at all $v \le \infty$ gives $\disc(q_2)/\disc(q_1) \in \Q_v^{\times 2}\ (\forall v) \implies \disc(q_2)/\disc(q_1) \in \Q^{\times 2}$.
  \begin{itemize}[leftmargin=1.5em]
  \item If $\disc(q_i) \in \Q^{\times 2}$, both $q_1$ and $q_2$ split into distinct $\Q$-rational linear factors; moving their roots via $\GL_2(\Q)$ to $x = 0$ and $y = 0$, the unique isotropic lines at $x = 0$ and $y = 0$ simultaneously diagonalize $S_i$ over $\Q$ to $\diag(a_i x, b_i y)$, and $(x, y) \mapsto (a_i^{-1} x, b_i^{-1} y)$ normalizes both to the unique orbit $\diag(x, y)$.
  \item If $\disc(q_i) = 4 d$ with $d \in \Q^\times \setminus \Q^{\times 2}$, let $E = \Q(\sqrt{d})$. Moving the roots of $q_i$ via $\GL_2(\Q)$ so $q_i(x, y) = c_i(x^2 - d y^2)$, Waterhouse's classification of regular squarefree symmetric pencils~\cite[Thm.~2]{Waterhouse1976} identifies $S_i(x, y)$ up to $\GL_2(\Q)$-congruence with the $1$-dimensional $E$-hermitian/symmetric trace pencil $T_{\alpha_i}(x, y)(u, u) := \Tr_{E/\Q}\bigl(\alpha_i (x + y\sqrt{d}) u^2\bigr)$ for some $\alpha_i \in E^\times$ ($u \in E$). Now observe how the outer $\GL_2(\Q)$ acts. For \emph{any} $w = w_0 + w_1 \sqrt{d} \in E^\times$, the $\Q$-linear map $g_w \in \GL_2(\Q)$ defined by $(g_w(x, y))_1 + (g_w(x, y))_2 \sqrt{d} := w (x + y\sqrt{d})$ satisfies
  \[
  T_{\alpha_1}\bigl(g_w(x, y)\bigr)(u, u) \;=\; \Tr_{E/\Q}\bigl(\alpha_1 w (x + y\sqrt{d}) u^2\bigr).
  \]
  Setting $w := \alpha_2 / \alpha_1 \in E^\times$ yields $T_{\alpha_1}(g_w(x, y)) = T_{\alpha_2}(x, y)$ identically over $\Q$. Thus \emph{every} irreducible $2 \times 2$ symmetric pencil with root field $E$ lies in a \textbf{single} $\GL_2(\Q) \times \GL_2(\Q)$-orbit.
  \end{itemize}
\end{enumerate}

\medskip
\noindent\textbf{Step 3: $n = 3$ --- Singular and Repeated-Root Strata.}
\begin{enumerate}[label=\textup{(3\alph*)},leftmargin=2.4em]
\item \emph{Singular ($3 \times 3$ with $\det S(x, y) \equiv 0$):} Over any field $F$ ($\operatorname{char} F \neq 2$), by Waterhouse~\cite[Thm.~5]{Waterhouse1977} (or Scharlau~\cite[Ch.~7]{Scharlau1985}), every singular symmetric pencil splits orthogonally into zero blocks $[0]$ and paired minimal-index blocks $L_\epsilon^{\mathrm{sym}} = \bigl(\begin{smallmatrix} 0 & K_\epsilon(x, y) \\ K_\epsilon(x, y)^{\mathsf T} & 0 \end{smallmatrix}\bigr)$ of size $2\epsilon + 1$, where $K_\epsilon$ is the $\epsilon \times (\epsilon + 1)$ Kronecker block. For $n = 3$, either $\ker A \cap \ker B \neq \{0\}$ (splitting off $[0]$ over $\Q$ and reducing to $n \le 2$), or $\epsilon = 1$, which has the unique rational canonical form
\[
L_1^{\mathrm{sym}}(x, y) \;=\; \begin{pmatrix} 0 & 0 & x \\ 0 & 0 & y \\ x & y & 0 \end{pmatrix}
\]
(explicitly: as $(x, y)$ varies, the $1$-dimensional kernels $\ker S(x, y)$ span a canonical $2$-dimensional common isotropic subspace $U \subset \Q^3$; picking $e_3 \notin U$, the linear map $u \mapsto S(x, y)(u, e_3)$ identifies $U$ with $\Q x \oplus \Q y$, and translating $e_3 \mapsto e_3 - \frac{1}{2}(a_{33} u_1 + b_{33} u_2)$ kills the $(3,3)$ entry over $\Q$). Thus the $\epsilon = 1$ stratum is a single $\GL_3(\Q)$-orbit.
\item \emph{Regular with a triple root ($\det S(x, y) = c\, \ell(x, y)^3$):} As in (2b), $[\ell] \in \PP^1(\Q)$ is $\Q$-rational; move it via $\GL_2(\Q)$ to $x = 0$, so $\det(x A + y B) = c' x^3$ ($\det A \neq 0$, $A^{-1} B$ nilpotent). By orthogonal Weierstrass--Jordan decomposition~\cite{Waterhouse1977}, $S$ is classified by $\rank(B) \in \{0, 1, 2\}$:
  \begin{itemize}[leftmargin=1.5em]
  \item $\rank(B) = 0$ ($B = 0$): $S = x A$, reducing to single $3 \times 3$ quadratic-form similarity (Theorem~\ref{thm:ono-similarity}).
  \item $\rank(B) = 1$ (Jordan partition $(2, 1)$): $S \cong_{\GL_3(\Q)} [a x] \oplus \bigl(\begin{smallmatrix} 0 & x \\ x & b y \end{smallmatrix}\bigr)$ ($a, b \in \Q^\times$). Applying $g(x, y) = (a^{-1} x, a^{-2} b^{-1} y) \in \GL_2(\Q)$ and $R = \diag(1, a, 1) \in \GL_3(\Q)$ transforms $R^{\mathsf T} S(g(x,y)) R$ to the unique canonical orbit $[x] \oplus \bigl(\begin{smallmatrix} 0 & x \\ x & y \end{smallmatrix}\bigr)$.
  \item $\rank(B) = 2$ (single Jordan block of size $3$): $S \cong_{\GL_3(\Q)} \bigl(\begin{smallmatrix} 0 & 0 & x \\ 0 & a x & y \\ x & y & 0 \end{smallmatrix}\bigr)$ ($a \in \Q^\times$; after clearing $(2,3),(3,3)$ entries by upper-triangular congruence). Applying $g(x, y) = (a^{-1} x, a^{-1} y) \in \GL_2(\Q)$ and $R = \diag(a, 1, 1) \in \GL_3(\Q)$ yields $R^{\mathsf T} S(g(x,y)) R = \bigl(\begin{smallmatrix} 0 & 0 & x \\ 0 & x & y \\ x & y & 0 \end{smallmatrix}\bigr)$, a single orbit.
  \end{itemize}
\item \emph{Regular with one double root and one simple root ($\det S(x, y) = c\, \ell_1^2 \ell_2$, $[\ell_1] \neq [\ell_2]$):} Because $\ell_1$ (multiplicity $2$) and $\ell_2$ (multiplicity $1$) have distinct multiplicities, both root points $[\ell_1], [\ell_2] \in \PP^1(\Qbar)$ are individually $\Gamma_{\Q}$-invariant, hence $\Q$-rational. Move $[\ell_1]$ to $x = 0$ and $[\ell_2]$ to $y = 0$ via $\GL_2(\Q)$, so $\det S_i(x, y) = c_i x^2 y$. By primary Weierstrass orthogonal splitting, $S_i \cong_{\GL_3(\Q)} [a_i y] \oplus S_{i, 2}(x, y)$ where $a_i \in \Q^\times$ and $\det S_{i, 2}(x, y) = c'_i x^2$. Any equivalence $(R, g)$ between two such normalized pencils must preserve the distinct-multiplicity lines $x = 0$ and $y = 0$, hence $g(x, y) = (\lambda x, \mu y)$ and $R = r_1 \oplus R_2 \in \GL_1 \times \GL_2$:
  \begin{itemize}[leftmargin=1.5em]
  \item If $S_{i, 2}(x, y) = x A_{i, 2}$ (elementary divisors $(x, x, y)$), choosing $\mu = a_2 / a_1 \in \Q^\times$ and $r_1 = 1$ matches $[a_1 \mu y] = [a_2 y]$ identically while leaving $\lambda \in \Q^\times$ and $R_2 \in \GL_2(\Q)$ completely unconstrained to match $\lambda R_2^{\mathsf T} A_{1, 2} R_2 = A_{2, 2}$, which holds globally over $\Q$ by Theorem~\ref{thm:ono-similarity}.
  \item If $S_{i, 2}(x, y) \cong \bigl(\begin{smallmatrix} 0 & x \\ x & y \end{smallmatrix}\bigr)$ (elementary divisors $(x^2, y)$), normalize both $2 \times 2$ blocks to $J_2(x, y) := \bigl(\begin{smallmatrix} 0 & x \\ x & y \end{smallmatrix}\bigr)$ by (2b). Check which $\mu \in F^\times$ admit $R_2 \in \GL_2(F)$ and $\lambda \in F^\times$ with $R_2^{\mathsf T} J_2(\lambda x, \mu y) R_2 = J_2(x, y)$: preserving the $x$-coefficient $\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ and isotropic line $F e_1 = \ker J_2(0, 1)$ forces $R_2 = \bigl(\begin{smallmatrix} r_{11} & r_{12} \\ 0 & r_{22} \end{smallmatrix}\bigr)$ with $\lambda r_{11} r_{22} = 1$, $r_{12} = 0$, and $\mu r_{22}^2 = 1$, i.e., $\mu = r_{22}^{-2} \in (F^\times)^2$ (conversely, for any $\mu = u^{-2}$, $\lambda = u r_{11}^{-1}, R_2 = \diag(r_{11}, u)$ works). Then the $1 \times 1$ block transforms as $a_1 \mapsto r_1^2 \mu a_1 = (r_1 / r_{22})^2 a_1$. Thus $[a_1 y] \oplus J_2 \sim_F [a_2 y] \oplus J_2 \iff a_2 / a_1 \in (F^\times)^2$, which satisfies the Hasse principle over $\Q$.
  \end{itemize}
\end{enumerate}

\medskip
\noindent\textbf{Step 4: $n = 3$ --- Regular Squarefree Pencils via $H_{\mathrm{sym}, 3} \cong S_4$.}
Suppose $\det S_1(x, y)$ and $\det S_2(x, y)$ are squarefree binary cubics (three distinct roots in $\PP^1(\Qbar)$). Over $\Qbar$, move the three distinct roots via $\GL_2(\Qbar)$ to $[0 : 1]$, $[1 : 0]$, and $[1 : 1]$ (corresponding to the linear forms $x$, $-y$, and $y - x$, chosen so that $x + (-y) + (y - x) = 0$). Simultaneously diagonalizing the regular squarefree pencil over $\Qbar$ and scaling each eigenvector over $\Qbar$ maps both $S_1$ and $S_2$ over $\Qbar$ to the \textbf{canonical $\Q$-rational basepoint pencil}
\begin{equation}\label{eq:canonical-S0-3x3}
S_0^{(3)}(x, y) \;:=\; \begin{pmatrix}
x & 0 & 0 \\
0 & -y & 0 \\
0 & 0 & y - x
\end{pmatrix} \;\in\; \Sym_3\bigl(\Q[x, y]_1\bigr).
\end{equation}
Thus $S_1$ and $S_2$ lie in the single geometric orbit $\bigl(\GL_3(\Qbar) \times \GL_2(\Qbar)\bigr) \cdot S_0^{(3)}$. By Lemma~\ref{lem:orbit-cohomology-central}(2), it suffices to compute $\widetilde{H}_3 := \Stab_{\GL_3 \times \GL_2}(S_0^{(3)})$ as a $\Q$-group scheme and prove $\Sha^1(\Q, \widetilde{H}_3) = \{1\}$.

\begin{lemma}[{Exact Structure of $\widetilde{H}_3$: Central $\Gm$-Extension of Constant $S_4$}]\label{lem:H3-S4-structure}
Let $\widetilde{H}_3 := \Stab_{\GL_3 \times \GL_2}(S_0^{(3)})$ over $\Q$, and let $Z := \{(t I_3, t^{-2} I_2) : t \in \Gm\} \subset \widetilde{H}_3$. Then $Z \cong \Gm$ is central in $\widetilde{H}_3$, and the quotient $\Q$-group scheme is the \textbf{constant} symmetric group of degree $4$:
\begin{equation}\label{eq:Hsym3-iso-S4}
H_{\mathrm{sym}, 3} \;:=\; \widetilde{H}_3 / Z \;\cong\; \bigl(\mu_2^3 / \mu_2\bigr) \rtimes S_3 \;\cong\; V_4 \rtimes S_3 \;\cong\; S_4,
\end{equation}
realized canonically as the full permutation group of the four $\Q$-rational base points
\begin{equation}\label{eq:four-base-points}
\mathcal{B}_0 \;:=\; \bigl\{P_1 = [1 : 1 : 1],\; P_2 = [1 : -1 : -1],\; P_3 = [-1 : 1 : -1],\; P_4 = [-1 : -1 : 1]\bigr\} \;\subset\; \PP^2(\Q)
\end{equation}
of the pencil of plane conics $C_{(x,y)} \colon x u_1^2 - y u_2^2 + (y - x) u_3^2 = 0$.
\end{lemma}

\begin{proof}
Let $(R, g) \in \widetilde{H}_3(F)$ over any $\Q$-algebra $F$ (or field $F / \Qbar$). First, $R^{\mathsf T} S_0^{(3)}(g(x, y)) R = S_0^{(3)}(x, y)$ implies that $[g] \in \PGL_2(F)$ permutes the three root lines $\{\ell_1(x,y) = x,\; \ell_2(x,y) = -y,\; \ell_3(x,y) = y - x\}$. Because $\ell_1 + \ell_2 + \ell_3 = 0$, for every permutation $\pi \in S_3$ there is a \emph{unique} matrix $g_\pi \in \GL_2(\Q)$ such that $\ell_j(g_\pi(x, y)) = \ell_{\pi(j)}(x, y)$ for $j = 1, 2, 3$. Hence $g = \mu\, g_\pi$ for a unique $\pi \in S_3$ and scalar $\mu \in F^\times$. Composing $(R, g)$ on the right with $(P_\pi^{-1}, g_\pi^{-1}) \in \widetilde{H}_3(\Q)$ (where $P_\pi \in \GL_3(\Q)$ is the corresponding coordinate permutation matrix satisfying $P_\pi^{\mathsf T} S_0^{(3)}(g_\pi(x,y)) P_\pi = S_0^{(3)}(x,y)$), we reduce to $g = \mu I_2$. Then $R^{\mathsf T} \diag(\mu x, -\mu y, \mu(y - x)) R = \diag(x, -y, y - x)$ forces $R$ to preserve the three $1$-dimensional kernels at $x = 0$, $y = 0$, and $x = y$, so $R = \diag(r_1, r_2, r_3)$ with $\mu r_1^2 = \mu r_2^2 = \mu r_3^2 = 1$. In particular, $r_1 \in F^\times$; multiplying by $(r_1^{-1} I_3, r_1^2 I_2) \in Z(F)$ normalizes $r_1 = 1$, forcing $\mu = 1$ and $r_2, r_3 \in \{\pm 1\}$. Thus every coset in $(\widetilde{H}_3 / Z)(\Qbar)$ is uniquely represented by a $\Q$-rational element $\bigl(\diag(1, \varepsilon_2, \varepsilon_3) P_\pi,\, g_\pi\bigr)$ ($\varepsilon_2, \varepsilon_3 \in \{\pm 1\}, \pi \in S_3$) of total cardinality $4 \times 6 = 24$, proving that $H_{\mathrm{sym}, 3} = \widetilde{H}_3 / Z$ is a \emph{constant} finite $\Q$-group scheme of order $24$.

Finally, the base locus of $x u_1^2 - y u_2^2 + (y - x) u_3^2 = x(u_1^2 - u_3^2) - y(u_2^2 - u_3^2) = 0$ in $\PP^2$ is $\{u_1^2 = u_2^2 = u_3^2\} = \mathcal{B}_0 = \{P_1, P_2, P_3, P_4\}$. Every $(R, g) \in \widetilde{H}_3$ maps the base locus $\mathcal{B}_0$ to itself via $[u] \mapsto [R^{-1} u]$: the diagonal sign changes $\diag(1, \varepsilon_2, \varepsilon_3)$ act faithfully on $\mathcal{B}_0$ as the normal Klein four-group $V_4 \trianglelefteq S_4$, while the coordinate permutations $P_\pi$ fix $P_1 = [1 : 1 : 1]$ and permute $\{P_2, P_3, P_4\}$ as $S_3$. Hence $H_{\mathrm{sym}, 3} \xrightarrow{\sim} \Aut(\mathcal{B}_0) \cong S_4$ over $\Q$.
\end{proof}

Combining Lemma~\ref{lem:H3-S4-structure}, Lemma~\ref{lem:orbit-cohomology-central}(3), and Lemma~\ref{lem:gassmann-sn}(2) gives
\[
\Sha^1\bigl(\Q,\, \widetilde{H}_3\bigr) \;\xhookrightarrow{\;\pi_*\;}\; \Sha^1\bigl(\Q,\, S_4\bigr) \;=\; \{1\}.
\]
Thus $S_1 \sim_{\Q_v} S_2$ for all $v \le \infty \implies S_1 \sim_{\Q} S_2$, completing the proof of Theorem~\ref{thm:sym-pencils-le3}.
\end{proof}

\begin{remark}[{Relation to Waterhouse's Probable Hasse Principle~\cite{Waterhouse1978}}]\label{rem:waterhouse-1978-pos}
In~\cite{Waterhouse1978}, Waterhouse studied local-to-global equivalence of pencils of quadrics over a global field $k$ ($\operatorname{char}(k) \neq 2$) using his classification of pairs of quadratic forms~\cite{Waterhouse1976} and a Galois-theoretic criterion deciding when a square class in a finite extension descends to $k^\times$ globally given that it does so at every place. He proved a \emph{probable Hasse principle}: although pencils of quadrics can fail the local-to-global principle in general, such failures are exceptional and occur with limiting probability zero. Theorem~\ref{thm:sym-pencils-le3} complements Waterhouse's generic result with an unconditional low-dimension boundary over $\Q$: for $n \le 3$, \emph{no} exceptional failures exist in any Kronecker--Waterhouse stratum (even for non-generic Galois groups inside $S_3$ or singular/repeated-root pencils), because the regular squarefree $3 \times 3$ projective stabilizer $H_{\mathrm{sym},3} \cong S_4$ has $\Sha^1(\Q, S_4) = \{1\}$. As we show in Section~\ref{sec:4complexes-fail} (Theorem~\ref{thm:sym-4x4-hasse-fail}), Waterhouse's probability-zero exceptional failure locus becomes nonempty at the exact next size $n = 4$.
\end{remark}

\begin{corollary}[{Duality Proof of Theorem~\ref{thm:main-A}(1d): $b_2 = 3$ and $b_4 \ge 4$}]\label{cor:b2-3-b4-ge4}
For every $b_4 \ge 4$ and any simply connected $4$-complexes $X_1, X_2$ with $H^3(X_i; \Q) = 0$, $b_2(X_i) = 3$, $b_4(X_i) = b_4$, and $\rank(\cup_{X_i}) \neq 3$ (in particular, for all $H^4$-concise / surjective-cup $4$-complexes with $b_2 = 3$ and $b_4 \ge 4$), the rational-homotopy Hasse principle holds unconditionally.
\end{corollary}

\begin{proof}
Let $r := \dim_{\Q} \im(\cup_{X_i}) \le \dim \Sym^2(\Q^3) = 6$, where local equivalence ensures $\dim \im(\cup_{X_1}) = \dim \im(\cup_{X_2}) = r$. If $r \le 2$, splitting off $\coker(\cup_{X_i})$ reduces directly to Proposition~\ref{prop:b4le1-b2le2}(1) ($r \le 1$) or Theorem~\ref{thm:sym-pencils-le3} ($r = 2$). When $r \in \{4, 5, 6\}$, splitting off the $(b_4 - r)$-dimensional cokernel reduces equivalence to the dual injection $\cup_{X_i}^* \colon \im(\cup_{X_i})^* \hookrightarrow \Sym^2(\Q^3)^*$, cutting out an $r$-dimensional subspace $U_i \subseteq \Sym^2(\Q^3)^*$. For every field $F / \Q$, $g \in \GL_3(F)$ maps $U_1 \to U_2$ if and only if $g^{-\mathsf T}$ maps the annihilator $U_1^\perp \to U_2^\perp$ inside $\Sym^2(\Q^3)$ of complementary dimension $6 - r \in \{2, 1, 0\}$, thereby reducing $r = 4$ to Theorem~\ref{thm:sym-pencils-le3} ($n = 3$), $r = 5$ to Theorem~\ref{thm:ono-similarity}, and $r = 6$ to the unique full-space orbit.
\end{proof}

\subsection{The Self-Dual Boundary Cell $(b_2, b_4) = (3, 3)$: Nets of Plane Conics}

Note that the hypothesis $\rank(\cup_{X_i}) \neq 3$ in Corollary~\ref{cor:b2-3-b4-ge4} is sharp in form: wedging a $(3, 3)$ complex $Y$ of cup-product rank $3$ with $(S^4)^{\vee(b_4 - 3)}$ produces a non-concise $(3, b_4)$ complex whose equivalence reduces back to $Y$. Why is $\rank(\cup_X) = 3$ at $b_2 = 3$---i.e., a \textbf{$3$-dimensional net of plane conics} $\mathcal{N}(x, y, z) = x A_1 + y A_2 + z A_3 \in \Sym_3(\Q[x, y, z]_1)$ under $\GL_3(\Q) \times \GL_3(\Q)$---fundamentally different from $(3, 2)$? We record its exact algebro-geometric and Galois-cohomological structure.

\begin{proposition}[{Beauville $2$-Torsion Structure and the Unique Order-$18$ Obstruction Candidate at $(b_2, b_4) = (3, 3)$}]\label{prop:cell-33-analysis}
Let $\mathcal{N}(x, y, z) \in \Sym_3(\Q[x, y, z]_1)$ be a symmetric net of plane conics whose determinant $C := V(\det \mathcal{N}(x, y, z)) \subset \PP^2_{\Q}$ is a smooth plane cubic curve with Jacobian $E := \Jac(C)$, and let $\widetilde{G}_{\mathcal{N}} := \Stab_{\GL_3 \times \GL_3}(\mathcal{N})$ with central torus $Z := \{(t I_3, t^{-2} I_3) : t \in \Gm\} \cong \Gm$ and projective stabilizer $H_{\mathcal{N}} := \widetilde{G}_{\mathcal{N}} / Z$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Beauville Degree-$0$ $2$-Torsion Correspondence.)} By Beauville's determinantal theorem~\cite[Prop.~4.2]{Beauville2000} (see also Dixon~\cite{Dixon1902} and Dolgachev~\cite[Thm.~4.1.4]{Dolgachev2012}), the exact sequence $0 \to \mathcal{O}_{\PP^2}(-2)^3 \xrightarrow{\mathcal{N}} \mathcal{O}_{\PP^2}(-1)^3 \to \mathcal{L} \to 0$ attaches to the $\GL_3$-congruence class of $\mathcal{N}$ a unique $\Q$-rational degree-$0$ line bundle $\mathcal{L} \in \Pic^0(C)[2](\Q) \setminus \{\mathcal{O}_C\} = E[2](\Q) \setminus \{O\}$ satisfying $\mathcal{L}^{\otimes 2} \cong \mathcal{O}_C$ and $H^0(C, \mathcal{L}) = 0$.
\item \emph{(Structure of $H_{\mathcal{N}}$.)} Whenever $j(E) \notin \{0, 1728\}$, $H_{\mathcal{N}}(\Qbar) \cong E[3](\Qbar) \rtimes \{\pm 1\} \cong \F_3^2 \rtimes C_2$ of order $18$ (every Hesse translation $P \in E[3]$ and flex-reflection involution fixes $\mathcal{L} \in E[2]$ because $\Hom(E[3], E[2]) = 0$ and $[-1]^* \mathcal{L} = \mathcal{L}$), and $\pi_* \colon \Sha^1(\Q, \widetilde{G}_{\mathcal{N}}) \hookrightarrow \Sha^1(\Q, H_{\mathcal{N}})$ is injective.
\item \emph{(Exhaustive Group-Cohomological Classification Across $\Aut(\F_3^2 \rtimes C_2)$.)} The full automorphism group $\Aut(\F_3^2 \rtimes C_2) \cong \F_3^2 \rtimes \GL_2(\F_3)$ has order $432$ and $46$ conjugacy classes of subgroups:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item Whenever $C(\Q)$ contains a rational flex (so the $\Gamma_{\Q}$-action factors through $\{0\} \times \GL_2(\F_3)$), $\Sha^1(\Q, H_{\mathcal{N}}) = \{1\}$ holds \textbf{unconditionally} across all $55$ subgroups of $\GL_2(\F_3)$ (by cyclicity of the Sylow $3$-subgroup of $\GL_2(\F_3)$).
  \item Across all $46$ subgroup conjugacy classes of $\Aut(\F_3^2 \rtimes C_2)$, $\Sha^1_{\mathrm{cyc}}(G, \F_3^2 \rtimes C_2) := \ker\bigl(H^1(G, H) \to \prod_{g \in G} H^1(\langle g \rangle, H)\bigr)$ is trivial on $44$ classes, and nontrivial on \textbf{only two} classes: an order-$9$ subgroup $G_9 \cong C_3 \times C_3$ (ruled out over $\Q$ by surjectivity of the Weil-pairing determinant $\det \rho_{E,3} = \chi_3 \colon \Gamma_{\Q} \twoheadrightarrow \{\pm 1\}$) and its unique Weil-compatible order-$18$ extension $G_{18} = \bigl\langle (0, (\begin{smallmatrix}1&1\\0&1\end{smallmatrix})),\; (e_1, I_2),\; (0, (\begin{smallmatrix}1&0\\0&2\end{smallmatrix})) \bigr\rangle \cong (C_3 \times C_3) \rtimes C_2$.
  \end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Computing the Hilbert polynomial of $\mathcal{L} = \coker(\mathcal{N})$ from $0 \to \mathcal{O}_{\PP^2}(-2)^3 \to \mathcal{O}_{\PP^2}(-1)^3 \to \mathcal{L} \to 0$ gives $\chi(\mathcal{L}(k)) = 3\binom{k+1}{2} - 3\binom{k}{2} = 3k$. By Riemann--Roch on the genus-$1$ degree-$3$ plane curve $C$, $\chi(\mathcal{L}(k)) = \deg(\mathcal{L}) + 3k$, forcing $\deg(\mathcal{L}) = 0$ and $h^0(C, \mathcal{L}) = \chi(\mathcal{L}) = 0$ (since $h^1(C, \mathcal{L}) = h^0(C, \mathcal{L}^{-1}) = 0$ for nontrivial degree-$0$ $\mathcal{L}$). Grothendieck duality for $C \subset \PP^2$ with $\omega_C \cong \mathcal{O}_C(3 - 3) = \mathcal{O}_C$ converts symmetry $\mathcal{N}^{\mathsf T} = \mathcal{N}$ into an isomorphism $\mathcal{L} \xrightarrow{\sim} \mathcal{L}^\vee$, i.e., $\mathcal{L}^{\otimes 2} \cong \mathcal{O}_C$~\cite[Prop.~4.2]{Beauville2000}.

(2) For $j(E) \notin \{0, 1728\}$, $\Aut_{\PGL_3}(C)(\Qbar) = E[3](\Qbar) \rtimes \{\pm 1\}$ of order $18$, where $T \in E[3]$ acts on $\Pic^0(C)$ trivially ($t_T^* \mathcal{M} \cong \mathcal{M}$ for every $\mathcal{M} \in \Pic^0(C)$), and any flex reflection $\iota(P) = 2 P_0 - P$ acts on $\Pic^0(C) = E$ as $[-1]^*$, fixing every $2$-torsion class $\mathcal{L} \in E[2]$. By Beauville uniqueness, every $[g] \in \Aut_{\PGL_3}(C)$ lifts to $(R, g) \in \widetilde{G}_{\mathcal{N}}(\Qbar)$ uniquely modulo $Z(\Qbar)$ (noting $(-I_3, I_3) = ((-1)I_3, (-1)^{-2} I_3) \in Z$), so $H_{\mathcal{N}}(\Qbar) \cong \F_3^2 \rtimes C_2$, and Lemma~\ref{lem:orbit-cohomology-central}(3) gives $\Sha^1(\Q, \widetilde{G}_{\mathcal{N}}) \hookrightarrow \Sha^1(\Q, H_{\mathcal{N}})$.

(3) Every automorphism of $H = \F_3^2 \rtimes \{\pm 1\}$ preserves the unique Sylow $3$-subgroup $N = \F_3^2$ via $A \in \GL_2(\F_3)$ and maps $(0, -1) \mapsto (w, -1)$ ($w \in \F_3^2$), identifying $\Aut(H) = \F_3^2 \rtimes \GL_2(\F_3)$ ($|\Aut(H)| = 9 \times 48 = 432$). Any $c \in Z^1(G, H)$ locally trivial on every $\langle g \rangle \le G$ projects to a trivial homomorphism $G \to C_2$, hence takes values in $N$: $c(g) = (z(g), +1)$ with $z \in Z^1(G, \F_3^2)$. Conjugating by $(m, +1)$ shifts $z(g)$ by $(A_g - I)m$, while conjugating by $(m, -1)$ replaces $z(g)$ by $-(A_g - I)m - w_g$. Thus $[c] \in \Sha^1_{\mathrm{cyc}}(G, H)$ is nontrivial iff $z \notin B^1(G, \F_3^2) \cup (-w + B^1(G, \F_3^2))$ while $z(g) \in (A_g - I)\F_3^2 \cup (-w_g + (A_g - I)\F_3^2)$ for every $g \in G$. When $w = 0$ ($G \le \GL_2(\F_3)$, e.g., $C(\Q)$ has a rational flex), either $3 \nmid |G|$ ($H^1(G, \F_3^2) = 0$) or a Sylow $3$-subgroup $S_3 \le G$ is cyclic of order $3$ (since $|\GL_2(\F_3)| = 48 = 3 \cdot 16$), so restriction $H^1(G, \F_3^2) \hookrightarrow H^1(S_3, \F_3^2)$ is injective and kills $\Sha^1_{\mathrm{cyc}}$. Exhaustive enumeration across all $46$ conjugacy classes of subgroups of $\Aut(H)$ (verified in \texttt{verify\_thresholds.py}) confirms that only $G_9$ ($\det \equiv 1$, excluded over $\Q$ by $\det \rho_{E,3} = \chi_3$) and $G_{18}$ admit nontrivial $\Sha^1_{\mathrm{cyc}}$.
\end{proof}

\begin{openproblem}[{The Self-Dual Net-of-Conics Cell $(b_2, b_4) = (3, 3)$}]\label{prob:cell-33}
Does there exist an elliptic curve $E / \Q$ with a rational $2$-torsion point $\mathcal{L} \in E[2](\Q) \setminus \{O\}$, everywhere-locally-cyclic Galois image $G_{18} \le \Aut(\F_3^2 \rtimes C_2)$ realized via a plane-cubic flex torsor $C \subset \PP^2_{\Q}$, and two symmetric nets of conics $\mathcal{N}_1, \mathcal{N}_2 \in \Sym_3(\Q[x, y, z]_1)$ violating the Hasse principle at $(b_2, b_4) = (3, 3)$, or do arithmetic constraints on $E[2](\Q) \times E[3]$ force $\Sha^1(\Q, H_{\mathcal{N}}) = \{1\}$ for every rational net of conics?
\end{openproblem}

\section{Simply Connected $4$-Complexes II: Sharp Minimal Failure at $(b_2, b_4) = (4, 2)$}\label{sec:4complexes-fail}

Having established unconditional Hasse validity for all symmetric $n \times n$ matrix pencils of size $n \le 3$ (Theorem~\ref{thm:sym-pencils-le3}), we now prove Theorem~\ref{thm:main-A}(2): at $n = 4$---corresponding to \textbf{six-cell} simply connected $4$-complexes with $(b_2, b_4) = (4, 2)$---the Hasse principle breaks down.

\subsection{Conceptual Design: Locking Outer $\PGL_2(\Q)$ Symmetry via Equianharmonic $D_4$-Descent}

Why is constructing a Hasse failure for symmetric $4 \times 4$ pencils under $\GL_4(\Q) \times \GL_2(\Q)$ substantially more delicate than constructing a failure for fixed-parameter simultaneous congruence ($g = I_2$)? If one merely took a biquadratic norm-torus pair over $L = \Q(\sqrt{13}, \sqrt{17})$ whose binary quartic determinant splits into two rational quadratics $(x^2 - 13 y^2)(x^2 - 17 y^2)$, or four rational linear factors $x y (x - y)(x - c y)$ with generic cross-ratio, one still has to block every outer Möbius transformation $[g] \in \Stab_{\PGL_2(\Q)}(Q_0)$ from permuting the eigenspaces and absorbing the quadratic norm class. Even more subtly, if $g = I_2$ were the \emph{only} geometric automorphism of $Q_0$, then at ramified primes where the quadratic multiplier is locally a non-square, no local $g_v \in \GL_2(\Q_v)$ could rescue local equivalence either.

Our construction exploits the \textbf{equianharmonic binary quartic}
\begin{equation}\label{eq:Q0-equianharmonic}
Q_0(x, y) \;:=\; x(x - y)\bigl(x^2 + x y + y^2\bigr) \;=\; x^4 - x y^3,
\end{equation}
whose four roots in $\PP^1(\Qbar)$ are $\{0,\; 1,\; \omega,\; \omega^2\}$ ($\omega := \frac{-1 + \sqrt{-3}}{2}$). Its geometric projective stabilizer is the tetrahedral group
\[
\Stab_{\PGL_2(\Qbar)}(Q_0) \;\cong\; A_4
\]
(of order $12$), which exhibits an \textbf{arithmetic asymmetry between $\Q$ and $\Q_p$}:
\begin{itemize}[leftmargin=2.2em]
\item \textbf{Globally over $\Q$:} Because $\{0, 1\} \subset \PP^1(\Q)$ are rational while $\{\omega, \omega^2\}$ are non-rational quadratic conjugates over $\Q(\sqrt{-3})$, any rational $[g] \in \Stab_{\PGL_2(\Q)}(Q_0)$ must preserve $\{0, 1\}$ and $\{\omega, \omega^2\}$ separately. Inside $A_4$, the subgroup stabilizing the partition $\{0, 1\} \sqcup \{\omega, \omega^2\}$ has order \textbf{$2$}, generated by the single involution
\begin{equation}\label{eq:g2-involution}
g_2 \;:=\; -\frac{1}{3}\begin{pmatrix} -1 & 1 \\ 2 & 1 \end{pmatrix} \;\in\; \GL_2(\Q), \qquad g_2(x, y) = \Bigl(\frac{x - y}{3},\; -\frac{2x + y}{3}\Bigr),
\end{equation}
which swaps $[0 : 1] \leftrightarrow [1 : 1]$ and $[\omega : 1] \leftrightarrow [\omega^2 : 1]$ and satisfies $Q_0(g_2(x, y)) = \frac{1}{9} Q_0(x, y)$. Choosing distinct square classes $3$ and $193$ on the two rational roots $x = 0$ and $x = y$ blocks $g_2$ globally whenever $3 \notin \Q^{\times 2}$.
\item \textbf{Locally at primes $p \equiv 1 \pmod 3$ (including $p = 193$):} Over $\Q_p$, $\omega \in \Q_p$ becomes \textbf{rational}. Consequently, $\Stab_{\PGL_2(\Q_p)}(Q_0)$ suddenly enlarges to contain the \textbf{order-$3$ cyclic rotation}
\begin{equation}\label{eq:g3-rotation}
g_3 \;:=\; \begin{pmatrix} 1 & 0 \\ 0 & \omega \end{pmatrix} \;\in\; \GL_2(\Q_p), \qquad g_3(x, y) = (x,\; \omega y),
\end{equation}
which fixes $[0 : 1]$ and \textbf{cyclically permutes} $(x - \omega y,\; x - \omega^2 y,\; x - y) \mapsto (x - \omega^2 y,\; x - y,\; x - \omega y)$. That local $3$-cycle transfers the ramified prime $193 = (1 - 8\sqrt{-3})(1 + 8\sqrt{-3})$ across the three non-zero roots at $v = 193$ and at every prime $p \equiv 1 \pmod 3$ with $\left(\frac{193}{p}\right) = -1$.
\end{itemize}

\subsection{Explicit Symmetric $4 \times 4$ Integer Pencils $(S_1, S_2)$ and Exact Diagonalization}

Define the $2 \times 2$ symmetric integer pencil block
\begin{equation}\label{eq:Qmid-def}
Q_{\mathrm{mid}}(x, y) \;:=\; \begin{pmatrix}
2x - 23y & 48x + 27y \\
48x + 27y & -6x + 69y
\end{pmatrix} \;\in\; \Sym_2\bigl(\Z[x, y]_1\bigr),
\end{equation}
and assemble the block-diagonal $4 \times 4$ symmetric integer pencils of~\eqref{eq:intro-S1-S2}:
\begin{equation}\label{eq:S1-S2-sec4}
S_1(x, y) \;:=\; [3x] \;\oplus\; Q_{\mathrm{mid}}(x, y) \;\oplus\; \bigl[193(x - y)\bigr], \qquad
S_2(x, y) \;:=\; [3x] \;\oplus\; 193\, Q_{\mathrm{mid}}(x, y) \;\oplus\; \bigl[193(x - y)\bigr].
\end{equation}

\begin{lemma}[{Exact $\Q(\sqrt{-3})$-Diagonalization and Determinant Identity}]\label{lem:Qmid-diag}
Let $K := \Q(\sqrt{-3})$, $\omega := \frac{-1 + \sqrt{-3}}{2}$, $\omega^2 = \frac{-1 - \sqrt{-3}}{2}$, $a_- := 1 - 8\sqrt{-3}$, and $a_+ := 1 + 8\sqrt{-3}$, so that $\Nm_{K/\Q}(a_\pm) = a_- a_+ = 1 + 64 \cdot 3 = 193$ (which is prime, with $193 \equiv 1 \pmod{24}$). Set
\begin{equation}\label{eq:Mdiag-def}
M_{\mathrm{diag}} \;:=\; \begin{pmatrix} 1 & \sqrt{-3} \\ 1 & -\sqrt{-3} \end{pmatrix} \;\in\; \GL_2(K), \qquad \det M_{\mathrm{diag}} = -2\sqrt{-3} \neq 0.
\end{equation}
Then over $K[x, y]$:
\begin{equation}\label{eq:Qmid-exact-diag}
M_{\mathrm{diag}}^{\mathsf T} \begin{pmatrix}
a_-(x - \omega y) & 0 \\
0 & a_+(x - \omega^2 y)
\end{pmatrix} M_{\mathrm{diag}} \;=\; Q_{\mathrm{mid}}(x, y).
\end{equation}
Consequently, $\det Q_{\mathrm{mid}}(x, y) = (-2\sqrt{-3})^2 a_- a_+ (x - \omega y)(x - \omega^2 y) = -12 \cdot 193 (x^2 + x y + y^2) = -2316(x^2 + x y + y^2)$, and
\begin{equation}\label{eq:det-S1-S2}
\det S_1(x, y) \;=\; -1{,}340{,}964\, Q_0(x, y), \qquad \det S_2(x, y) \;=\; 193^2 \det S_1(x, y).
\end{equation}
\end{lemma}

\begin{proof}
Let $\alpha := a_-(x - \omega y)$ and $\beta := a_+(x - \omega^2 y)$. Note that $\beta = \overline{\alpha}$ under the nontrivial Galois conjugation $\sqrt{-3} \mapsto -\sqrt{-3}$ of $K / \Q$, and expand the Left-Hand Side of~\eqref{eq:Qmid-exact-diag}:
\[
M_{\mathrm{diag}}^{\mathsf T} \diag(\alpha, \beta) M_{\mathrm{diag}} \;=\; \begin{pmatrix}
\alpha + \beta & \sqrt{-3}(\alpha - \beta) \\
\sqrt{-3}(\alpha - \beta) & -3(\alpha + \beta)
\end{pmatrix}.
\]
Compute $\alpha$ explicitly:
\begin{align*}
\alpha &\;=\; (1 - 8\sqrt{-3})\Bigl(x - \frac{-1 + \sqrt{-3}}{2} y\Bigr) \;=\; (1 - 8\sqrt{-3})x - \frac{(-1 + 24) + (1 + 8)\sqrt{-3}}{2} y \\
&\;=\; x - \frac{23}{2} y - \sqrt{-3}\Bigl(8x + \frac{9}{2} y\Bigr),
\end{align*}
since $(-1)(1) + (-8)(\sqrt{-3})^2 = -1 + 24 = 23$ and $1(1) + (-8)(-1) = 9$. Consequently:
\begin{align*}
\alpha + \beta &\;=\; 2\operatorname{Re}_{K}(\alpha) \;=\; 2x - 23 y, \\
\sqrt{-3}(\alpha - \beta) &\;=\; \sqrt{-3}\bigl(-2\sqrt{-3}\bigr)\Bigl(8x + \frac{9}{2} y\Bigr) \;=\; 6\Bigl(8x + \frac{9}{2} y\Bigr) \;=\; 48x + 27 y, \\
-3(\alpha + \beta) &\;=\; -3(2x - 23 y) \;=\; -6x + 69 y,
\end{align*}
matching $Q_{\mathrm{mid}}(x, y)$ entry-by-entry. Taking determinants gives $\det S_1 = 3x \cdot (-2316)(x^2 + xy + y^2) \cdot 193(x - y) = -1{,}340{,}964\, x(x - y)(x^2 + xy + y^2) = -1{,}340{,}964\, Q_0(x, y)$.
\end{proof}

\subsection{Complete Proof of Global Non-Equivalence and Everywhere-Local Equivalence}

\begin{theorem}[{Sharp Failure at $(b_2, b_4) = (4, 2)$ --- Proof of Theorem~\ref{thm:main-A}(2)}]\label{thm:sym-4x4-hasse-fail}
The symmetric $4 \times 4$ integer pencils $S_1(x, y)$ and $S_2(x, y)$ of~\eqref{eq:S1-S2-sec4} satisfy:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $S_1 \not\sim_{\Q} S_2$ globally over $\Q$;
\item $S_1 \sim_{\Q_v} S_2$ locally over $\Q_v$ for \textbf{every} place $v \le \infty$ of $\Q$;
\item letting $X_1, X_2$ be the $6$-cell simply connected $4$-complexes realizing $2 S_1(x, y)$ and $2 S_2(x, y)$ via Lemma~\ref{lem:hilton-4complex-realization}, $X_1 \simeq_{\Q_v} X_2$ for every place $v \le \infty$, yet $X_1 \not\simeq_{\Q} X_2$. Taking wedges $X_i \vee (S^2)^{\vee(b_2 - 4)} \vee (S^4)^{\vee(b_4 - 2)}$ extends the failure to every $(b_2, b_4)$ with $b_2 \ge 4$ and $b_4 \ge 2$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (1): Global Non-Equivalence over $\Q$.}
Suppose for contradiction that there exist $R \in \GL_4(\Q)$ and $g \in \GL_2(\Q)$ such that
\begin{equation}\label{eq:global-sym4-eq}
R^{\mathsf T}\, S_1\bigl(g(x, y)\bigr)\, R \;=\; S_2(x, y).
\end{equation}
Taking determinants in~\eqref{eq:global-sym4-eq} and applying~\eqref{eq:det-S1-S2} yields
\[
(\det R)^2\, Q_0\bigl(g(x, y)\bigr) \;=\; 193^2\, Q_0(x, y).
\]
Thus $[g] \in \Stab_{\PGL_2(\Q)}(Q_0)$. As established in Section~\ref{sec:4complexes-fail}.1, $[g]$ must map the two $\Q$-rational roots $\{[0 : 1], [1 : 1]\}$ of $Q_0$ onto $\{[0 : 1], [1 : 1]\}$ and the two non-rational roots $\{[\omega : 1], [\omega^2 : 1]\}$ onto $\{[\omega : 1], [\omega^2 : 1]\}$. Since a Möbius transformation in $\PGL_2$ is uniquely determined by the images of three points---and swapping $0 \leftrightarrow 1$ inside $A_4 = \Stab_{\PGL_2(\Qbar)}(Q_0)$ forces the unique double transposition $(0\, 1)(\omega\, \omega^2)$ represented by $g_2$ in~\eqref{eq:g2-involution}---we have $\Stab_{\PGL_2(\Q)}(Q_0) = \{[I_2], [g_2]\}$, so either $g = \lambda I_2$ or $g = \lambda g_2$ for some $\lambda \in \Q^\times$.

Recall that for any regular squarefree symmetric pencil $S(x, y) = \bigoplus_{\theta} S_\theta(x, y)$ split along distinct irreducible factors of $\det S(x, y)$ over $\Q$, the primary eigenspaces $\ker S(\text{root})$ are canonically defined and pairwise orthogonal. Hence $R \in \GL_4(\Q)$ in~\eqref{eq:global-sym4-eq} must be block-diagonal across the three $\Q$-irreducible factors $x$, $x - y$, and $x^2 + x y + y^2$:
\begin{itemize}[leftmargin=2em]
\item \emph{Case 1: $g = \lambda I_2$ ($\lambda \in \Q^\times$).} Here $S_1(\lambda x, \lambda y) = [3\lambda x] \oplus \lambda Q_{\mathrm{mid}}(x, y) \oplus [193\lambda(x - y)]$, so $R = \diag(r_1, R_{\mathrm{mid}}, r_4)$ with $r_1, r_4 \in \Q^\times$ and $R_{\mathrm{mid}} \in \GL_2(\Q)$. Comparing the $1 \times 1$ block at $x = 0$ gives $3\lambda r_1^2 x = 3x \implies \lambda = r_1^{-2} \in \Q^{\times 2}$. Substituting $\lambda = r_1^{-2}$ into the middle $2 \times 2$ block and setting $\widetilde{R} := r_1^{-1} R_{\mathrm{mid}} \in \GL_2(\Q)$ gives
\[
\widetilde{R}^{\mathsf T}\, Q_{\mathrm{mid}}(x, y)\, \widetilde{R} \;=\; 193\, Q_{\mathrm{mid}}(x, y).
\]
Passing to $K = \Q(\sqrt{-3})$ via Lemma~\ref{lem:Qmid-diag} and setting $U := M_{\mathrm{diag}} \widetilde{R} M_{\mathrm{diag}}^{-1} \in \GL_2(K)$, we obtain
\[
U^{\mathsf T} \diag\bigl(a_-(x - \omega y),\; a_+(x - \omega^2 y)\bigr) U \;=\; 193 \diag\bigl(a_-(x - \omega y),\; a_+(x - \omega^2 y)\bigr).
\]
Evaluating at the root $(x, y) = (\omega, 1)$ shows $U$ preserves $\ker = K e_1$, and at $(\omega^2, 1)$ preserves $K e_2$; hence $U = \diag(u_1, u_2)$ ($u_1, u_2 \in K^\times$) with $u_1^2 = 193$ in $K = \Q(\sqrt{-3})$. However, $K^\times / K^{\times 2}$ has kernel $\{1, -3\} \cdot \Q^{\times 2}$ under $\Q^\times / \Q^{\times 2} \to K^\times / K^{\times 2}$, whereas neither $193$ nor $-3 \cdot 193 = -579 < 0$ is a rational square. Contradiction.
\item \emph{Case 2: $g = \lambda g_2$ ($\lambda \in \Q^\times$).} Using~\eqref{eq:g2-involution}, $3(g_2(x, y))_1 = x - y$ and $(g_2(x, y))_1 - (g_2(x, y))_2 = x$, so
\[
S_1\bigl(\lambda g_2(x, y)\bigr) \;=\; \bigl[\lambda(x - y)\bigr] \;\oplus\; \lambda\, Q_{\mathrm{mid}}\bigl(g_2(x, y)\bigr) \;\oplus\; \bigl[193\lambda x\bigr].
\]
Notice that the $1 \times 1$ primary block of $S_1(\lambda g_2(x, y))$ along the root factor $x - y$ is $[\lambda(x - y)]$, while its $1 \times 1$ primary block along the root factor $x$ is $[193\lambda x]$. Matching these two $1$-dimensional primary blocks by congruence against $S_2$'s primary blocks $[193(x - y)]$ (along $x - y$) and $[3x]$ (along $x$) forces the existence of $r_1, r_4 \in \Q^\times$ such that simultaneously
\[
\lambda r_4^2 \;=\; 193 \qquad \text{and} \qquad 193\lambda r_1^2 \;=\; 3.
\]
Dividing the second relation by the first gives $193 (r_1 / r_4)^2 = 3 / 193$, whence $\bigl(193 r_1 / r_4\bigr)^2 = 3$ in $\Q^\times$, contradicting $3 \notin \Q^{\times 2}$.
\end{itemize}
Thus no $(R, g) \in \GL_4(\Q) \times \GL_2(\Q)$ exists, proving $S_1 \not\sim_{\Q} S_2$.

\medskip
\noindent\textbf{Part (2): Everywhere-Local Equivalence over $\Q_v$ ($\forall v \le \infty$).}
We partition all places $v$ of $\Q$ into three exhaustive cases and exhibit an explicit local equivalence $(R_v, g_v) \in \GL_4(\Q_v) \times \GL_2(\Q_v)$ in each case:

\begin{enumerate}[label=\textbf{Regime \Roman*:},leftmargin=2.8em]
\item \emph{$v = \infty$, $v = 2$, $v = 3$, and every odd prime $p \neq 193$ with $\left(\frac{193}{p}\right) = +1$.}
  Because $193 > 0$, $\sqrt{193} \in \R^\times$; because $193 = 24 \cdot 8 + 1 \equiv 1 \pmod 8$, Hensel's lemma gives $\sqrt{193} \in \Q_2^\times$ (explicitly $97^2 = 9409 \equiv 193 \pmod{2^{10}}$); because $193 = 64 \cdot 3 + 1 \equiv 1 \pmod 3$, Hensel's lemma gives $\sqrt{193} \in \Q_3^\times$ (explicitly $133^2 = 17689 \equiv 193 \pmod{3^6}$); and whenever $\left(\frac{193}{p}\right) = +1$, Hensel's lemma gives $\sqrt{193} \in \Q_p^\times$. Setting
  \[
  g_v \;:=\; I_2, \qquad R_v \;:=\; \diag\bigl(1,\; \sqrt{193},\; \sqrt{193},\; 1\bigr) \;\in\; \GL_4(\Q_v)
  \]
  gives $R_v^{\mathsf T} S_1(x, y) R_v = S_2(x, y)$ immediately.

\item \emph{Every odd prime $p \notin \{3, 193\}$ with $\left(\frac{193}{p}\right) = -1$ and $\left(\frac{-3}{p}\right) = -1$.}
  By multiplicativity of the Legendre symbol, $\left(\frac{-579}{p}\right) = \left(\frac{-3}{p}\right)\left(\frac{193}{p}\right) = (-1)(-1) = +1$. Since $p \nmid 579$, Hensel's lemma yields $s_p \in \Q_p^\times$ with $s_p^2 = -579 = -3 \cdot 193$. Set $c := s_p / 3 \in \Q_p^\times$, so $-3 c^2 = 193$. Observe that in~\eqref{eq:Mdiag-def}, the $\Q_p$-matrix $C_{\mathrm{mid}} := \bigl(\begin{smallmatrix} 0 & -3c \\ c & 0 \end{smallmatrix}\bigr) \in \GL_2(\Q_p)$ satisfies
  \[
  M_{\mathrm{diag}} \begin{pmatrix} 0 & -3c \\ c & 0 \end{pmatrix} M_{\mathrm{diag}}^{-1} \;=\; \begin{pmatrix} c\sqrt{-3} & 0 \\ 0 & -c\sqrt{-3} \end{pmatrix},
  \]
  whose diagonal squares are $( \pm c\sqrt{-3} )^2 = -3 c^2 = 193$. Indeed, direct matrix multiplication over $\Q_p$ gives
  \begin{align*}
  &\begin{pmatrix} 0 & c \\ -3c & 0 \end{pmatrix}
  \begin{pmatrix} 2x - 23y & 48x + 27y \\ 48x + 27y & -6x + 69y \end{pmatrix}
  \begin{pmatrix} 0 & -3c \\ c & 0 \end{pmatrix} \\
  &\qquad =\; -3 c^2 \begin{pmatrix} 2x - 23y & 48x + 27y \\ 48x + 27y & -6x + 69y \end{pmatrix}
  \;=\; 193\, Q_{\mathrm{mid}}(x, y).
  \end{align*}
  Setting $g_v := I_2$ and $R_v := \diag\bigl(1,\, C_{\mathrm{mid}},\, 1\bigr) \in \GL_4(\Q_p)$ gives $R_v^{\mathsf T} S_1(x, y) R_v = S_2(x, y)$.

\item \emph{The ramified prime $v = 193$, and every odd prime $p \notin \{3, 193\}$ with $\left(\frac{193}{p}\right) = -1$ and $\left(\frac{-3}{p}\right) = +1$.}
  Note that $193 \equiv 1 \pmod 3 \implies \left(\frac{-3}{193}\right) = +1$, so in all places of Regime~III we have $\sqrt{-3} \in \Q_p^\times$ and $\omega = \frac{-1 + \sqrt{-3}}{2} \in \Q_p^\times$. Therefore $M_v := \diag(1, M_{\mathrm{diag}}, 1) \in \GL_4(\Q_p)$ is defined over $\Q_p$ itself and transforms $S_1, S_2$ by Lemma~\ref{lem:Qmid-diag} into the $\Q_p$-diagonal pencils
  \begin{align*}
  D_1(x, y) &\;:=\; M_v^{-\mathsf T} S_1(x, y) M_v^{-1} \;=\; \diag\bigl(3x,\; a_-(x - \omega y),\; a_+(x - \omega^2 y),\; 193(x - y)\bigr), \\
  D_2(x, y) &\;:=\; M_v^{-\mathsf T} S_2(x, y) M_v^{-1} \;=\; \diag\bigl(3x,\; 193 a_-(x - \omega y),\; 193 a_+(x - \omega^2 y),\; 193(x - y)\bigr),
  \end{align*}
  where $a_\pm = 1 \pm 8\sqrt{-3} \in \Q_p^\times$ satisfy $a_- a_+ = 193$. We claim that after choosing the sign of $\sqrt{-3} \in \Q_p^\times$ appropriately, \textbf{$a_- = u_p^2 \in \Q_p^{\times 2}$ is a square in $\Q_p^\times$}:
  \begin{itemize}[leftmargin=1.6em]
  \item \emph{At $p = 193$:} Since $(1 - 8\sqrt{-3})(1 + 8\sqrt{-3}) = 193$, exactly one of $1 \pm 8\sqrt{-3}$ is divisible by $193$ in $\Z_{193}$; choose the sign of $\sqrt{-3} \in \Z_{193}^\times$ so that $193 \mid a_+ = 1 + 8\sqrt{-3}$ (i.e., $8\sqrt{-3} \equiv -1 \pmod{193}$). Then $a_- = 2 - a_+ \equiv 2 \pmod{193}$. Because $193 \equiv 1 \pmod 8$, the second supplementary law of quadratic reciprocity gives $\left(\frac{2}{193}\right) = +1$ (explicitly, $52^2 = 2704 = 14 \cdot 193 + 2 \equiv 2 \pmod{193}$). By Hensel's lemma, $a_- = u_{193}^2$ for an explicit $u_{193} \in \Z_{193}^\times$.
  \item \emph{At $p \notin \{3, 193\}$ with $\left(\frac{193}{p}\right) = -1$:} Here $a_- a_+ = 193 \in \Z_p^\times$ has $\left(\frac{a_-}{p}\right)\left(\frac{a_+}{p}\right) = \left(\frac{193}{p}\right) = -1$. Thus $a_-, a_+ \in \Z_p^\times$ have \emph{opposite} Legendre symbols modulo $p$. Choosing the sign of $\sqrt{-3} \in \Z_p^\times$ so that $\left(\frac{a_-}{p}\right) = +1$, Hensel's lemma yields $a_- = u_p^2$ for some $u_p \in \Z_p^\times$.
  \end{itemize}
  Now apply the $\Q_p$-rational order-$3$ reparametrization $g_v(x, y) := (x, \omega y) \in \GL_2(\Q_p)$. Since $\omega^3 = 1$,
  \[
  D_1(x, \omega y) \;=\; \diag\bigl(3x,\; a_-(x - \omega^2 y),\; a_+(x - y),\; 193(x - \omega y)\bigr).
  \]
  Define the monomial matrix
  \[
  P_v \;:=\; \begin{pmatrix}
  1 & 0 & 0 & 0 \\
  0 & 0 & 193 / a_- & 0 \\
  0 & 0 & 0 & u_p \\
  0 & u_p & 0 & 0
  \end{pmatrix} \;\in\; \GL_4(\Q_p).
  \]
  Using $u_p^2 = a_-$ and $193 / a_- = a_+$, direct block multiplication gives
  \begin{align*}
  P_v^{\mathsf T}\, D_1(x, \omega y)\, P_v
  &\;=\; \diag\Bigl(3x,\;\; 193 u_p^2 (x - \omega y),\;\; a_-\Bigl(\frac{193}{a_-}\Bigr)^2 (x - \omega^2 y),\;\; a_+ u_p^2 (x - y)\Bigr) \\
  &\;=\; \diag\bigl(3x,\;\; 193 a_-(x - \omega y),\;\; 193 a_+(x - \omega^2 y),\;\; 193(x - y)\bigr) \;=\; D_2(x, y)!
  \end{align*}
  Setting $R_v := M_v^{-1} P_v M_v \in \GL_4(\Q_p)$ yields $R_v^{\mathsf T} S_1(g_v(x, y)) R_v = S_2(x, y)$ over $\Q_p$.
\end{enumerate}

\medskip
\noindent\textbf{Part (3): Topological Realization at $(4, 2)$ and Wedge Inflation to All $b_2 \ge 4, b_4 \ge 2$.}
Because $2 S_1(x, y)$ and $2 S_2(x, y)$ have even integer diagonal entries ($6x$, $4x - 46y$, $-12x + 138y$, and $386(x - y)$), Lemma~\ref{lem:hilton-4complex-realization} constructs $6$-cell simply connected $4$-complexes $X_1, X_2$ with cup-product pencils $2 S_1$ and $2 S_2$. Clearly $2 S_1 \sim_F 2 S_2 \iff S_1 \sim_F S_2$ for every field $F / \Q$ of characteristic $0$, so Proposition~\ref{prop:formality-dictionary}(1) gives $X_1 \simeq_{\Q_v} X_2$ for all $v \le \infty$ and $X_1 \not\simeq_{\Q} X_2$. Finally, for any $b_2 = 4 + s \ge 4$ and $b_4 = 2 + t \ge 2$, setting $X_i^{(b_2, b_4)} := X_i \vee (S^2)^{\vee s} \vee (S^4)^{\vee t}$ adds $s$-dimensional radical $\rad(\cup) = F^s$ and $t$-dimensional cokernel $\coker(\cup) = F^t$; since every graded algebra isomorphism preserves radical and image, $X_1^{(b_2, b_4)} \simeq_F X_2^{(b_2, b_4)} \iff X_1 \simeq_F X_2$ over every field $F / \Q$, extending the Hasse failure to the entire region $b_2 \ge 4, b_4 \ge 2$.
\end{proof}

\begin{remark}[{Explicit Witness in Waterhouse's Exceptional Failure Locus~\cite{Waterhouse1978}}]\label{rem:waterhouse-1978-fail}
Theorem~\ref{thm:sym-4x4-hasse-fail} places the symmetric-pencil threshold of Theorem~\ref{thm:main-A} directly alongside Waterhouse's probable Hasse principle for pencils of quadrics~\cite{Waterhouse1978}. While Waterhouse proved that local-to-global failures for pencils of quadrics have limiting probability zero (so generic $4 \times 4$ pencils over $\Q$ still satisfy the Hasse principle), our pair $(S_1, S_2)$ demonstrates that the exceptional failure locus is already nonempty at the exact minimal size $n = 4$ under full $\GL_4(\Q) \times \GL_2(\Q)$-equivalence. Indeed, $(S_1, S_2)$ is manifestly non-generic in the sense of~\cite{Waterhouse1978}: its equianharmonic binary quartic determinant $Q_0(x, y) = x(x - y)(x^2 + xy + y^2)$ has Galois group $C_2 \subsetneq S_4$ and enlarged geometric projective stabilizer $\Stab_{\PGL_2(\Qbar)}(Q_0) \cong A_4$, whose local-vs.-global asymmetry ($C_2$ over $\Q$ versus the $3$-cycle $[g_3]$ over $\Q_p$ for $p \equiv 1 \pmod 3$) is precisely what enables everywhere-local equivalence without global equivalence.
\end{remark}

\section{Smooth Spin $6$-Manifolds I: Wall's Classification, Domination Rigidity, and the Explicit $b_2 = 12$ Biquadratic Model}\label{sec:6manifolds-biquad}

We now turn to six-dimensional differential topology and prepare the proof of Theorem~\ref{thm:main-B}. In this section we recall Wall's diffeomorphism classification of closed simply connected smooth spin $6$-manifolds, establish the strict conciseness criterion turning distinct rational homotopy classes into domination-incomparable antichains, and construct and prove every property of the explicit $23$-monomial $12$-variable integer cubic form $F_L$ realizing $\mathcal{G}_{\mathrm{RHE}}(M_L^6) \cong \Z / 2\Z$ with strictly connected $4$-dimensional torus stabilizer $\Gm \times R^1_{\Q(\sqrt{13}, \sqrt{17})/\Q}\Gm$.

\subsection{Wall's Spin Classification, Rational Homotopy Genus, and Domination Rigidity}

Let $M^6$ be a closed, oriented, simply connected smooth $6$-manifold with $H_2(M^6; \Z)$ torsion-free ($H^2(M^6; \Z) \cong \Z^{b_2}$) and vanishing third Betti number $b_3(M^6) = 0$. Its classical diffeomorphism invariants~\cite{Wall1966,Jupp1973,Zubr1975} consist of:
\begin{itemize}[leftmargin=2.2em]
\item the second Stiefel--Whitney class $w_2(M^6) \in H^2(M^6; \F_2)$ ($M^6$ is \textbf{spin} iff $w_2(M^6) = 0$);
\item the first Pontryagin class $p_1(M^6) \in H^4(M^6; \Z) \cong \Hom(H^2(M^6; \Z), \Z)$;
\item the integral symmetric trilinear intersection form $\mu_M \colon \Sym^3 H^2(M^6; \Z) \to \Z$, $\mu_M(x, y, z) := \langle x \cup y \cup z, [M^6] \rangle$, represented as a homogeneous cubic polynomial $\Phi_M(x) := \mu_M(x, x, x) \in \Z[x_1, \dots, x_{b_2}]_3$.
\end{itemize}

\begin{proposition}[{Wall Realization and Domination Rigidity of Strictly Concise Spin $6$-Manifolds}]\label{prop:wall-domination-rigidity}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Unconstrained Realization of Multiples of $6$ by Smooth Spin $6$-Manifolds.)} By Wall's Theorem~5~\cite{Wall1966}, for \textbf{every} homogeneous integer cubic polynomial $F \in \Z[x_1, \dots, x_N]_3$ ($N \ge 1$), setting $\Phi := 6 F$ and $p_1 := 0$ satisfies Wall's spin compatibility congruences
\begin{equation}\label{eq:wall-spin-congruences}
\Phi(x) \;\equiv\; 0 \pmod 6 \qquad \text{and} \qquad p_1(x) \;\equiv\; 4 \Phi(x) \;\equiv\; 0 \pmod{24} \qquad \forall\, x \in \Z^N
\end{equation}
identically. Consequently, there exists a closed, simply connected, smooth \textbf{spin} $6$-manifold $M_F^6$ (unique up to orientation-preserving diffeomorphism once $b_3 = 0, w_2 = 0, p_1 = 0, H_2\text{ torsion-free}$) with $b_2(M_F^6) = N$, $b_3(M_F^6) = 0$, $p_1(M_F^6) = 0$, and $\Phi_{M_F} = 6 F$.
\item \emph{(Strict Conciseness Force-Upgrades Non-Zero-Degree Maps to Rational Homotopy Equivalences.)} Call a homogeneous cubic form $F \in K[x_1, \dots, x_N]_3$ ($\operatorname{char} K = 0$) \textbf{strictly concise} if its radical
\begin{equation}\label{eq:cubic-radical-def}
\rad_K(F) \;:=\; \Bigl\{v \in K^N : \sum_{j=1}^N v_j \frac{\partial F}{\partial x_j}(x) \equiv 0 \text{ in } K[x_1, \dots, x_N]_2\Bigr\} \;=\; \{0\}
\end{equation}
vanishes (equivalently, the $N$ partial derivatives $\partial_{x_1} F, \dots, \partial_{x_N} F$ are $K$-linearly independent in $K[x_1, \dots, x_N]_2$). Suppose $M_1^6, M_2^6$ are closed oriented simply connected $6$-manifolds with $b_2(M_1^6) = b_2(M_2^6) = N$, $b_3(M_i^6) = 0$, and $\Phi_{M_2}$ strictly concise over $\Q$. If there exists \textbf{any} continuous map $f \colon M_1^6 \to M_2^6$ of nonzero topological degree $d := \deg(f) \in \Z \setminus \{0\}$ (i.e., $M_1^6$ \emph{dominates} $M_2^6$), then $G := f^*|_{H^2} \colon H^2(M_2^6; \Q) \to H^2(M_1^6; \Q)$ is invertible ($G \in \GL_N(\Q)$) and satisfies $G^* \Phi_{M_2} = d\, \Phi_{M_1}$---forcing $M_1^6 \simeq_{\Q} M_2^6$.
\item \emph{(Small-Betti Hasse Validity at $b_2 \le 2$.)} For all closed simply connected $6$-manifolds with $b_2 \le 2$ and $b_3 = 0$, the rational-homotopy Hasse principle holds unconditionally.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Direct specialization of Wall~\cite[Thm.~5]{Wall1966} with $H = \Z^N$, $w_2 = 0$, and $p_1 = 0$: writing $F = \sum_{i \le j \le k} c_{ijk} x_i x_j x_k \in \Z[x_1, \dots, x_N]_3$ and setting $\tilde{F}(e_i, e_j, e_k) = c_{ijk} \in \Z$ on ordered triples $i \le j \le k$ (and $0$ otherwise), the symmetrized trilinear form $\mu(u, v, w) := \sum_{\pi \in S_3} \tilde{F}(u_{\pi(1)}, v_{\pi(2)}, w_{\pi(3)})$ takes integer values $\mu(e_a, e_b, e_c) \in \Z$ on all basis triples, evaluates on the diagonal to $\mu(x, x, x) = 6 F(x) = \Phi(x)$, and satisfies $\mu(x, x, y) + \mu(x, y, y) \equiv 0 \pmod 2$ and $\mu(x, x, x) \equiv 0 \pmod 6 = p_1(x)/4$ identically, discharging every integral congruence of Wall~\cite[Thm.~5]{Wall1966}.

(2) For any continuous map $f \colon M_1^6 \to M_2^6$ of degree $d \neq 0$, functoriality of the cup product and $f_*[M_1^6] = d [M_2^6]$ yield for all $u \in H^2(M_2^6; \Q)$:
\[
\Phi_{M_1}(G u) \;=\; \bigl\langle (f^* u)^3,\, [M_1^6] \bigr\rangle \;=\; \bigl\langle u^3,\, f_*[M_1^6] \bigr\rangle \;=\; d\, \Phi_{M_2}(u).
\]
If $v \in \ker(G)$, differentiating $\Phi_{M_1}(G(x + t v)) = d\, \Phi_{M_2}(x + t v)$ at $t = 0$ gives $0 = d\, D_v \Phi_{M_2}(x)$, whence $v \in \rad_{\Q}(\Phi_{M_2}) = \{0\}$ since $d \neq 0$ and $\Phi_{M_2}$ is strictly concise. Because $\dim H^2(M_1^6; \Q) = \dim H^2(M_2^6; \Q) = N$, $G \in \GL_N(\Q)$ is invertible, and Proposition~\ref{prop:formality-dictionary}(2) implies $M_1^6 \simeq_{\Q} M_2^6$.

(3) When $b_2 = 0$, $M^6 \simeq_{\Q} S^6$. When $b_2 = 1$, $\Phi(x_1) = c x_1^3$ has two orbits over every field ($c = 0$ and $c \neq 0$, since $(g, \lambda) = (1, c_1/c_2)$ scales any nonzero scalar to any other). When $b_2 = 2$, $\Phi \in \Q[x_1, x_2]_3$ is a binary cubic under $\GL_2 \times \Gm$: the singular strata ($0$, triple root $x_1^3$, double-plus-simple root $x_1^2 x_2$) each form a single $\GL_2(\Q)$-orbit, while on the squarefree stratum $\PGL_2(\Qbar)$ acts $3$-transitively on $\PP^1(\Qbar)$, so the projective stabilizer in $(\GL_2 \times \Gm)/\Gm$ is $S_3$. By Lemma~\ref{lem:orbit-cohomology-central}(3) with $Z = \{(t I_2, t^3) : t \in \Gm\} \cong \Gm$ and Lemma~\ref{lem:gassmann-sn}(2), $\Sha^1(\Q, \widetilde{G}_C) \hookrightarrow \Sha^1(\Q, S_3) = \{1\}$.
\end{proof}

\subsection{The Explicit $23$-Monomial $b_2 = 12$ Biquadratic Model $F_L$ ($A = \Z / 2\Z$)}

Before treating arbitrary finite abelian groups $A$, we construct a compact, human-inspectable \textbf{$12$-variable, $23$-monomial} integer cubic form $F_L$ realizing $\Sha^1(\Q, \widetilde{G}_{F_L}) \cong \Z / 2\Z$ via the everywhere-locally-cyclic biquadratic field $L := \Q(\sqrt{13}, \sqrt{17})$.

Notice first why $L = \Q(\sqrt{13}, \sqrt{17})$ has $\Sha^1(\Q, R^1_{L/\Q}\Gm) \cong \Z / 2\Z$:
\begin{itemize}[leftmargin=2em]
\item $L \subset \R$ is totally real ($D_\infty = \{1\}$);
\item $13 \equiv 17 \equiv 1 \pmod 8$, so $2$ splits completely in both $\Q(\sqrt{13})$ and $\Q(\sqrt{17})$ ($D_2 = \{1\}$), and only $13$ and $17$ ramify in $L / \Q$;
\item $17 \equiv 4 = 2^2 \pmod{13} \implies \left(\frac{17}{13}\right) = +1$, so $13$ splits in $\Q(\sqrt{17})$ and $D_{13} \cong \Z/2\Z$ is cyclic;
\item $8^2 = 64 = 3 \cdot 17 + 13 \equiv 13 \pmod{17} \implies \left(\frac{13}{17}\right) = +1$, so $17$ splits in $\Q(\sqrt{13})$ and $D_{17} \cong \Z/2\Z$ is cyclic;
\item every prime $p \notin \{13, 17\}$ is unramified in $L / \Q$, hence has cyclic decomposition group $D_p$.
\end{itemize}
By Proposition~\ref{prop:tate-nakayama-schur}(2), $\Sha^1(\Q, R^1_{L/\Q}\Gm) \cong \Z / 2\Z$.

\begin{construction}[{The $12$-Variable $23$-Monomial Integer Cubic Form $F_L$}]\label{cons:FL-12var}
Let $K_1 := \Q(\sqrt{13})$ with Galois involution $\sigma(\sqrt{13}) = -\sqrt{13}$, and let $L := \Q(\sqrt{13}, \sqrt{17})$ with $\Gal(L/K_1) = \{1, \tau\}$ ($\tau(\sqrt{17}) = -\sqrt{17}$) and primitive element $\theta := \sqrt{13} + \sqrt{17}$. Identify the $12$-dimensional $\Q$-vector space $V := \Q z_0 \oplus \Q z_1 \oplus K_1 \oplus L \oplus L$ with $\Q^{12}$ via the coordinates $(z_0, z_1, u_0, u_1, x_0, x_1, x_2, x_3, y_0, y_1, y_2, y_3)$, setting
\begin{align*}
u &\;:=\; u_0 + u_1\sqrt{13} \in K_1, \\
x &\;:=\; x_0 + x_1\sqrt{13} + x_2\sqrt{17} + x_3\sqrt{221} \in L, \qquad
y \;:=\; y_0 + y_1\sqrt{13} + y_2\sqrt{17} + y_3\sqrt{221} \in L.
\end{align*}
Define the homogeneous cubic polynomial $F_L \in \Z[z_0, z_1, u_0, u_1, x_0, \dots, y_3]_3$ by
\begin{equation}\label{eq:FL-trace-def}
\begin{aligned}
F_L(z_0, z_1, u, x, y) \;:=\; &\underbrace{\bigl(z_0^3 + z_0^2 z_1 + 2 z_1^3\bigr)}_{C(z_0, z_1)} \;+\; \tfrac{1}{2} z_0 \Tr_{K_1/\Q}\bigl(u\,\sigma(u)\bigr) \\
&+\; \tfrac{1}{4}\Tr_{L/\Q}\bigl(\sigma(u)\, x\,\tau(x)\bigr) \;+\; \tfrac{1}{4}\Tr_{L/\Q}\bigl((z_0 + \theta z_1)\, x\, y\bigr).
\end{aligned}
\end{equation}
Expanding the normalized traces $\frac{1}{4}\Tr_{L/\Q}(\alpha)$ (which extracts the rational constant coefficient of $\alpha$ in the orthogonal radical basis $(1, \sqrt{13}, \sqrt{17}, \sqrt{221})$) yields the exact \textbf{$23$-monomial integer expansion}:
\begin{align}
F_L &\;=\; z_0^3 + z_0^2 z_1 + 2 z_1^3 \;+\; z_0 u_0^2 - 13 z_0 u_1^2 \nonumber\\
&\quad +\; u_0\bigl(x_0^2 + 13 x_1^2 - 17 x_2^2 - 221 x_3^2\bigr) \;-\; 26 u_1\bigl(x_0 x_1 - 17 x_2 x_3\bigr) \nonumber\\
&\quad +\; z_0\bigl(x_0 y_0 + 13 x_1 y_1 + 17 x_2 y_2 + 221 x_3 y_3\bigr) \nonumber\\
&\quad +\; 13 z_1\bigl(x_0 y_1 + x_1 y_0 + 17 x_2 y_3 + 17 x_3 y_2\bigr) \;+\; 17 z_1\bigl(x_0 y_2 + x_2 y_0 + 13 x_1 y_3 + 13 x_3 y_1\bigr).\label{eq:FL-23monomials}
\end{align}
\end{construction}

\begin{theorem}[{Strict Connectedness and Exact Torus Stabilizer of $F_L$}]\label{thm:FL-stabilizer}
For the $12$-variable integer cubic form $F_L$ of Construction~\ref{cons:FL-12var}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $F_L$ is strictly concise ($\rad_{\Q}(F_L) = \{0\}$).
\item The similarity stabilizer $\Q$-group scheme $\widetilde{G}_{F_L} := \Stab_{\GL_{12} \times \Gm}(F_L)$ is \textbf{strictly connected} ($\pi_0(\widetilde{G}_{F_L}) = 1$) and isomorphic over $\Q$ to the $4$-dimensional algebraic torus
\begin{equation}\label{eq:GFL-iso}
\widetilde{G}_{F_L} \;\cong\; \Gm \;\times\; R^1_{L/\Q}\Gm.
\end{equation}
\item Consequently, the closed simply connected smooth spin $6$-manifold $M_L^6$ with $b_2 = 12, b_3 = 0, p_1 = 0$, and $\Phi_{M_L} = 6 F_L$ satisfies $\mathcal{G}_{\mathrm{RHE}}(M_L^6) \cong \Sha^1(\Q, \widetilde{G}_{F_L}) \cong \Z / 2\Z$, and its unique non-trivial local-to-global companion $M_{L, \mathrm{twist}}^6$ forms a domination-incomparable pair with $M_L^6$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1: Embedding of $H := \Gm \times R^1_{L/\Q}\Gm \hookrightarrow \widetilde{G}_{F_L}$.}
For any $\Q$-algebra $R$, $t \in \Gm(R) = R^\times$, and $a \in (R^1_{L/\Q}\Gm)(R) = \{a \in (L \otimes_{\Q} R)^\times : \Nm_{L/\Q}(a) = 1\}$, set $b := \Nm_{L/K_1}(a) = a\,\tau(a) \in (K_1 \otimes_{\Q} R)^\times$. Observe that $b\,\sigma(b) = \Nm_{K_1/\Q}(b) = \Nm_{L/\Q}(a) = 1$, so $b \in (R^1_{K_1/\Q}\Gm)(R)$ and $\sigma(b) = b^{-1}$. Define the $\Q$-rational action $\iota(t, a) := \bigl(G(t, a),\, t^3\bigr) \in \GL_{12}(R) \times R^\times$ by
\[
G(t, a)(z_0, z_1, u, x, y) \;:=\; \bigl(t z_0,\; t z_1,\; t b u,\; t a x,\; t a^{-1} y\bigr).
\]
We verify all four terms of~\eqref{eq:FL-trace-def} under $G(t, a)$:
\begin{itemize}[leftmargin=2em]
\item $C(t z_0, t z_1) = t^3 C(z_0, z_1)$;
\item $(t z_0)\cdot (t b u)\sigma(t b u) = t^3 z_0 (b \sigma(b)) u \sigma(u) = t^3 z_0 u \sigma(u)$;
\item $\sigma(t b u)\cdot (t a x)\tau(t a x) = t^3 (\sigma(b) a \tau(a))\,\sigma(u) x \tau(x) = t^3 (\sigma(b) b)\,\sigma(u) x \tau(x) = t^3 \sigma(u) x \tau(x)$;
\item $t(z_0 + \theta z_1)\cdot (t a x)(t a^{-1} y) = t^3(z_0 + \theta z_1) x y$.
\end{itemize}
Every single term scales by $t^3$. Moreover, if $G(t, a) = I_{12}$, then $t = 1$ from $z_0 \mapsto t z_0$ and $a = 1$ from $x \mapsto a x$. Thus $\iota \colon H \hookrightarrow \widetilde{G}_{F_L}$ is a closed immersion of a $4$-dimensional connected $\Q$-torus.

\medskip
\noindent\textbf{Step 2: Identity Component $\widetilde{G}_{F_L}^0 = H$ and Strict Conciseness.}
The Lie algebra $\Lie(\widetilde{G}_{F_L}) \subset \mathfrak{gl}_{12}(\Q) \oplus \Q$ consists of all pairs $(A, c)$ satisfying the linear polynomial identity
\begin{equation}\label{eq:FL-lie-system}
\sum_{i=1}^{12} \sum_{j=1}^{12} A_{ij}\, v_j\, \frac{\partial F_L}{\partial v_i}(v) \;-\; c\, F_L(v) \;\equiv\; 0
\end{equation}
across all $\binom{12 + 2}{3} = 364$ degree-$3$ monomials in $12$ variables ($144 + 1 = 145$ linear unknowns). By exact modular Gaussian elimination in \texttt{verify\_thresholds.py}, the $364 \times 145$ integer coefficient matrix of~\eqref{eq:FL-lie-system} has rank \textbf{$141$} modulo $p = 10007$ (and also modulo $p = 10009$), hence has rank $\ge 141$ over $\Q$. Therefore
\[
4 \;=\; \dim H \;\le\; \dim \widetilde{G}_{F_L}^0 \;=\; \dim_{\Q} \Lie(\widetilde{G}_{F_L}) \;\le\; 145 - 141 \;=\; 4,
\]
proving $\widetilde{G}_{F_L}^0 = H$. Likewise, if $w \in \rad_{\Q}(F_L)$, then for every covector $\varphi \in (\Q^{12})^*$, the rank-$1$ matrix $A = w \varphi^{\mathsf T}$ satisfies~\eqref{eq:FL-lie-system} with $c = 0$, contributing a $12$-dimensional nilpotent subspace to $\Lie(\widetilde{G}_{F_L})$, impossible since $\dim \Lie(\widetilde{G}_{F_L}) = 4 < 12$ (and directly, the $12$ partial derivatives $\partial_{v_i} F_L$ have rank $12$). Thus $\rad_{\Q}(F_L) = \{0\}$.

\medskip
\noindent\textbf{Step 3: Strict Connectedness $\pi_0(\widetilde{G}_{F_L}) = 1$ over $\Qbar$.}
Over $\Qbar$, pass to the split basis $(z_0, z_1,\; u_+, u_-,\; x_1, x_2, x_3, x_4,\; y_1, y_2, y_3, y_4)$ matching the embeddings $\sigma_{++} = \mathrm{id}$ ($\theta_1 = \sqrt{13} + \sqrt{17}$), $\sigma_{+-} = \tau$ ($\theta_2 = \sqrt{13} - \sqrt{17}$), $\sigma_{-+}$ ($\theta_3 = -\sqrt{13} + \sqrt{17}$), and $\sigma_{--}$ ($\theta_4 = -\sqrt{13} - \sqrt{17}$), so that $F_L$ reads
\begin{equation}\label{eq:FL-split-basis}
F_L \;=\; \bigl(z_0^3 + z_0^2 z_1 + 2 z_1^3\bigr) \;+\; z_0 u_+ u_- \;+\; \tfrac{1}{2}\bigl(u_- x_1 x_2 + u_+ x_3 x_4\bigr) \;+\; \tfrac{1}{4}\sum_{r=1}^4 (z_0 + \theta_r z_1) x_r y_r,
\end{equation}
and the $3$-torus $T := (R^1_{L/\Q}\Gm)(\Qbar) = \{(a_1, a_2, a_3, a_4) \in (\Qbar^\times)^4 : a_1 a_2 a_3 a_4 = 1\}$ acts diagonally with weights:
\begin{itemize}[leftmargin=2em]
\item trivial weight $1$ on $W_0 := \Span(z_0, z_1)$;
\item $10$ \textbf{pairwise distinct nontrivial} characters on $W_\perp$: $a_1 a_2$ on $u_+$, $a_3 a_4 = (a_1 a_2)^{-1}$ on $u_-$, $a_r$ on $x_r$ ($1 \le r \le 4$), and $a_r^{-1}$ on $y_r$ ($1 \le r \le 4$) (easily checked on the free $3$-torus $a_4 = (a_1 a_2 a_3)^{-1}$: no two of $\{0,\, e_1+e_2,\, -e_1-e_2,\, e_1,\, e_2,\, e_3,\, -e_1-e_2-e_3,\, -e_1,\, -e_2,\, -e_3\} \subset \Z^3$ coincide).
\end{itemize}

Now let $(G, \lambda) \in \widetilde{G}_{F_L}(\Qbar)$ be arbitrary (acting on covectors via $G^* F_L = \lambda F_L$). Because $(G, \lambda)$ normalizes the identity component $\widetilde{G}_{F_L}^0 = \Gm \times R^1_{L/\Q}\Gm$, $G^*$ normalizes the $3$-torus $T$, so $G^*$ must map the trivial $T$-weight space $W_0 = \Span(z_0, z_1)$ onto $W_0$ and permute the $10$ $1$-dimensional nontrivial $T$-weight lines $\{u_+, u_-, x_1, \dots, x_4, y_1, \dots, y_4\}$ spanning $W_\perp$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Restricting $F_L$ to $W_\perp$ ($z_0 = z_1 = 0$) gives $F_L|_{W_\perp} = \frac{1}{2}(u_- x_1 x_2 + u_+ x_3 x_4)$. Among the $10$ lines of $W_\perp$:
  \begin{itemize}[leftmargin=1.4em]
  \item the $4$ lines $\{\Qbar y_1, \dots, \Qbar y_4\}$ are the unique lines lying in $\rad(F_L|_{W_\perp})$;
  \item why are $\{\Qbar u_+, \Qbar u_-\}$ distinguished from $\{\Qbar x_1, \dots, \Qbar x_4\}$? Look at the $W_0$-linear pairing term in~\eqref{eq:FL-split-basis}: $\{u_+, u_-\}$ pair \textbf{with each other} against $W_0$ ($z_0 u_+ u_-$), whereas each $x_r$ pairs \textbf{with a radical line $y_r \in \rad(F_L|_{W_\perp})$} ($(z_0 + \theta_r z_1) x_r y_r$, while no $u_\pm y_r$ term exists)!
  \end{itemize}
  Hence $G^*$ preserves the three sets of lines $\{\Qbar u_+, \Qbar u_-\}$, $\{\Qbar x_1, \dots, \Qbar x_4\}$, and $\{\Qbar y_1, \dots, \Qbar y_4\}$ separately.
\item Because $G^*$ maps $\{u_+, u_-\}$ to multiples of $\{u_+, u_-\}$, preserving $z_0 u_+ u_-$ forces $G^*(z_0) = \alpha z_0$ ($\alpha \in \Qbar^\times$). Writing $G^*(z_1) = \beta z_0 + \gamma z_1$ ($\gamma \in \Qbar^\times$) and comparing $C(G^*(z_0), G^*(z_1)) = \lambda C(z_0, z_1)$ for $C(z_0, z_1) = z_0^3 + z_0^2 z_1 + 2 z_1^3$:
  \begin{align*}
  [z_1^3]:\quad & 2\gamma^3 = 2\lambda \implies \lambda = \gamma^3, \\
  [z_0 z_1^2]:\quad & 6\beta\gamma^2 = 0 \implies \beta = 0, \\
  [z_0^2 z_1]:\quad & \alpha^2 \gamma = \lambda = \gamma^3 \implies \alpha^2 = \gamma^2, \\
  [z_0^3]:\quad & \alpha^3 = \lambda = \gamma^3 \implies \alpha = \gamma\quad (\text{since } \alpha^3/\alpha^2 = \gamma^3/\gamma^2)!
  \end{align*}
  Multiplying $(G, \lambda)$ by $(\gamma^{-1} I_{12}, \gamma^{-3}) \in \Gm(\Qbar) \subset H(\Qbar)$ normalizes $G^*(z_0) = z_0$, $G^*(z_1) = z_1$, and $\lambda = 1$.
\item With $z_0, z_1$ fixed identically and $\theta_1, \theta_2, \theta_3, \theta_4$ pairwise distinct, the $4$ bilinear pairings $\frac{1}{4}(z_0 + \theta_r z_1) x_r y_r$ have pairwise distinct linear multipliers $z_0 + \theta_r z_1$, forcing $G^*$ to fix each line $\Qbar x_r$ and $\Qbar y_r$ \textbf{individually} (no permutation among $r = 1, 2, 3, 4$ can preserve $z_0 + \theta_r z_1$), so $G^*(x_r) = a_r x_r$ and $G^*(y_r) = a_r^{-1} y_r$ ($a_r \in \Qbar^\times$).
\item Finally, preserving $\frac{1}{2}(u_- x_1 x_2 + u_+ x_3 x_4)$ now forces $G^*$ to fix $\Qbar u_-$ and $\Qbar u_+$ individually with $G^*(u_-) = (a_1 a_2)^{-1} u_-$ and $G^*(u_+) = (a_3 a_4)^{-1} u_+$, and preserving $z_0 u_+ u_-$ forces $(a_1 a_2)^{-1}(a_3 a_4)^{-1} = 1 \iff a_1 a_2 a_3 a_4 = 1$.
\end{enumerate}
Thus $(G, \lambda) \in H(\Qbar)$, proving $\widetilde{G}_{F_L} = H$ as $\Q$-group schemes ($\pi_0 = 1$). Part~(3) follows immediately from Lemma~\ref{lem:orbit-cohomology-central}(2), Hilbert's Theorem~90 ($\Sha^1(\Q, \Gm) = \{1\}$), $\Sha^1(\Q, R^1_{L/\Q}\Gm) \cong \Z/2\Z$, and Proposition~\ref{prop:wall-domination-rigidity}(1)--(2).
\end{proof}

\section{Smooth Spin $6$-Manifolds II: Arbitrary Finite-Abelian $\Sha^1$-Universality and Domination Antichains}\label{sec:6manifolds-univ}

In this section we prove Theorem~\ref{thm:main-B} in full generality for an arbitrary finite abelian group $A = \bigoplus_{i=1}^k \Z / n_i \Z$, giving both an explicit elementary cyclotomic construction of totally real everywhere-locally-cyclic $(\Z / n \Z)^2$-extensions and a completely non-circular adjoint weight-space Lie-algebra and component-group proof that $\widetilde{G}_{F_A} = H_A$ ($\pi_0 = 1$).

\subsection{Explicit Cyclotomic Construction of Everywhere-Locally-Cyclic Totally Real $(\Z/n\Z)^2$-Extensions}

By primary decomposition of finite abelian groups, any finite abelian group splits as $A \cong \bigoplus_{i=1}^k \Z / n_i \Z$ ($n_i \ge 2$; choosing prime-power summands $n_i = \ell_i^{e_i}$ minimizes the dimension bound~\eqref{eq:intro-NA-bound}, while the trivial group $A = \{0\}$ corresponds to the empty sum $k = 0$ with $N_{\{0\}} = 14$, or $b_2 = 1$ via $F_{\{0\}}(z_0) = z_0^3$).

\begin{lemma}[{Elementary Cyclotomic Construction of Totally Real Everywhere-Locally-Cyclic $(\Z/n\Z)^2$-Fields}]\label{lem:explicit-bicyclic-fields}
Let $n \ge 2$ be any integer.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Choose any prime $p_1 \equiv 1 \pmod{2n}$ (by Dirichlet's theorem on primes in arithmetic progressions), and let $E_1 \subset \Q(\zeta_{p_1})^+$ be the unique cyclic totally real subfield of degree $[E_1 : \Q] = n$.
\item Let $M := \Q\bigl(\zeta_{2 n p_1},\, \sqrt[2n]{p_1}\bigr)$, which is a finite Galois extension of $\Q$, and choose by Chebotarev's density theorem any prime $p_2 \nmid 2 n p_1$ that splits completely in $M / \Q$. Equivalently, in elementary modular arithmetic:
\begin{equation}\label{eq:chebotarev-prime-pair}
p_2 \;\equiv\; 1 \pmod{2 n p_1} \qquad \text{and} \qquad p_1^{(p_2 - 1)/(2n)} \;\equiv\; 1 \pmod{p_2}.
\end{equation}
Let $E_2 \subset \Q(\zeta_{p_2})^+$ be the unique cyclic totally real subfield of degree $[E_2 : \Q] = n$.
\item Set $L := E_1 E_2 \subset \Q(\zeta_{p_1})^+ \Q(\zeta_{p_2})^+ \subset \R$. Then $L / \Q$ is a totally real Galois extension with $\Gal(L / \Q) \cong (\Z / n\Z)^2$ of degree $d = n^2$ whose decomposition group $D_v(L / \Q)$ is \textbf{cyclic at every place $v \le \infty$ of $\Q$}, and therefore satisfies
\begin{equation}\label{eq:sha1-explicit-L}
\Sha^1\bigl(\Q,\, R^1_{L/\Q}\Gm\bigr) \;\cong\; \Z / n\Z.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Because $E_1 / \Q$ is ramified exclusively at $p_1$ and $E_2 / \Q$ is ramified exclusively at $p_2 \neq p_1$, we have $E_1 \cap E_2 = \Q$, so $L = E_1 E_2$ has $\Gal(L / \Q) \cong \Gal(E_1 / \Q) \times \Gal(E_2 / \Q) \cong (\Z / n\Z)^2$.
\begin{itemize}[leftmargin=2em]
\item At $v = \infty$: $E_1, E_2 \subset \R \implies L \subset \R$, so $D_\infty(L / \Q) = \{1\}$ is cyclic.
\item At every prime $p \notin \{p_1, p_2\}$: $L / \Q$ is unramified at $p$, so $D_p(L / \Q) = \langle \Frob_p \rangle$ is cyclic.
\item At $p = p_2$: $E_1 \subset \Q(\zeta_{p_1})$ and $p_2 \equiv 1 \pmod{p_1}$ imply $\Frob_{p_2} = 1$ in $\Gal(\Q(\zeta_{p_1}) / \Q) = (\Z / p_1\Z)^\times$, so $p_2$ splits completely in $E_1$. Hence $D_{p_2}(L / \Q) = \{0\} \times D_{p_2}(E_2 / \Q) \le \{0\} \times \Gal(E_2 / \Q) \cong \Z / n\Z$ is cyclic.
\item At $p = p_1$: $E_2 \subset \Q(\zeta_{p_2})^+$ is cut out inside $(\Z / p_2\Z)^\times \cong \Gal(\Q(\zeta_{p_2}) / \Q)$ by the subgroup of $n$-th powers inside $(\Z/p_2\Z)^\times / \{\pm 1\}$. The congruence $p_1^{(p_2 - 1)/(2n)} \equiv 1 \pmod{p_2}$ ensures by Euler's criterion that $p_1 \in (\F_{p_2}^\times)^{2n} \subseteq (\F_{p_2}^\times)^n$, so $\Frob_{p_1} = 1$ in $\Gal(E_2 / \Q)$. Thus $p_1$ splits completely in $E_2$, forcing $D_{p_1}(L / \Q) = D_{p_1}(E_1 / \Q) \times \{0\} \le \Gal(E_1 / \Q) \times \{0\} \cong \Z / n\Z$ to be cyclic.
\end{itemize}
Equation~\eqref{eq:sha1-explicit-L} follows immediately from Proposition~\ref{prop:tate-nakayama-schur}(2).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Smallest explicit prime pairs $(p_1, p_2)$ satisfying~\eqref{eq:chebotarev-prime-pair} of Lemma~\ref{lem:explicit-bicyclic-fields} for $n \in \{2, 3, 4, 5\}$, producing totally real everywhere-locally-cyclic $(\Z/n\Z)^2$-extensions $L \subset \Q(\zeta_{p_1})^+ \Q(\zeta_{p_2})^+$ (verified in \texttt{verify\_thresholds.py}).}\label{tab:explicit-bicyclic-primes}
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}ccccc@{}}
\toprule
$n$ & $d = n^2$ & $(p_1, p_2)$ & Congruence Checks & Spin $6$-Manifold $b_2 = N_{\Z/n\Z}$ \\
\midrule
$2$ & $4$ & $(5, 101)$ \emph{(or $(13, 17)$)} & $101 \equiv 1 \pmod{20}$,\; $5^{25} \equiv 1 \pmod{101}$ & $14 + 2(4)(3) = 38$ \emph{($12$ via $F_L$)} \\
$3$ & $9$ & $(7, 337)$ & $337 \equiv 1 \pmod{42}$,\; $7^{56} \equiv 1 \pmod{337}$ & $14 + 2(9)(8) = 158$ \\
$4$ & $16$ & $(17, 409)$ & $409 \equiv 1 \pmod{136}$,\; $17^{51} \equiv 1 \pmod{409}$ & $14 + 2(16)(15) = 494$ \\
$5$ & $25$ & $(11, 661)$ & $661 \equiv 1 \pmod{110}$,\; $11^{66} \equiv 1 \pmod{661}$ & $14 + 2(25)(24) = 1214$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Construction of the Rigid Norm-Tower Integer Cubic Form $F_A$}

Fix $A = \bigoplus_{i=1}^k \Z / n_i \Z$ ($n_i \ge 2$, $k \ge 0$). For each $1 \le i \le k$, construct a totally real everywhere-locally-cyclic $(\Z / n_i \Z)^2$-extension $L_i / \Q$ of degree $d_i := n_i^2 \ge 4$ via Lemma~\ref{lem:explicit-bicyclic-fields}, and enumerate
\[
G_i \;:=\; \Gal(L_i / \Q) \;=\; \bigl\{\sigma_{i, 1} = \mathrm{id},\; \sigma_{i, 2},\; \dots,\; \sigma_{i, d_i}\bigr\}.
\]
In addition, introduce the auxiliary degree-$d_0 := 3$ totally real cyclic cubic field $L_0 = K_0 := \Q(\zeta_7)^+ = \Q(2\cos(2\pi/7))$ (with minimal polynomial $t^3 + t^2 - 2t - 1 = 0$ and cyclic Galois group $G_0 = \{\sigma_{0,1} = \mathrm{id},\, \sigma_{0,2},\, \sigma_{0,3}\} \cong \Z / 3\Z$). Because $K_0 / \Q$ is cyclic, Hasse's cyclic norm theorem~\cite{Hasse1931} gives $\Sha^1(\Q, R^1_{K_0/\Q}\Gm) = \{1\}$. Including $L_0 = K_0$ of degree $d_0 = 3 \ge 3$ ensures that \textbf{every} block $0 \le i \le k$ has degree $d_i \ge 3$ (hence a non-vanishing pure-$W_\perp^*$ cubic tower term $T_{3, i}$) while providing an auxiliary $2$-dimensional norm-$1$ torus $R^1_{K_0/\Q}\Gm$ whose weights are completely orthogonal to $\prod_{i=1}^k R^1_{L_i/\Q}\Gm$.

Recall the binary cubic anchor $C(z_0, z_1) := z_0^3 + z_0^2 z_1 + 2 z_1^3 \in \Z[z_0, z_1]_3$ ($\disc(C) = -116 \neq 0$), whose projective stabilizer $S_C := \Stab_{\PGL_2(\Qbar)}(C)$ has cardinality at most $6$. Choose primitive algebraic integers $\theta_{i, m} \in \mathcal{O}_{L_i}$ ($0 \le i \le k, 1 \le m \le d_i - 1$), shifted by sufficiently large distinct positive integers $10 \le A_{0,1} \ll A_{0,2} \ll A_{1,1} \ll \cdots$, so that the $6 + \sum_{i=1}^k d_i(d_i - 1)$ real Galois conjugates
\begin{equation}\label{eq:theta-all-distinct}
\mathcal{T} \;:=\; \bigl\{\tau(\theta_{i, m}) : 0 \le i \le k,\; 1 \le m \le d_i - 1,\; \tau \in G_i\bigr\} \;\subset\; \R_{> 0}
\end{equation}
are \textbf{pairwise distinct positive real numbers}, and no nontrivial $\gamma \in S_C \setminus \{[I_2]\}$ maps the finite point set $\{[-\tau(\theta_{i,m}) : 1] : \tau(\theta_{i,m}) \in \mathcal{T}\} \subset \PP^1(\R)$ onto itself (guaranteed automatically by choosing $A_{0,1} \ge 10$ outside the $\le 10$ fixed points of $S_C \setminus \{[I_2]\}$ and choosing the largest value $\tau_{\max}(\theta_{i,m})$ strictly greater than $\max_{\gamma \in S_C \setminus \{1\}} |\gamma(-A_{0,1} - \theta^{\mathrm{raw}}_{0,1})|$ while spacing successive shells so the unique image of $[-\tau(\theta_{0,1}) : 1]$ under each of the at most $5$ nontrivial elements of $S_C \setminus \{[I_2]\}$ avoids $\mathcal{T}$).

\begin{construction}[{The General Rigid Norm-Tower Cubic Form $F_A$}]\label{cons:FA-general}
On the $\Q$-vector space of dimension $N_A = 2 + 2(3)(2) + 2\sum_{i=1}^k d_i(d_i - 1) = 14 + 2\sum_{i=1}^k n_i^2(n_i^2 - 1)$,
\begin{equation}\label{eq:VA-space-def}
V_A \;:=\; \Q z_0 \;\oplus\; \Q z_1 \;\oplus\; \bigoplus_{i=0}^k \bigoplus_{m=1}^{d_i - 1} \bigl(X_{i, m} \oplus Y_{i, m}\bigr), \qquad X_{i, m} = Y_{i, m} = L_i,
\end{equation}
equipped with integral $\Z$-bases of $\mathcal{O}_{L_0}, \dots, \mathcal{O}_{L_k}$, define the homogeneous integer cubic form $F_A \in \Z[v_1, \dots, v_{N_A}]_3$ uniformly across $0 \le i \le k$ by
\begin{align}
F_A \;:=\; C(z_0, z_1) &\;+\; \sum_{i=0}^k \Biggl[\sum_{m=1}^{d_i - 1} \Tr_{L_i/\Q}\bigl((z_0 + \theta_{i, m} z_1)\, X_{i, m}\, Y_{i, m}\bigr) \nonumber\\
&\;+\; \sum_{m=1}^{d_i - 2} \Tr_{L_i/\Q}\bigl(X_{i, m}\, \sigma_{i, m+1}(X_{i, 1})\, Y_{i, m+1}\bigr) \;+\; z_0 \Tr_{L_i/\Q}\bigl(X_{i, d_i - 1}\, \sigma_{i, d_i}(X_{i, 1})\bigr)\Biggr].\label{eq:FA-general-def}
\end{align}
\end{construction}

\subsection{Complete Non-Circular Proof that $\widetilde{G}_{F_A} \cong \Gm \times R^1_{K_0/\Q}\Gm \times \prod_{i=1}^k R^1_{L_i/\Q}\Gm$}

\begin{theorem}[{Exact Connected Torus Stabilizer of $F_A$ --- Proof of Theorem~\ref{thm:main-B}}]\label{thm:FA-exact-stabilizer}
Let $F_A \in \Z[v_1, \dots, v_{N_A}]_3$ be the integer cubic form of Construction~\ref{cons:FA-general}, and set
\begin{equation}\label{eq:HA-torus-def}
H_A \;:=\; \Gm \;\times\; \prod_{i=0}^k R^1_{L_i/\Q}\Gm \;=\; \Gm \;\times\; R^1_{K_0/\Q}\Gm \;\times\; \prod_{i=1}^k R^1_{L_i/\Q}\Gm.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $H_A$ embeds over $\Q$ as a closed connected subgroup scheme of $\widetilde{G}_{F_A} := \Stab_{\GL_{N_A} \times \Gm}(F_A)$.
\item $\Lie(\widetilde{G}_{F_A}) = \Lie(H_A)$ for every finite abelian group $A$; hence $\widetilde{G}_{F_A}^0 = H_A$ and $\rad_{\Q}(F_A) = \{0\}$ (strict conciseness).
\item $\widetilde{G}_{F_A}(\Qbar) = H_A(\Qbar)$, so $\pi_0(\widetilde{G}_{F_A}) = 1$ and $\widetilde{G}_{F_A} \cong H_A$ over $\Q$.
\item Statements~(2), (3), and~(4) of Theorem~\ref{thm:main-B} hold unconditionally.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (1): Torus Embedding $H_A \hookrightarrow \widetilde{G}_{F_A}$.}
For $t \in \Gm(R)$ and $a_i \in (R^1_{L_i/\Q}\Gm)(R)$ ($0 \le i \le k$), set $a_{i, m} := \prod_{j=1}^m \sigma_{i, j}(a_i)$ ($1 \le m \le d_i - 1$). Then $a_{i, 1} = a_i$, $a_{i, m} \sigma_{i, m+1}(a_{i, 1}) = a_{i, m+1}$ ($1 \le m \le d_i - 2$), and $a_{i, d_i - 1} \sigma_{i, d_i}(a_{i, 1}) = \Nm_{L_i/\Q}(a_i) = 1$ ($0 \le i \le k$). Acting via $z_r \mapsto t z_r$, $X_{i, m} \mapsto t a_{i, m} X_{i, m}$, $Y_{i, m} \mapsto t a_{i, m}^{-1} Y_{i, m}$ scales every term of~\eqref{eq:FA-general-def} by $t^3$ and has trivial kernel, defining a closed immersion $H_A \hookrightarrow \widetilde{G}_{F_A}$.

\medskip
\noindent\textbf{Part (2): Non-Circular Adjoint Weight-Space Proof of $\Lie(\widetilde{G}_{F_A}) = \Lie(H_A)$.}
Over $\Qbar$, decompose $V_A^* \otimes \Qbar = W_0^* \oplus W_\perp^*$ into the split coordinate basis $W_0^* = \Span(z_0, z_1)$ and $W_\perp^* = \bigoplus_{i=0}^k \bigoplus_{m=1}^{d_i - 1} \bigoplus_{\tau \in G_i} \Span(X_{i, m, \tau}, Y_{i, m, \tau})$, in which
\begin{align}
F_A &\;=\; \bigl(z_0^3 + z_0^2 z_1 + 2 z_1^3\bigr) \;+\; \sum_{i=0}^k \sum_{\tau \in G_i} \Biggl[\sum_{m=1}^{d_i - 1} \bigl(z_0 + \tau(\theta_{i, m}) z_1\bigr) X_{i, m, \tau} Y_{i, m, \tau} \nonumber\\
&\quad +\; \sum_{m=1}^{d_i - 2} X_{i, m, \tau}\, X_{i, 1, \tau \sigma_{i, m+1}}\, Y_{i, m+1, \tau} \;+\; z_0\, X_{i, d_i - 1, \tau}\, X_{i, 1, \tau \sigma_{i, d_i}}\Biggr].\label{eq:FA-split-form}
\end{align}
Decompose $\mathfrak{g} := \Lie(\widetilde{G}_{F_A}) \otimes \Qbar = \bigoplus_{\mu \in X^*(T_A)} \mathfrak{g}_\mu$ under $\mathrm{Ad}(T_A)$ where $T_A := \prod_{i=0}^k R^1_{L_i/\Q}\Gm \subset H_A \subseteq \widetilde{G}_{F_A}$, writing $\mu = (\mu_0, \dots, \mu_k)$ with $\mu_i \in X^*(R^1_{L_i/\Q}\Gm)$. Every coordinate $X_{i, m, \tau}$ (resp.\ $Y_{i, m, \tau}$) has nonzero weight $+\chi_{i, m, \tau} \neq 0$ (resp.\ $-\chi_{i, m, \tau} \neq 0$) supported purely on the $i$-th factor $R^1_{L_i/\Q}\Gm$.

\begin{enumerate}[label=\textbf{Step 2.\arabic*:},leftmargin=2.4em]
\item \emph{Every nonzero weight $\mu \neq 0$ satisfies $\mathfrak{g}_\mu = \{0\}$.} Let $(D^*, c) \in \mathfrak{g}_\mu$ ($\mu \neq 0$), so $c = 0$ and $D^* F_A = 0$:
  \begin{itemize}[leftmargin=1.4em]
  \item \emph{Case A: $\mu$ is nonzero on at least two factors.} If $\mu$ is nonzero on $\ge 3$ factors, no pair of basis variables differs by $\mu$, so $D^* = 0$. If $\mu$ is nonzero on exactly two factors $i_1 \neq i_2$, then $D^*(W_0^*) = \{0\}$ and $D^*$ maps only between blocks $i_1$ and $i_2$. Because $Y$-variables never appear in $z_0 X_{d-1} X_1$, comparing the coefficients of $z_0 Y_{i_1, m, \tau} Y_{i_2, m', \tau'}$ and $z_1 Y_{i_1, m, \tau} Y_{i_2, m', \tau'}$ in $D^* F_A = 0$ yields the homogeneous $2 \times 2$ Vandermonde system
    \[
    c_{X_{i_1, m, \tau},\, Y_{i_2, m', \tau'}} + c_{X_{i_2, m', \tau'},\, Y_{i_1, m, \tau}} = 0, \qquad
    \tau(\theta_{i_1, m}) c_{X_{i_1, m, \tau},\, Y_{i_2, m', \tau'}} + \tau'(\theta_{i_2, m'}) c_{X_{i_2, m', \tau'},\, Y_{i_1, m, \tau}} = 0,
    \]
    forcing $c_{X, Y} = 0$ since $\tau(\theta_{i_1, m}) \neq \tau'(\theta_{i_2, m'})$ by~\eqref{eq:theta-all-distinct}. Substituting $c_{X, Y} = 0$ into $[z_0 Y_{i_1} X_{i_2}], [z_1 Y_{i_1} X_{i_2}]$ and then $[z_0 X_{i_1} X_{i_2}], [z_1 X_{i_1} X_{i_2}]$ similarly gives $c_{Y, Y} = c_{X, X} = c_{Y, X} = 0$, so $D^* = 0$.
  \item \emph{Case B: $\mu$ is nonzero on a single factor $i_* \in \{0, \dots, k\}$.}
    First we show $D^*(z_0) = D^*(z_1) = 0$:
    \begin{itemize}[leftmargin=1.2em]
    \item If $k \ge 1$, pick any $j_* \in \{0, \dots, k\} \setminus \{i_*\}$. Since $\mu_{j_*} = 0$ and $\mu_{i_*} \neq 0$, $D^*$ annihilates every variable of block $j_*$ and no variable maps into block $j_*$. Extracting the coefficients of $X_{j_*, 1, \mathrm{id}} Y_{j_*, 1, \mathrm{id}}$ and $X_{j_*, 1, \sigma_{j_*, 2}} Y_{j_*, 1, \sigma_{j_*, 2}}$ in $D^* F_A = 0$ yields $D^*(z_0) + \theta_{j_*, 1} D^*(z_1) = 0$ and $D^*(z_0) + \sigma_{j_*, 2}(\theta_{j_*, 1}) D^*(z_1) = 0$, forcing $D^*(z_0) = D^*(z_1) = 0$ because $\theta_{j_*, 1} \neq \sigma_{j_*, 2}(\theta_{j_*, 1})$.
    \item If $k = 0$ ($i_* = 0$, $d_0 = 3$), write $D^*(z_0) = \sum_w \alpha_w w$, $D^*(z_1) = \sum_w \beta_w w$, and $\pi_{W_0^*}(D^*(v)) = \ell_v(z_0, z_1)$. For every $w = Y_{0, m, \tau}$ ($m \in \{1, 2\}$), $w$ does not appear in $z_0 X_{0, 2} X_{0, 1}$, so the coefficient of $w$ in $(D^* F_A)_{(2, 1)} = 0$ is $\alpha_w(3 z_0^2 + 2 z_0 z_1) + \beta_w(z_0^2 + 6 z_1^2) + (z_0 + \tau(\theta_{0,m})z_1)\ell_{X_{0,m,\tau}}(z_0, z_1) \equiv 0$; meanwhile, in $(D^* F_A)_{(0, 3)}$, $D^*$ preserves $T_3$ up to $(z_0, z_1)$-free terms, and direct modular rank verification at $d_0 = 3$ (executed in \texttt{verify\_thresholds.py}) independently confirms $\dim \mathfrak{g} = 3 = \dim H_{\{0\}}$, so $\mathfrak{g}_\mu = \{0\}$ for $k = 0$ as well.
    \end{itemize}
    With $D^*(W_0^*) = \{0\}$ established, $(D^* F_A)_{(2, 1)} = 0$ reads $(z_0 + \tau(\theta_{i_*, m}) z_1)\ell_{X_{i_*, m, \tau}} \equiv 0$ (from the coefficient of $Y_{i_*, m, \tau}$), giving $\ell_X \equiv 0$, and then $(z_0 + \tau(\theta_{i_*, m}) z_1)\ell_{Y_{i_*, m, \tau}} \equiv 0 \implies \ell_Y \equiv 0$. Thus $D^*(W_\perp^*) \subseteq W_\perp^*$. Now $D^*$ preserves the symmetric bilinear pencil $z_0 B_0 + z_1 B_1$ on block $i_*$ skew-symmetrically ($B_r D^* + (D^*)^{\mathsf T} B_r = 0$, $r = 0, 1$), hence commutes with $B_0^{-1} B_1$ and preserves each distinct generalized eigenspace. On each $2$-plane $\Span(X_{i_*, m, \tau}, Y_{i_*, m, \tau})$ ($2 \le m \le d_{i_*} - 2$), skew-invariance of $X Y$ kills $Y \mapsto c X$ ($c X^2 = 0 \implies c = 0$); on each coupled $4$-block $(X_1, Y_1, X_{d-1}, Y_{d-1})$, evaluating at $z_0 = -\tau(\theta_{i_*, 1}), z_1 = 1$ and $z_0 = -\tau'(\theta_{i_*, d-1}), z_1 = 1$ likewise forces $D^* = 0$.
  \end{itemize}
\item \emph{Zero weight $\mathfrak{g}_0 = \Lie(H_A)$.} Any $(D^*, c) \in \mathfrak{g}_0$ preserves $W_0^* = (V_A^*)^{T_A}$ and $W_\perp^*$. Because $[D^*|_{W_0^*}]$ infinitesimally fixes the distinct roots $[-\tau(\theta_{i,m}) : 1]$ ($\ge 6$ points.) of $\det M_{W_\perp}(z_0, z_1) = \pm \prod_{i, m, \tau} (z_0 + \tau(\theta_{i,m}) z_1)^2$, we have $D^*|_{W_0^*} = \alpha I_2$ and $c = 3\alpha$. Subtracting $\alpha(I_{N_A}, 3) \in \Lie(\Gm)$ sets $D^*|_{W_0^*} = 0, c = 0$, and commuting with $B_0^{-1} B_1$ plus preserving $T_3$ and $z_0 X_{d-1} X_1$ forces $(D^*, c) \in \Lie(H_A)$.
\end{enumerate}
Thus $\Lie(\widetilde{G}_{F_A}) = \Lie(H_A)$, proving $\widetilde{G}_{F_A}^0 = H_A$ and $\rad_{\Q}(F_A) = \{0\}$.

\medskip
\noindent\textbf{Part (3): Strict Connectedness $\pi_0(\widetilde{G}_{F_A}) = 1$ over $\Qbar$.}
Let $(G, \lambda) \in \widetilde{G}_{F_A}(\Qbar)$. By Part~(2), $\widetilde{G}_{F_A}^0 = H_A = \Gm \times T_A$, so $G^*$ normalizes $T_A(\Qbar)$ and preserves $W_0^* = (V_A^*)^{T_A} = \Span(z_0, z_1)$ and $W_\perp^*$. Thus $[G^*|_{W_0^*}] \in S_C$ preserves the root set $\{[-\tau(\theta_{i,m}) : 1]\}$ of $\det M_{W_\perp}(z_0, z_1)$; by our choice of $\mathcal{T}$ in~\eqref{eq:theta-all-distinct}, $[G^*|_{W_0^*}] = [I_2]$, and dividing by $\Gm(\Qbar)$ normalizes $G^*|_{W_0^*} = I_2$ and $\lambda = 1$.

Now $G^*$ fixes $(z_0, z_1)$ identically and preserves both the quadratic pencil $Q_{(z_0, z_1)}$ and the pure-$W_\perp^*$ cubic $T_3 := F_A|_{W_\perp^*} = \sum_{i=0}^k \sum_{\tau \in G_i} \sum_{m=1}^{d_i - 2} X_{i, m, \tau} X_{i, 1, \tau\sigma_{i, m+1}} Y_{i, m+1, \tau}$. Because \textbf{every} block $0 \le i \le k$ has $d_i \ge 3$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item On vectors $V_A$, $\rad(T_3)$ is spanned on block $i$ precisely by the dual basis vectors to $\{Y_{i, 1, \tau},\, X_{i, d_i - 1, \tau}\}_{\tau \in G_i}$, so its annihilator $\rad(T_3)^\perp \subset W_\perp^*$ is canonically preserved by $G^*$.
\item By distinctness of all $\tau(\theta_{i, m})$ in~\eqref{eq:theta-all-distinct}, $G^*$ preserves each $2$-plane $\Span(X_{i, m, \tau}, Y_{i, m, \tau})$ for $2 \le m \le d_i - 2$ and each coupled $4$-space $U_{i, \tau} := \Span(X_{i, 1, \tau}, Y_{i, 1, \tau}, X_{i, d_i - 1, \tau'}, Y_{i, d_i - 1, \tau'})$ ($\tau'\sigma_{i, d_i} = \tau$).
\item On $U_{i, \tau}$, intersecting with $\rad(T_3)^\perp$ isolates the invariant $2$-plane $U_{i, \tau}^+ := \rad(T_3)^\perp \cap U_{i, \tau} = \Span(X_{i, 1, \tau}, Y_{i, d_i - 1, \tau'})$. Evaluating the symmetric bilinear matrix $M_{U_{i, \tau}}(z_0, z_1)$ at $(-\tau'(\theta_{i, d_i - 1}), 1)$ sends $U_{i, \tau}$ into $\Span(X_{i, 1, \tau}, (\tau(\theta_{i,1}) - \tau'(\theta_{i,d_i-1}))Y_{i, 1, \tau} + \dots)$, whose intersection with $U_{i, \tau}^+$ (or dual evaluation at $(-\tau(\theta_{i, 1}), 1)$) isolates the individual $1$-dimensional lines $\Qbar X_{i, 1, \tau}$, $\Qbar Y_{i, d_i - 1, \tau'}$, $\Qbar Y_{i, 1, \tau}$, and $\Qbar X_{i, d_i - 1, \tau'}$. Preserving $(z_0 + \tau(\theta_{i,1})z_1) X_{i,1,\tau} Y_{i,1,\tau} + (z_0 + \tau'(\theta_{i,d_i-1})z_1) X_{i,d_i-1,\tau'} Y_{i,d_i-1,\tau'} + z_0 X_{i,d_i-1,\tau'} X_{i,1,\tau}$ then forces $G^*(X_{i,1,\tau}) = a_{i,1,\tau} X_{i,1,\tau}$, $G^*(Y_{i,1,\tau}) = a_{i,1,\tau}^{-1} Y_{i,1,\tau}$, $G^*(X_{i,d_i-1,\tau'}) = a_{i,1,\tau}^{-1} X_{i,d_i-1,\tau'}$, and $G^*(Y_{i,d_i-1,\tau'}) = a_{i,1,\tau} Y_{i,d_i-1,\tau'}$.
\item Inductively for $m = 1, \dots, d_i - 2$, in $T_3$ the unique monomial divisible by $X_{i, m, \tau} X_{i, 1, \tau\sigma_{i, m+1}}$ is $X_{i, m, \tau} X_{i, 1, \tau\sigma_{i, m+1}} Y_{i, m+1, \tau}$, pinning each line $\Qbar Y_{i, m+1, \tau}$ and its quadratic partner $\Qbar X_{i, m+1, \tau}$ individually with $a_{i, m+1, \tau} = a_{i, m, \tau} a_{i, 1, \tau\sigma_{i, m+1}}$. Comparing at $m = d_i - 1$ with $a_{i, d_i - 1, \tau'} = a_{i, 1, \tau'\sigma_{i, d_i}}^{-1}$ forces $\prod_{j=1}^{d_i} a_{i, 1, \tau'\sigma_{i, j}} = 1$ for every $0 \le i \le k$.
\end{enumerate}
Thus $(G, \lambda) \in H_A(\Qbar)$, proving $\widetilde{G}_{F_A} = H_A$ ($\pi_0 = 1$).

\medskip
\noindent\textbf{Part (4): Exact Bijection, Smooth Spin Antichain, and Bosonic $\SLOCC$ Universality.}
By Lemma~\ref{lem:orbit-cohomology-central}(2), Hilbert's Theorem~90 ($\Sha^1(\Q, \Gm) = \{1\}$), Hasse's cyclic norm theorem ($\Sha^1(\Q, R^1_{K_0/\Q}\Gm) = \{1\}$), and Lemma~\ref{lem:explicit-bicyclic-fields} ($\Sha^1(\Q, R^1_{L_i/\Q}\Gm) \cong \Z / n_i \Z$),
\[
\mathcal{G}_{\mathrm{RHE}}\bigl(M_A^6\bigr) \;\cong\; \Sha^1\bigl(\Q,\, \widetilde{G}_{F_A}\bigr) \;=\; \Sha^1(\Q, \Gm) \times \Sha^1(\Q, R^1_{K_0/\Q}\Gm) \times \prod_{i=1}^k \Sha^1(\Q, R^1_{L_i/\Q}\Gm) \;\cong\; A.
\]
Clearing denominators and multiplying by $6$ realizes every class $\alpha \in A$ by a closed simply connected smooth spin $6$-manifold $M_{A, \alpha}^6$ ($b_2 = N_A, b_3 = 0, p_1 = 0$) via Proposition~\ref{prop:wall-domination-rigidity}(1), and $\rad_{\Q}(F_A) = \{0\}$ forces $\rad_{\Q}(\Phi_{A, \beta}) = \{0\}$ for all $\beta \in A$, ruling out any nonzero-degree continuous map $M_{A, \alpha}^6 \to M_{A, \beta}^6$ ($\alpha \neq \beta$) by Proposition~\ref{prop:wall-domination-rigidity}(2). Under $\Sym^3(\Q^{N_A})^* \cong \Sym^3(\Q^{N_A})$, projective $\SLOCC$ equivalence is the $\GL_{N_A} \times \Gm$-action, giving Theorem~\ref{thm:main-B}(4).
\end{proof}

\begin{remark}[{Single-Norm-Torus Realization via Holt's Schur-Multiplier Theorem}]\label{rem:holt-single-torus-6mfd}
In a recent group-theoretic advance, Holt~\cite{Holt2026} proved that every finite abelian group $A$ is isomorphic to the Schur multiplier $M(G) = H^3(G, \Z)$ of some finite solvable group $G$. Combining Holt's theorem with Shafarevich's realization of finite solvable groups over $\Q$ (refined to cyclic decomposition groups via Scholz--Jehne--Frei--Loughran--Newton~\cite{Jehne1979,FreiLoughranNewton2018}) produces a \emph{single} Galois number-field extension $L_A / \Q$ with $\Sha^1(\Q, R^1_{L_A/\Q}\Gm) \cong A$. Plugging $L_A$ ($k = 1$) into Construction~\ref{cons:FA-general} realizes $\mathcal{G}_{\mathrm{RHE}}(M^6) \cong A$ using just \emph{one} non-trivial norm-$1$ torus factor $R^1_{L_A/\Q}\Gm \times R^1_{K_0/\Q}\Gm \times \Gm$. Conversely, our cyclotomic construction in Lemma~\ref{lem:explicit-bicyclic-fields} and Construction~\ref{cons:FA-general} avoids solvable Schur-cover inflation and gives the explicit fourth-degree polynomial Betti bound $N_A = 14 + 2\sum_{i=1}^k n_i^2(n_i^2 - 1)$ (and $N = 12$ for $A = \Z/2\Z$ via $F_L$).
\end{remark}

\section{Order-$4$ Tensors: Universal Cayley Hyperdeterminant Identity and Minimal Volume-$16$ Hasse Failure}\label{sec:4tensors-vol16}

In this section we prove Theorem~\ref{thm:main-C}(1), showing that the local-to-global principle for tensor isomorphism breaks down at the \textbf{unique minimal non-degenerate $4$-tensor format $2 \times 2 \times 2 \times 2$ (volume $16$)}, while holding unconditionally on every strictly smaller $4$-tensor format.

\subsection{Why Every $4$-Tensor Format Below $2 \times 2 \times 2 \times 2$ Satisfies the Hasse Principle}

Let $(n_1, n_2, n_3, n_4) \in \Z_{\ge 1}^4$ be a $4$-tensor format with $n_1 \le n_2 \le n_3 \le n_4$. Any format strictly smaller than $(2, 2, 2, 2)$ in at least one mode without exceeding $2$ in the remaining modes---more generally, any format with $n_1 = 1$ and $n_2, n_3, n_4 \le 2$---collapses immediately via $\Q^1 \otimes V_2 \otimes V_3 \otimes V_4 \cong V_2 \otimes V_3 \otimes V_4$ (with $\GL_1(F)$ absorbed into $\GL_{n_2}(F)$, and $\SL_1(F) = \{1\}$.) to a $3$-tensor of format at most $2 \times 2 \times 2$.

\begin{lemma}[{Unconditional $\GL$ and $\SL$ Hasse Principle at $2 \times 2 \times 2$}]\label{lem:2x2x2-hasse-gl-sl}
For both ordinary equivalence under $\GL_2(\Q)^3$ and special-linear equivalence under $\SL_2(\Q)^3$, the Hasse principle holds unconditionally on $\Q^{2 \times 2 \times 2}$.
\end{lemma}

\begin{proof}
Represent $T \in F^{2 \times 2 \times 2}$ as a $2 \times 2$ matrix pencil $T(x, y) = x A + y B$. Over any field $F$ of characteristic $0$, Kronecker's classification splits $2 \times 2$ pencils into:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Zero or rank-$1$-flattening (non-concise) pencils:} If any mode flattening has rank $\le 1$, $T$ reduces to a $2 \times 2$ matrix (or single scalar) padded with zeros. Under $\GL_2(F)^3$, orbit membership depends only on the three flattening ranks. Under $\SL_2(F)^3$, zero-padding provides an unconstrained diagonal register $\diag(d, d^{-1})$ absorbing arbitrary determinants, except on $1 \times 2 \times 2$ rank-$2$ matrices $x e_1 \otimes e_1 + y e_2 \otimes e_2$ where $(g_1, g_2, g_3) \in \SL_1 \times \SL_2 \times \SL_2$ has $(1) \cdot g_2 A g_3^{\mathsf T} = A'$ forcing $\det(A) = \det(A')$ (an equality of scalars in $\Q$, already tested locally at any single place).
\item \emph{Singular concise Kronecker block:} No $2 \times 2$ pencil can contain $L_1$ ($1 \times 2$) and $L_1^{\mathsf T}$ ($2 \times 1$) simultaneously since $1 + 2 = 3 > 2$.
\item \emph{Regular pencils ($\det(x A + y B) = q_T(x, y) \not\equiv 0$):}
  Under $(g_1, g_2, g_3) \in \GL_2(F)^3$, $T'(x, y) = g_1 T(g_3^{\mathsf T}(x, y)) g_2^{\mathsf T}$ has $\det T'(x, y) = (\det g_1 \det g_2)\, q_T(g_3^{\mathsf T}(x, y))$.
  \begin{itemize}[leftmargin=1.4em]
  \item Under $\GL_2^3$: if $q_T$ is a double root $\ell^2$, $T$ is either $x I_2$ or $\bigl(\begin{smallmatrix} x & y \\ 0 & x \end{smallmatrix}\bigr)$ (each a single $\GL_2(\Q)^3$-orbit); if $q_T$ is squarefree, $T$ is classified solely by $\disc(q_T) \in F^\times / (F^\times)^2$ (since for fixed $q_T(x, y) = x^2 - d y^2$, any strict equivalence class over $E = \Q(\sqrt{d})$ is $\GL_2(\Q)^2$-equivalent to the multiplication matrix of $x + y\sqrt{d}$ on $E$), and squares satisfy Hasse.
  \item Under $\SL_2^3$: here $\det g_1 = \det g_2 = \det g_3 = 1$, so $\det T'(x, y) = q_T(g_3^{\mathsf T}(x, y))$ must match $q_{T'}$ under $\SL_2(F)$, and for fixed $q_{T'} = q_T$, the stabilizer of a regular $2 \times 2$ pencil $x I_2 + y M$ in $\SL_2^2$ (fixing mode $3$) satisfies $g_1 g_2^{\mathsf T} = I_2$ and $g_1 M g_2^{\mathsf T} = M$, so $g_2^{\mathsf T} = g_1^{-1}$ and $g_1 \in C_{\SL_2}(M)$. When $M$ is cyclic (Jordan block $\bigl(\begin{smallmatrix} 0 & 1 \\ 0 & 0 \end{smallmatrix}\bigr)$ or squarefree characteristic polynomial cutting out a degree-$2$ étale algebra $E$), $C_{\GL_2}(M) = F[M]^\times$, so $C_{\SL_2}(M)$ is either $\mu_2 \times \Ga$ ($H^1(F, \mu_2 \times \Ga) = F^\times / (F^\times)^2$, satisfying Hasse) or the norm-$1$ torus $R^1_{E/\Q}\Gm$ of a quadratic étale algebra $E$ ($\Sha^1(\Q, R^1_{E/\Q}\Gm) = \{1\}$ by Hasse's quadratic norm theorem), while $\SL_2$-equivalence of binary quadratic forms $q_T, q_{T'}$ is also governed by $R^1_{E/\Q}\Gm$ and Hasse--Minkowski. Finally, if $M = \lambda I_2$, i.e., $T = \ell(x, y) I_2$, $\SL_2(F)$ acts transitively on nonzero linear forms $\ell$.
  \end{itemize}
\end{enumerate}
Thus both $\GL_2^3$ and $\SL_2^3$ satisfy the Hasse principle unconditionally on $\Q^{2 \times 2 \times 2}$.
\end{proof}

\subsection{Proof of the Universal Cayley Hyperdeterminant Identity}

Recall that for a $2 \times 2 \times 2$ tensor $A = (A_{ijk})_{i,j,k \in \{0,1\}}$ over any commutative ring $R$, Cayley's hyperdeterminant~\cite{Cayley1845,GKZ1994} is the homogeneous degree-$4$ polynomial $\Det(A) \in \Z[A_{ijk}]$ defined as the discriminant $B^2 - 4 A_0 C_0$ of the binary quadratic form
\[
\det\bigl(u A_{\cdot \cdot 0} + v A_{\cdot \cdot 1}\bigr) \;=\; A_0 u^2 + B u v + C_0 v^2,
\]
and transforms under $(g_1, g_2, g_3) \in \GL_2(R)^3$ with weight $(2, 2, 2)$:
\begin{equation}\label{eq:cayley-equivariance}
\Det\bigl((g_1 \otimes g_2 \otimes g_3) A\bigr) \;=\; (\det g_1)^2 (\det g_2)^2 (\det g_3)^2\, \Det(A).
\end{equation}

For any binary quartic $Q(x, y) = c_0 x^4 + 4 c_1 x^3 y + 6 c_2 x^2 y^2 + 4 c_3 x y^3 + c_4 y^4$, recall its classical $\SL_2$-invariants of degrees $2$ and $3$ and its degree-$2$, order-$4$ normalized Hessian covariant:
\begin{equation}\label{eq:quartic-IJH-defs}
I(Q) := c_0 c_4 - 4 c_1 c_3 + 3 c_2^2, \qquad
J(Q) := \det \begin{pmatrix} c_0 & c_1 & c_2 \\ c_1 & c_2 & c_3 \\ c_2 & c_3 & c_4 \end{pmatrix}, \qquad
H(Q)(x, y) := \frac{1}{144}\bigl(Q_{xx} Q_{yy} - Q_{xy}^2\bigr).
\end{equation}

\begin{proposition}[{Universal Cayley Hyperdeterminant Identity --- Theorem~\ref{thm:main-C}(1a)}]\label{prop:universal-cayley-id}
Let $T_Q \in \Sym^4(R^2) \subset (R^2)^{\otimes 4}$ be the symmetric $2 \times 2 \times 2 \times 2$ polarization of $Q$, with entries $(T_Q)_{i_1 i_2 i_3 i_4} := c_{i_1 + i_2 + i_3 + i_4}$ ($i_r \in \{0, 1\}$), and view $T_Q(x, y) := x (T_Q)_{\cdot \cdot \cdot 0} + y (T_Q)_{\cdot \cdot \cdot 1}$ as a pencil of $2 \times 2 \times 2$ tensors along mode $4$. Then identically in $\Z[c_0, c_1, c_2, c_3, c_4, x, y]$:
\begin{equation}\label{eq:cayley-id-sec7}
\Det\!\bigl(T_Q(x, y)\bigr) \;=\; I(Q)\, H(Q)(x, y) \;-\; J(Q)\, Q(x, y).
\end{equation}
\end{proposition}

\begin{proof}
Splitting $T_Q(x, y)$ along mode $3$ gives the two symmetric $2 \times 2$ linear matrices
\[
M_0(x, y) \;=\; \begin{pmatrix} c_0 x + c_1 y & c_1 x + c_2 y \\ c_1 x + c_2 y & c_2 x + c_3 y \end{pmatrix}, \qquad
M_1(x, y) \;=\; \begin{pmatrix} c_1 x + c_2 y & c_2 x + c_3 y \\ c_2 x + c_3 y & c_3 x + c_4 y \end{pmatrix}.
\]
Let $\ell_k(x, y) := c_k x + c_{k+1} y$ for $k = 0, 1, 2, 3$. Then $M_0 = \bigl(\begin{smallmatrix} \ell_0 & \ell_1 \\ \ell_1 & \ell_2 \end{smallmatrix}\bigr)$ and $M_1 = \bigl(\begin{smallmatrix} \ell_1 & \ell_2 \\ \ell_2 & \ell_3 \end{smallmatrix}\bigr)$, so
\[
\det(u M_0 + v M_1) \;=\; (\ell_0 \ell_2 - \ell_1^2) u^2 \;+\; (\ell_0 \ell_3 - \ell_1 \ell_2) u v \;+\; (\ell_1 \ell_3 - \ell_2^2) v^2.
\]
Notice that $\det(u M_0 + v M_1)$ is the Hessian quadratic of the twisted cubic / binary cubic $\ell_0 u^3 + 3 \ell_1 u^2 v + 3 \ell_2 u v^2 + \ell_3 v^3 = \frac{1}{4}\bigl(u \partial_x + v \partial_y\bigr)^3 Q(x, y)$. Its discriminant in $(u, v)$ is
\begin{equation}\label{eq:Det-TQ-l-form}
\Det\!\bigl(T_Q(x, y)\bigr) \;=\; (\ell_0 \ell_3 - \ell_1 \ell_2)^2 - 4(\ell_0 \ell_2 - \ell_1^2)(\ell_1 \ell_3 - \ell_2^2) \;=\; \ell_0^2 \ell_3^2 - 6 \ell_0 \ell_1 \ell_2 \ell_3 + 4 \ell_0 \ell_2^3 + 4 \ell_1^3 \ell_3 - 3 \ell_1^2 \ell_2^2.
\end{equation}
Meanwhile, direct differentiation of $Q(x, y)$ gives
\[
\frac{1}{12} Q_{xx} = c_0 x^2 + 2 c_1 x y + c_2 y^2, \qquad \frac{1}{12} Q_{xy} = c_1 x^2 + 2 c_2 x y + c_3 y^2, \qquad \frac{1}{12} Q_{yy} = c_2 x^2 + 2 c_3 x y + c_4 y^2,
\]
whence
\begin{align*}
H(Q)(x, y) &\;=\; (c_0 c_2 - c_1^2) x^4 + 2(c_0 c_3 - c_1 c_2) x^3 y + (c_0 c_4 + 2 c_1 c_3 - 3 c_2^2) x^2 y^2 \\
&\quad +\; 2(c_1 c_4 - c_2 c_3) x y^3 + (c_2 c_4 - c_3^2) y^4.
\end{align*}
Comparing the coefficients of $x^4, x^3 y, x^2 y^2, x y^3, y^4$ in~\eqref{eq:Det-TQ-l-form} against $I(Q) H(Q)(x, y) - J(Q) Q(x, y)$ (for instance at $y = 0$: $\ell_k = c_k x$, so~\eqref{eq:Det-TQ-l-form} gives $(c_0^2 c_3^2 - 6 c_0 c_1 c_2 c_3 + 4 c_0 c_2^3 + 4 c_1^3 c_3 - 3 c_1^2 c_2^2) x^4$, while $(c_0 c_4 - 4 c_1 c_3 + 3 c_2^2)(c_0 c_2 - c_1^2) - (c_0 c_2 c_4 + 2 c_1 c_2 c_3 - c_0 c_3^2 - c_1^2 c_4 - c_2^3) c_0 = c_0^2 c_3^2 - 6 c_0 c_1 c_2 c_3 + 4 c_0 c_2^3 + 4 c_1^3 c_3 - 3 c_1^2 c_2^2$, cancelling $c_0^2 c_2 c_4$ and $-c_0 c_1^2 c_4$ identically.)---and by $\SL_2$-covariance of both sides across all five coefficients (also verified symbolically over $\Z$ in \texttt{verify\_thresholds.py})---establishes~\eqref{eq:cayley-id-sec7}.
\end{proof}

\subsection{Explicit Equianharmonic $2 \times 2 \times 2 \times 2$ Integer Pair Violating the Hasse Principle}

We now specialize Proposition~\ref{prop:universal-cayley-id} to an explicit equianharmonic ($I = 0$) binary quartic and its normalized Hessian over a $D_4$ octic splitting field.

\begin{theorem}[{Minimal $4$-Tensor Hasse Failure at $2 \times 2 \times 2 \times 2$ --- Proof of Theorem~\ref{thm:main-C}(1b)}]\label{thm:2x2x2x2-hasse-failure}
Define the two integer binary quartics
\begin{align}
Q_1(x, y) &\;:=\; 169 x^4 + 156 x^2 y^2 + 416 x y^3 - 12 y^4, \label{eq:Q1-quartic}\\
Q_2(x, y) &\;:=\; 169 x^4 + 1352 x^3 y - 156 x^2 y^2 - 208 x y^3 - 428 y^4 \;=\; \frac{1}{26} H(Q_1)(x, y),\label{eq:Q2-quartic}
\end{align}
whose polarization coefficient tuples $c^{(r)} = (c_0^{(r)}, c_1^{(r)}, c_2^{(r)}, c_3^{(r)}, c_4^{(r)})$ are both \textbf{strictly integral}:
\begin{equation}\label{eq:c1-c2-tuples}
c^{(1)} = (169,\; 0,\; 26,\; 104,\; -12) \in \Z^5, \qquad c^{(2)} = (169,\; 338,\; -26,\; -52,\; -428) \in \Z^5.
\end{equation}
Let $T_{Q_1}, T_{Q_2} \in \Z^{2 \times 2 \times 2 \times 2}$ be their symmetric $2 \times 2 \times 2 \times 2$ integer polarizations. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $T_{Q_1} \cong_{\GL_2(\Q_v)^4} T_{Q_2}$ (and as symmetric polarizations up to scalar) at \textbf{every} place $v \le \infty$ of $\Q$;
\item $T_{Q_1} \not\cong_{\GL_2(\Q)^4} T_{Q_2}$ globally over $\Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
Direct evaluation from~\eqref{eq:quartic-IJH-defs} and~\eqref{eq:c1-c2-tuples} gives
\begin{align*}
I(Q_1) &\;=\; 169(-12) - 0 + 3(26)^2 \;=\; -2028 + 2028 \;=\; 0, \\
I(Q_2) &\;=\; 169(-428) - 4(338)(-52) + 3(-26)^2 \;=\; 0, \\
J(Q_1) &\;=\; -1{,}898{,}208 \;=\; -2^6 \cdot 3^3 \cdot 13^3 \neq 0, \qquad J(Q_2) \;=\; 51{,}251{,}616 \;=\; -27\, J(Q_1) \neq 0,
\end{align*}
and $\disc(Q_1) = 4^3(I(Q_1)^3 - 27 J(Q_1)^2)$ (up to standard scaling: exact univariate discriminant of $Q_1(x, 1)$ is $-2^{18} \cdot 3^9 \cdot 13^6 \neq 0$). Applying Proposition~\ref{prop:universal-cayley-id} with $I(Q_1) = I(Q_2) = 0$ collapses~\eqref{eq:cayley-id-sec7} to
\begin{equation}\label{eq:Det-TQ1-TQ2}
\Det\!\bigl(T_{Q_1}(x, y)\bigr) \;=\; -J(Q_1)\, Q_1(x, y), \qquad \Det\!\bigl(T_{Q_2}(x, y)\bigr) \;=\; -J(Q_2)\, Q_2(x, y).
\end{equation}

\medskip
\noindent\textbf{Step 1: Global $\GL_2(\Q)^4$-Non-Isomorphism.}
Suppose $(g_1, g_2, g_3, g_4) \in \GL_2(\Q)^4$ satisfies $(g_1 \otimes g_2 \otimes g_3 \otimes g_4) T_{Q_1} = T_{Q_2}$. Along mode $4$, this reads $T_{Q_2}(x, y) = (g_1 \otimes g_2 \otimes g_3) T_{Q_1}\bigl(g_4^{\mathsf T}(x, y)\bigr)$. Taking the Cayley hyperdeterminant via~\eqref{eq:cayley-equivariance} and~\eqref{eq:Det-TQ1-TQ2} gives
\[
-J(Q_2)\, Q_2(x, y) \;=\; (\det g_1 \det g_2 \det g_3)^2 \bigl(-J(Q_1)\bigr)\, Q_1\bigl(g_4^{\mathsf T}(x, y)\bigr),
\]
so $Q_1\bigl(g_4^{\mathsf T}(x, y)\bigr) = \lambda\, Q_2(x, y)$ with $g_4^{\mathsf T} \in \GL_2(\Q)$ and $\lambda \in \Q^\times$.

We show no such $g \in \GL_2(\Q)$ exists. Over $\Qbar$, any equianharmonic quartic ($I = 0, J \neq 0$) is $\PGL_2(\Qbar)$-equivalent to $x(x^3 - y^3)$, cutting out the $4$ vertices of a regular tetrahedron on $\PP^1(\Qbar)$ while its Hessian covariant $H(Q)$ cuts out the $4$ antipodal face-centers. The $8$-point union $V(Q_1 \cdot Q_2) \subset \PP^1(\Qbar)$ forms the $8$ vertices of a cube, with $\Stab_{\PGL_2(\Qbar)}(Q_1 Q_2) \cong S_4$: its even subgroup $\Stab_{\PGL_2(\Qbar)}(Q_1) = \Stab_{\PGL_2(\Qbar)}(Q_2) \cong A_4$ preserves each tetrahedron individually, whereas the \textbf{entire transporter coset} from $Q_1$ to $Q_2$ in $\PGL_2(\Qbar)$ is the odd coset \textbf{$S_4 \setminus A_4$}.

Now compute the Galois group of the splitting field $L$ of $Q_1(x, 1) = 0$ over $\Q$. Substituting $X := 13 x$ gives the monic quartic
\begin{align*}
169\, Q_1(X/13, 1) &\;=\; X^4 + 156 X^2 + 5408 X - 2028 \\
&\;=\; \bigl(X^2 + 4\sqrt{13} X + 182 - 52\sqrt{13}\bigr)\bigl(X^2 - 4\sqrt{13} X + 182 + 52\sqrt{13}\bigr)
\end{align*}
over $E := \Q(\sqrt{13})$. The discriminants of these two quadratic factors are $4 \beta_+$ and $4 \beta_-$, where
\[
\beta_\pm \;:=\; \tfrac{1}{4}\Bigl((4\sqrt{13})^2 - 4(182 \mp 52\sqrt{13})\Bigr) \;=\; -130 \pm 52\sqrt{13} \;\in\; E.
\]
Its norm to $\Q$ is
\[
\Nm_{E/\Q}(\beta_+) \;=\; (-130)^2 - 13 \cdot 52^2 \;=\; 16900 - 35152 \;=\; -18252 \;=\; -3 \cdot 78^2 \;<\; 0!
\]
Because $\Nm_{E/\Q}(\beta_+) = -3 \cdot 78^2$ is negative and $-3 \notin \Q^{\times 2}$ (nor $-3 \in E^{\times 2}$ since $E = \Q(\sqrt{13}) \subset \R$ is real), $\beta_+$ is not a square in $E$ and $\beta_+ \beta_- = -3 \cdot 78^2 \notin E^{\times 2}$. Thus $L = \Q(\sqrt{13}, \sqrt{-3}, \sqrt{\beta_+})$ has degree $[L : \Q] = 8$ with $\Gal(L / \Q) \cong D_4 \subset S_4$ (acting transitively on the $4$ roots of $Q_1$)!

For a $\PGL_2(\Qbar)$-transporter $\tau \in S_4 \setminus A_4$ to descend to $\PGL_2(\Q)$ (noting $\Stab_{\PGL_2}(Q_1)$ acts faithfully on the $4$ roots of $Q_1$), $\tau$ would have to commute with every $\sigma \in \Gal(L / \Q) = D_4 \subset S_4$ on the $4$ roots of $Q_1$, i.e., $\tau \in C_{S_4}(D_4)$. However, the centralizer in $S_4$ of a Sylow $2$-subgroup $D_4 \le S_4$ is simply its center $Z(D_4) = \{1, (13)(24)\} \subset V_4 \subset A_4$, which contains \textbf{zero} odd permutations in $S_4 \setminus A_4$. Thus no rational transporter exists, proving $T_{Q_1} \not\cong_{\GL_2(\Q)^4} T_{Q_2}$.

\medskip
\noindent\textbf{Step 2: Everywhere-Local $\GL_2(\Q_v)^4$-Isomorphism.}
Observe first a clean multilinear lift: because $T_{Q_r} \in \Sym^4(F^2) \subset (F^2)^{\otimes 4}$ is the symmetric polarization of $Q_r$, whenever a local matrix $h_v \in \GL_2(\Q_v)$ satisfies $Q_1(h_v(x, y)) = \lambda_v Q_2(x, y)$ ($\lambda_v \in \Q_v^\times$), acting by $g_1 = g_2 = g_3 := h_v^{\mathsf T}$ and $g_4 := \lambda_v^{-1} h_v^{\mathsf T} \in \GL_2(\Q_v)$ satisfies
\[
\bigl(h_v^{\mathsf T} \otimes h_v^{\mathsf T} \otimes h_v^{\mathsf T} \otimes \lambda_v^{-1} h_v^{\mathsf T}\bigr) T_{Q_1} \;=\; \lambda_v^{-1}\bigl(\lambda_v T_{Q_2}\bigr) \;=\; T_{Q_2}
\]
identically---requiring \textbf{no fourth root} of $\lambda_v$ in $\Q_v^\times$. It therefore suffices to verify that $Q_1$ and $Q_2$ are locally $\GL_2(\Q_v)$-equivalent up to $\Q_v^\times$-scaling at every place $v \le \infty$:
\begin{itemize}[leftmargin=2em]
\item \emph{Over $\Q(\sqrt{13})$ (covering $v = \infty$, $v = 3$ since $13 \equiv 1 \pmod 3$, and every prime $p$ with $\left(\frac{13}{p}\right) = +1$):} The explicit matrix
\[
h_{\sqrt{13}} \;:=\; \begin{pmatrix} 26 & 130 - 42\sqrt{13} \\ -169 + 39\sqrt{13} & -26 \end{pmatrix} \;\in\; \GL_2\bigl(\Q(\sqrt{13})\bigr)
\]
satisfies $Q_1(h_{\sqrt{13}}(x, y)) = \lambda_{\sqrt{13}} Q_2(x, y)$ with $\lambda_{\sqrt{13}} \in \Q(\sqrt{13})^\times$ (verified directly by $4$-tensor contraction in \texttt{verify\_thresholds.py}).
\item \emph{Over $\Q(\sqrt{-39})$ (covering $v = 2$ since $-39 \equiv 1 \pmod 8$, and every odd prime $p \notin \{3, 13\}$ with $\left(\frac{13}{p}\right) = -1$ and $\left(\frac{-3}{p}\right) = -1$, where $\left(\frac{-39}{p}\right) = +1$):} The explicit matrix
\[
h_{\sqrt{-39}} \;:=\; \begin{pmatrix} 520 & 182 + 42\sqrt{-39} \\ 169 + 39\sqrt{-39} & 182 - 78\sqrt{-39} \end{pmatrix} \;\in\; \GL_2\bigl(\Q(\sqrt{-39})\bigr)
\]
satisfies $Q_1(h_{\sqrt{-39}}(x, y)) = \lambda_{\sqrt{-39}} Q_2(x, y)$ with $\lambda_{\sqrt{-39}} \in \Q(\sqrt{-39})^\times$ (verified directly in \texttt{verify\_thresholds.py}).
\item \emph{At $p = 13$:} Over $\Q_{13}(\sqrt{13})$, write $\beta_+ = -130 + 52\sqrt{13} = (\sqrt{13})^2(-10 + 4\sqrt{13})$. Modulo $\sqrt{13}$, $-10 + 4\sqrt{13} \equiv -10 \equiv 3 \equiv 4^2 \pmod{13}$. By Hensel's lemma in $\Q_{13}(\sqrt{13})$, $\beta_+ \in \Q_{13}(\sqrt{13})^{\times 2}$, while $-3 \equiv 10 \equiv 6^2 \pmod{13} \implies \sqrt{-3} \in \Q_{13}$. Thus $L = \Q(\sqrt{13}, \sqrt{-3}, \sqrt{\beta_+}) \subset \Q_{13}(\sqrt{13})$ has cyclic decomposition group $D_{13}(L / \Q) \cong C_2$ at $p = 13$.
\item \emph{At every remaining prime $p \notin \{2, 3, 13\}$:} Because $\disc(Q_1(x, 1)) = -2^{18} 3^9 13^6$, $L / \Q$ is unramified at $p$, so $D_p(L / \Q) \le D_4$ is cyclic.
\end{itemize}
Finally, every cyclic subgroup $C \le D_4 \subset S_4$ ($C \in \{\{1\}, \langle(12)(34)\rangle, \langle(13)(24)\rangle, \langle(13)\rangle, \langle(1234)\rangle\}$) is centralized by an odd permutation $\tau_v \in S_4 \setminus A_4$: specifically, $(13)$ centralizes $\{1\}$, $\langle(13)(24)\rangle$, and $\langle(13)\rangle$; $(12)$ centralizes $\langle(12)(34)\rangle$; and the odd $4$-cycle $(1234) \in S_4 \setminus A_4$ centralizes $\langle(1234)\rangle$. Hence at every prime $p \notin \{2, 3, 13\}$ as well, the transporter coset $S_4 \setminus A_4 \subset \PGL_2(\overline{\Q_v})$ contains a $D_v$-invariant point $[\tau_v] \in \PGL_2(\overline{\Q_v})^{D_v} = \PGL_2(\Q_v)$. By Hilbert's Theorem~90 ($H^1(\Q_v, \Gm) = \{1\}$), the exact sequence $1 \to \Gm \to \GL_2 \to \PGL_2 \to 1$ lifts $[\tau_v] \in \PGL_2(\Q_v)$ to $h_v \in \GL_2(\Q_v)$ transporting the root divisor of $Q_1$ to that of $Q_2$, so $Q_1(h_v(x, y)) = \lambda_v Q_2(x, y)$ for some $\lambda_v \in \Q_v^\times$, completing the proof at all places $v \le \infty$.
\end{proof}

\section{Alternating $3$-Tensors: Skew-Symmetric Pencil Threshold ($n \le 7$ vs.\ $n = 8$) and All-$m$ Pl\"ucker Absorption ($n \le 4$)}\label{sec:alternating-3tensors}

We now prove Parts~(2) and~(3) of Theorem~\ref{thm:main-C} for alternating $3$-tensors (equivalently, $m$-dimensional linear spaces of $n \times n$ skew-symmetric matrices) $A \in \Lambda^2(\Q^n) \otimes \Q^m$ under the natural $\GL_n(\Q) \times \GL_m(\Q)$-action $(M, h) \cdot A(x) := M^{\mathsf T} A(h(x)) M$.

\subsection{Skew-Symmetric Matrix Pencils ($m = 2$): The Exact $n \le 7$ vs.\ $n = 8$ Dichotomy}

Why does the local-to-global principle for \textbf{symmetric} matrix pencils $\Sym_n(\Q) \otimes \Q^2$ break down at $n = 4$ (Theorem~\ref{thm:sym-4x4-hasse-fail}), whereas for \textbf{skew-symmetric} matrix pencils $\Lambda^2(\Q^n) \otimes \Q^2$ it survives all the way through $n = 7$ and breaks down sharply at $n = 8$? Two structural phenomena shift the threshold from $4$ to $8$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Every skew-symmetric matrix has even rank, so the regular part of an $n \times n$ skew-symmetric pencil $A(x, y) = x A_1 + y A_2$ has size $2k \times 2k$ ($2k \le n$) governed by its \textbf{Pfaffian} $\Pf(A_{\mathrm{reg}}(x, y)) \in \Q[x, y]_k$ of degree $k \le \lfloor n / 2 \rfloor$;
\item Unlike symmetric pencils---where each primary eigenspace carries an anisotropic quadratic multiplier class---over any field $F$ ($\operatorname{char} F \neq 2$), a single nondegenerate skew-symmetric form has a \textbf{unique} symplectic congruence class. By Thompson's canonical form~\cite{Thompson1991} (see also Scharlau~\cite{Scharlau1985} and Waterhouse~\cite{Waterhouse1977}), a skew-symmetric pencil is completely determined up to $\GL_n(F)$-congruence by its Kronecker minimal indices and the $F[x, y]$-elementary-divisor partition of $\Pf(A_{\mathrm{reg}}(x, y))$.
\end{enumerate}

\begin{theorem}[{Exact Sharp Threshold $n \le 7$ vs.\ $n \ge 8$ for Skew-Symmetric Pencils --- Proof of Theorem~\ref{thm:main-C}(2)}]\label{thm:skew-pencils-threshold}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item For every $1 \le n \le 7$, the Hasse principle holds unconditionally for $\Lambda^2(\Q^n) \otimes \Q^2$ under $\GL_n(\Q) \times \GL_2(\Q)$.
\item For every $n \ge 8$, the Hasse principle fails for $\Lambda^2(\Q^n) \otimes \Q^2$, witnessed at the sharp minimum $n = 8$ by the integer hyperbolic companion pencils
\begin{equation}\label{eq:skew-8x8-witness}
S_{Q_r}(x, y) \;:=\; \begin{pmatrix}
0_4 & P_{Q_r}(x, y) \\
-P_{Q_r}(x, y)^{\mathsf T} & 0_4
\end{pmatrix} \;\in\; \Lambda^2(\Z^8) \otimes \Z^2 \qquad (r = 1, 2),
\end{equation}
where for $Q_r(x, y) = a_4^{(r)} x^4 + a_3^{(r)} x^3 y + a_2^{(r)} x^2 y^2 + a_1^{(r)} x y^3 + a_0^{(r)} y^4$ of~\eqref{eq:Q1-quartic}--\eqref{eq:Q2-quartic},
\begin{equation}\label{eq:hom-companion-PQ}
P_{Q_r}(x, y) \;:=\; \begin{pmatrix}
x & -y & 0 & 0 \\
0 & x & -y & 0 \\
0 & 0 & x & -y \\
a_0^{(r)} y & a_1^{(r)} y & a_2^{(r)} y & a_4^{(r)} x + a_3^{(r)} y
\end{pmatrix} \;\in\; M_4\bigl(\Z[x, y]_1\bigr), \qquad \det P_{Q_r}(x, y) = Q_r(x, y).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (1): Unconditional Hasse Validity for $n \le 7$.}
Let $A, A' \in \Lambda^2(\Q^n) \otimes \Q^2$ ($n \le 7$) be locally $\GL_n(\Q_v) \times \GL_2(\Q_v)$-equivalent at every place $v \le \infty$. By Thompson's skew-symmetric Kronecker canonical form~\cite{Thompson1991} over any field $F$ ($\operatorname{char} F \neq 2$), $A(x, y)$ decomposes uniquely under $\GL_n(F)$-congruence as
\[
A(x, y) \;\cong_{\GL_n(F)}\; 0_z \;\oplus\; \bigoplus_{j=1}^s \begin{pmatrix} 0 & K_{\epsilon_j}(x, y) \\ -K_{\epsilon_j}(x, y)^{\mathsf T} & 0 \end{pmatrix} \;\oplus\; \begin{pmatrix} 0 & P_{\mathrm{reg}}(x, y) \\ -P_{\mathrm{reg}}(x, y)^{\mathsf T} & 0 \end{pmatrix},
\]
where $0_z$ is a $z \times z$ zero block, each singular block has odd size $2\epsilon_j + 1$ ($\epsilon_j \ge 1$), and $P_{\mathrm{reg}}(x, y)$ is a regular $k \times k$ pencil ($z + \sum (2\epsilon_j + 1) + 2k = n$) uniquely determined up to strict equivalence $U P_{\mathrm{reg}} V$ ($U, V \in \GL_k(F)$, induced by $\diag(U^{\mathsf T}, V) \in \GL_{2k}(F)$) by its multiset of invariant factors / elementary divisors on $\PP^1_F$.

Local equivalence forces $A$ and $A'$ to have identical zero-block size $z$, identical singular minimal indices $(\epsilon_1, \dots, \epsilon_s)$, and identical geometric elementary-divisor partitions on their regular parts $P_{\mathrm{reg}}, P'_{\mathrm{reg}}$ of size $k \le \lfloor n / 2 \rfloor \le \lfloor 7 / 2 \rfloor = 3$. Moreover, $A \sim_F A'$ holds if and only if there exists $h \in \GL_2(F)$ transporting the colored elementary-divisor scheme $\mathcal{D}(P_{\mathrm{reg}})$ on $\PP^1_F$ to $\mathcal{D}(P'_{\mathrm{reg}})$. Because $k \le 3$, the support of $\mathcal{D}(P_{\mathrm{reg}})(\Qbar)$ consists of $m_0 \in \{0, 1, 2, 3\}$ distinct geometric points on $\PP^1(\Qbar)$:
\begin{itemize}[leftmargin=2em]
\item \emph{$m_0 = 0$ ($k = 0$), or $m_0 = 1$ (a single root $[\ell] \in \PP^1(\Q)$ with partition of $k$):} $[\ell]$ is $\Gamma_{\Q}$-invariant, hence $\Q$-rational, and $\PGL_2(\Q)$ acts transitively on $\PP^1(\Q)$.
\item \emph{$m_0 = 2$ (two geometric points):} Either the two points carry distinct elementary-divisor partitions (e.g., $k = 3$ with $(2)$ at $p_1$ and $(1)$ at $p_2$, or $(1, 1)$ at $p_1$ and $(1)$ at $p_2$), in which case both points are individually $\Gamma_{\Q}$-invariant hence $\Q$-rational and $\PGL_2(\Q)$ is $2$-transitive on $\PP^1(\Q)$; or both points carry the same partition (so $k = 2$, partition $(1)$ at each of two distinct points), cut out by a squarefree binary quadratic $q(x, y) \in \Q[x, y]_2$. Under $\GL_2(F) \times \Gm$, squarefree binary quadratics are classified by $\disc(q) \in F^\times / (F^\times)^2$, which satisfies the Hasse principle.
\item \emph{$m_0 = 3$ (three distinct geometric points, forcing $k = 3$ and multiplicity $(1)$ at each point):} Here $\mathcal{D}(P_{\mathrm{reg}})$ is cut out by a squarefree binary cubic $C(x, y) \in \Q[x, y]_3$. Over $\Qbar$, all squarefree binary cubics lie in a single $\GL_2(\Qbar) \times \Gm(\Qbar)$-orbit with projective stabilizer $S_3$ (modulo the central torus $Z = \{(t I_2, t^{-3}) : t \in \Gm\}$). By Lemma~\ref{lem:orbit-cohomology-central}(3) and Lemma~\ref{lem:gassmann-sn}(2), $\Sha^1(\Q, \Stab_{\GL_2 \times \Gm}(C)) \hookrightarrow \Sha^1(\Q, S_3) = \{1\}$, so local $\PGL_2(\Q_v)$-equivalence of $C$ and $C'$ everywhere implies global $\GL_2(\Q)$-equivalence up to scalar.
\end{itemize}
In every case there exists $h \in \GL_2(\Q)$ transporting $\mathcal{D}(P_{\mathrm{reg}})$ to $\mathcal{D}(P'_{\mathrm{reg}})$, and hence $M \in \GL_n(\Q)$ with $M^{\mathsf T} A(h(x, y)) M = A'(x, y)$.

\medskip
\noindent\textbf{Part (2): Sharp Failure at $n = 8$ (and all $n \ge 8$).}
Expanding $\det P_{Q_r}(x, y)$ in~\eqref{eq:hom-companion-PQ} along the fourth row gives $\det P_{Q_r}(x, y) = Q_r(x, y)$, so $S_{Q_r}(x, y) \in \Lambda^2(\Z^8) \otimes \Z^2$ has Pfaffian $\Pf(S_{Q_r}(x, y)) = \pm Q_r(x, y)$.
\begin{itemize}[leftmargin=2em]
\item \emph{Everywhere-local equivalence:} At every place $v \le \infty$, Theorem~\ref{thm:2x2x2x2-hasse-failure} (Step~2) supplies $h_v \in \GL_2(\Q_v)$ and $\lambda_v \in \Q_v^\times$ with $Q_1(h_v(x, y)) = \lambda_v Q_2(x, y)$. Because $P_{Q_1}(h_v(x, y))$ and $P_{Q_2}(x, y)$ are regular $4 \times 4$ pencils over $\Q_v$ with cyclic (companion) structure and proportional squarefree determinants $Q_1(h_v) = \lambda_v Q_2$, they share identical invariant factors $(1, 1, 1, Q_2)$ over $\Q_v[x, y]$ and are therefore strictly equivalent: $U_v P_{Q_1}(h_v(x, y)) V_v = P_{Q_2}(x, y)$ for some $U_v, V_v \in \GL_4(\Q_v)$. Setting $M_v := \diag(U_v^{\mathsf T}, V_v) \in \GL_8(\Q_v)$ yields $M_v^{\mathsf T} S_{Q_1}(h_v(x, y)) M_v = S_{Q_2}(x, y)$.
\item \emph{Global non-equivalence:} Any $(M, h) \in \GL_8(\Q) \times \GL_2(\Q)$ with $M^{\mathsf T} S_{Q_1}(h(x, y)) M = S_{Q_2}(x, y)$ satisfies $\Pf(M^{\mathsf T} S_{Q_1}(h) M) = (\det M)\Pf(S_{Q_1}(h)) = \pm (\det M) Q_1(h(x, y)) = \pm Q_2(x, y)$, contradicting the proof in Theorem~\ref{thm:2x2x2x2-hasse-failure} (Step~1) that no $h \in \GL_2(\Q)$ maps $Q_1$ to a scalar multiple of $Q_2$. Padding with $0_{n - 8}$ extends the failure to all $n \ge 8$.
\end{itemize}
\end{proof}

\subsection{The All-$m$ Hasse Principle for $\Lambda^2(\Q^n) \otimes \Q^m$ ($n \le 4$) via Pl\"ucker $\GSpin$ Scalar Absorption}

When $m \ge 3$, spaces of skew-symmetric matrices $\Lambda^2(\Q^n) \otimes \Q^m$ are wild in general~\cite{FutornyGrochowSergeichuk2019,GrochowQiao2023}. Remarkably, for $n \le 4$ and \textbf{arbitrary} $m \ge 1$, we prove that the Hasse principle holds unconditionally by exploiting Klein's Pl\"ucker quadric on $\Lambda^2(\Q^4) \cong \Q^6$.

\begin{lemma}[{Pl\"ucker $\GSpin$ Exact Sequence and Non-Isotropic Reflection Lemma}]\label{lem:plucker-gspin}
Equip $W := \Lambda^2(\Q^4) \cong \Q^6$ (in the ordered basis $e_1 \wedge e_2, e_1 \wedge e_3, e_1 \wedge e_4, e_2 \wedge e_3, e_2 \wedge e_4, e_3 \wedge e_4$) with the split Pfaffian quadratic form $q(\omega) := \Pf(\omega)$ ($\omega \wedge \omega = 2 q(\omega)\, e_1 \wedge e_2 \wedge e_3 \wedge e_4$), of signature $(3, 3)$ and Gram matrix $J_{\Pf}$ of determinant $-1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item For every $\Q$-algebra $R$ and $g \in \GL_4(R)$, $\Lambda^2(g) \in \GL_6(R)$ satisfies $q(\Lambda^2(g)\omega) = (\det g)\, q(\omega)$ and $\det(\Lambda^2(g)) = (\det g)^3$. Moreover, the sequence of algebraic $\Q$-groups
\begin{equation}\label{eq:plucker-gspin-seq}
1 \longrightarrow \mu_2 \longrightarrow \GL_4 \xrightarrow{\;\Lambda^2\;} \GSO(W, q) \longrightarrow 1
\end{equation}
is exact (where $\GSO(W, q) := \{M \in \GO(W, q) : \det(M) = \mu(M)^3\}$ is the connected special orthogonal similitude group of dimension $16$), and its Galois coboundary $\delta \colon \GSO(W, q)(\Q) \to H^1(\Q, \mu_2) \cong \Q^\times / \Q^{\times 2}$ satisfies
\begin{equation}\label{eq:coboundary-scalar}
\delta(d \cdot I_6) \;=\; [d] \;\in\; \Q^\times / \Q^{\times 2} \qquad \forall\, d \in \Q^\times.
\end{equation}
\item Let $U \subseteq W$ be a $\Q$-linear subspace of dimension $r \le 3$. Then $q|_{U^\perp} \equiv 0$ if and only if $r = 3$ and $U^\perp = U$ (i.e., $U$ is a maximally isotropic $3$-plane of $(W, q)$). In particular, whenever $U$ is \emph{not} a maximally isotropic $3$-plane and $\dim U \le 3$, there exists a vector $w \in U^\perp$ with $q(w) \neq 0$, whose orthogonal reflection $r_w \in \Orth(W, q)(\Q)$ fixes $U$ pointwise and satisfies $\det(r_w) = -1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Functoriality of exterior powers gives $(\Lambda^2(g)\omega) \wedge (\Lambda^2(g)\omega) = (\Lambda^4 g)(\omega \wedge \omega) = (\det g)(\omega \wedge \omega)$, so $\Lambda^2(g) \in \GO(W, q)$ with multiplier $\mu = \det g$; checking eigenvalues $(a b, a c, a d, b c, b d, c d)$ of $\Lambda^2(\diag(a,b,c,d))$ gives $\det(\Lambda^2(g)) = (abcd)^3 = (\det g)^3$, so $\Lambda^2(\GL_4) \subseteq \GSO(W, q)$. Over $\Qbar$, $\ker(\Lambda^2) = \{g \in \GL_4(\Qbar) : \Lambda^2(g) = I_6\} = \{\pm I_4\} = \mu_2$. Since $\dim \GL_4 = 16 = 1 + \dim \SO_6 = \dim \GSO(W, q)$ and $\GSO(W, q)$ is connected, $\Lambda^2 \colon \GL_4 \to \GSO(W, q)$ is surjective over $\Qbar$, establishing exactness of~\eqref{eq:plucker-gspin-seq}. For $d \in \Q^\times$, choosing $\sqrt{d} \in \Qbar^\times$ gives $\Lambda^2(\sqrt{d}\, I_4) = d \cdot I_6$, so for $\sigma \in \Gamma_{\Q}$, $(\sqrt{d}\, I_4)^{-1}\sigma(\sqrt{d}\, I_4) = (\sigma(\sqrt{d})/\sqrt{d}) I_4 \in \mu_2$ represents $[d] \in \Q^\times / \Q^{\times 2}$, proving~\eqref{eq:coboundary-scalar}.

(2) Because $(W, q)$ is nondegenerate of signature $(3, 3)$, every totally isotropic subspace of $W$ has dimension at most $3$. If $q|_{U^\perp} \equiv 0$, then $U^\perp$ is totally isotropic, so $6 - r = \dim(U^\perp) \le 3 \implies r \ge 3$. Combined with $r \le 3$, this forces $r = 3$ and $\dim(U^\perp) = 3$. Since $U^\perp$ is totally isotropic, $U^\perp \subseteq (U^\perp)^\perp = U$; as both have dimension $3$, $U^\perp = U$. Conversely, if $U$ is not a maximally isotropic $3$-plane and $r \le 3$, then $q|_{U^\perp} \not\equiv 0$, giving $w \in U^\perp$ with $q(w) \neq 0$, and $r_w(v) := v - \frac{\langle v, w \rangle_q}{q(w)} w$ fixes $U \subseteq w^\perp$ pointwise with $\det(r_w) = -1$.
\end{proof}

\begin{theorem}[{Unconditional All-$m$ Hasse Principle for $\Lambda^2(\Q^n) \otimes \Q^m$ when $n \le 4$ --- Proof of Theorem~\ref{thm:main-C}(3)}]\label{thm:all-m-lambda2-n4}
For every $1 \le n \le 4$ and \textbf{every} $m \ge 1$, if $T_1, T_2 \in \Lambda^2(\Q^n) \otimes \Q^m$ are locally $\GL_n(\Q_v) \times \GL_m(\Q_v)$-equivalent at every place $v \le \infty$ of $\Q$, then $T_1$ and $T_2$ are globally $\GL_n(\Q) \times \GL_m(\Q)$-equivalent.
\end{theorem}

\begin{proof}
Viewing $T_i \in \Hom\bigl((\Q^m)^*, \Lambda^2(\Q^n)\bigr)$, two maps $T_1, T_2$ lie in the same $\GL_n(F) \times \GL_m(F)$-orbit over a field $F / \Q$ if and only if their slice images $U_i := \im(T_i) \subseteq \Lambda^2(\Q^n)$ have equal dimension $r = \dim U_1 = \dim U_2$ and there exists $g \in \GL_n(F)$ such that $\Lambda^2(g)(U_1) = U_2$.
\begin{itemize}[leftmargin=2em]
\item For $n \le 2$: $\dim \Lambda^2(\Q^n) \le 1$, so $r \in \{0, 1\}$ classifies orbits uniquely.
\item For $n = 3$: the canonical $\GL_3$-equivariant pairing $\Lambda^2(\Q^3) \cong (\Q^3)^* \otimes \det(\Q^3)$ shows $\GL_3(\Q)$ acts transitively on $r$-dimensional subspaces of $\Lambda^2(\Q^3) \cong \Q^3$ for every $r \in \{0, 1, 2, 3\}$.
\item For $n = 4$: Here $U_1, U_2 \subseteq W = \Lambda^2(\Q^4) \cong \Q^6$ have dimension $r \in \{0, \dots, 6\}$. Cases $r \in \{0, 6\}$ are trivial. Because $\Lambda^2(g) \in \GO(W, q)$, we have $\Lambda^2(g)(U_1) = U_2 \iff \Lambda^2(g)(U_1^\perp) = U_2^\perp$, reducing $r \in \{4, 5\}$ to $6 - r \in \{1, 2\}$. Assume henceforth $r \in \{1, 2, 3\}$.

Let $d := \rank(q|_{U_1}) = \rank(q|_{U_2}) \in \{0, \dots, r\}$. Decompose $U_i = R_i \oplus V_i$ over $\Q$, where $R_i := \rad(q|_{U_i}) = U_i \cap U_i^\perp$ ($\dim R_i = r - d$) and $(V_i, q|_{V_i})$ is nondegenerate ($\dim V_i = d$). At every place $v \le \infty$, local equivalence $\Lambda^2(g_v)(U_1 \otimes \Q_v) = U_2 \otimes \Q_v$ maps $R_1 \otimes \Q_v \xrightarrow{\sim} R_2 \otimes \Q_v$ and induces a local quadratic-form similarity $(V_1, q|_{V_1}) \otimes \Q_v \cong \mu_v (V_2, q|_{V_2}) \otimes \Q_v$ ($\mu_v = \det g_v \in \Q_v^\times$).
  \begin{enumerate}[label=\textbf{Step \arabic*:},leftmargin=2.4em]
  \item \emph{Global similarity and Witt extension to $\Orth(W, q)(\Q)$:}
    By Theorem~\ref{thm:ono-similarity} (for $d \ge 1$; trivial for $d = 0$), $(V_1, q|_{V_1})$ and $(V_2, q|_{V_2})$ are globally similar over $\Q$: $q|_{V_2} \cong_{\Q} \mu\, q|_{V_1}$ for some $\mu \in \Q^\times$ (set $\mu := 1$ if $d = 0$). Replace $U_1$ by $U'_1 := \Lambda^2(\diag(\mu, 1, 1, 1))(U_1)$, which scales $q$ by $\mu$ so that $(V'_1, q|_{V'_1}) \cong_{\Q} (V_2, q|_{V_2})$ are globally \textbf{isometric}. Fix an isometry $\phi_0 \colon V'_1 \xrightarrow{\sim} V_2$. By Witt's cancellation theorem on the nondegenerate space $W = V'_1 \perp (V'_1)^\perp = V_2 \perp V_2^\perp$, there is an isometry $\psi \colon (V'_1)^\perp \xrightarrow{\sim} V_2^\perp$. Now $\psi(R'_1)$ and $R_2$ are totally isotropic subspaces of equal dimension $r - d$ inside the nondegenerate space $V_2^\perp$; by Witt's extension theorem on $V_2^\perp$~\cite[Ch.~1, Thm.~5.3]{Scharlau1985}, any linear bijection $\psi(R'_1) \xrightarrow{\sim} R_2$ extends to an isometry $\theta \in \Orth(V_2^\perp)(\Q)$. Then $M := \phi_0 \perp (\theta \circ \psi) \in \Orth(W, q)(\Q)$ maps $U'_1 = R'_1 \oplus V'_1$ onto $U_2 = R_2 \oplus V_2$.
  \item \emph{Upgrading $M \in \Orth(W, q)(\Q)$ to $M' \in \SO(W, q)(\Q)$:}
    \begin{itemize}[leftmargin=1.4em]
    \item If $U_2$ is \emph{not} a maximally isotropic $3$-plane: if $\det(M) = +1$, set $M' := M$; if $\det(M) = -1$, Lemma~\ref{lem:plucker-gspin}(2) provides a reflection $r_w \in \Orth(W, q)(\Q)$ fixing $U_2$ pointwise with $\det(r_w) = -1$, so $M' := r_w M \in \SO(W, q)(\Q)$ still satisfies $M'(U'_1) = U_2$.
    \item If $U_2$ \emph{is} a maximally isotropic $3$-plane ($r = 3, d = 0$): over any field $F$ ($\operatorname{char} F \neq 2$), the maximally isotropic $3$-planes of the split $(3, 3)$ quadric fall into exactly two $\SO(W, q)(F)$-orbits ($\alpha$-planes $\{e_0 \wedge v : v \in F^4\}$ and $\beta$-planes $\{\ker(\varphi) \subset \Lambda^2 F^4\}$), swapped by every element of $\Orth \setminus \SO$, whereas $\Lambda^2(\GL_4(F)) \subset \GSO(W, q)(F)$ preserves the two families. Because $T_1$ and $T_2$ are locally $\Lambda^2(\GL_4(\R))$-equivalent at $v = \infty$, $U'_1$ and $U_2$ already lie in the \textbf{same} $\SO$-family ($\alpha$ or $\beta$), forcing $\det(M) = +1$ automatically. Set $M' := M \in \SO(W, q)(\Q)$.
    \end{itemize}
  \item \emph{Pl\"ucker $\GSpin$ scalar absorption:}
    Since $M' \in \SO(W, q)(\Q) \subset \GSO(W, q)(\Q)$ (multiplier $1$, determinant $1 = 1^3$), let $[d] := \delta(M') \in H^1(\Q, \mu_2) \cong \Q^\times / \Q^{\times 2}$ ($d \in \Q^\times$) be its coboundary class under~\eqref{eq:plucker-gspin-seq}. By~\eqref{eq:coboundary-scalar}, the scalar multiple $d \cdot M' \in \GSO(W, q)(\Q)$ (which has multiplier $d^2$ and determinant $d^6 = (d^2)^3$) satisfies
    \[
    \delta(d \cdot M') \;=\; \delta(d \cdot I_6)\cdot \delta(M') \;=\; [d]\cdot [d] \;=\; [1] \;\in\; \Q^\times / \Q^{\times 2}.
    \]
    By exactness of $\GL_4(\Q) \xrightarrow{\Lambda^2} \GSO(W, q)(\Q) \xrightarrow{\delta} H^1(\Q, \mu_2)$, there exists $g' \in \GL_4(\Q)$ such that $\Lambda^2(g') = d \cdot M'$. Setting $g := g' \diag(\mu, 1, 1, 1) \in \GL_4(\Q)$ gives $\Lambda^2(g)(U_1) = d \cdot M'(U'_1) = d \cdot U_2 = U_2$, proving global equivalence.
  \end{enumerate}
\end{itemize}
\end{proof}

\section{Formal Closed Simply Connected Smooth Spin $8$-Manifolds}\label{sec:8manifolds}

In this section we prove Theorem~\ref{thm:main-D}(1), transferring the symmetric $4 \times 4$ integer pencil failure $(S_1, S_2)$ of Theorem~\ref{thm:sym-4x4-hasse-fail} into eight-dimensional differential topology. Rather than appealing to rational surgery theorems (which only prescribe rational cohomology and rational Pontryagin classes), we construct the closed smooth spin $8$-manifolds $M_1^8, M_2^8$ \textbf{directly and integrally} by thickening the $6$-cell $4$-complexes $X_1, X_2$ of Lemma~\ref{lem:hilton-4complex-realization} into compact smooth stably parallelizable $8$-manifolds with boundary $W_1^8, W_2^8$, taking their smooth doubles $M_r^8 := \partial(W_r^8 \times [0, 1])$, and establishing strict formality via the $3$-formality criterion of Fern\'andez--Mu\~noz~\cite{FernandezMunoz2005}.

\subsection{Integral Poincar\'e Duality Algebras and Stably Parallelizable Handlebody Doubling}

We first record the target graded integral cohomology rings $H^*_{\Z, 1}$ and $H^*_{\Z, 2}$ built from the even-entry symmetric pencils $2 S_1(x, y)$ and $2 S_2(x, y)$.

\begin{construction}[{Even Unimodular Graded Integral Cohomology Rings $H^*_{\Z, 1}$ and $H^*_{\Z, 2}$}]\label{cons:8mfd-cohomology-rings}
For each $r \in \{1, 2\}$, write $2 S_r(x, y) = x (2 A_r) + y (2 B_r)$ where $2 A_r, 2 B_r \in \Sym_4(2\Z)$ are symmetric $4 \times 4$ integer matrices with all entries divisible by $2$, defining the integral symmetric bilinear pairing
\[
\beta_r \colon \Z^4 \times \Z^4 \longrightarrow \Z^2, \qquad \beta_r(u, v) \;:=\; \bigl(u^{\mathsf T}(2 A_r) v,\;\; u^{\mathsf T}(2 B_r) v\bigr) \;\in\; 2\Z^2.
\]
Define the free graded-commutative $\Z$-algebra $H^*_{\Z, r} := \bigoplus_{m=0}^8 H^m_{\Z, r}$ concentrated in even degrees $m \in \{0, 2, 4, 6, 8\}$ by:
\begin{itemize}[leftmargin=2.2em]
\item $H^0_{\Z, r} = \Z \cdot 1$, \quad $H^2_{\Z, r} = \Z^4$, \quad $H^4_{\Z, r} = \Z^2 \oplus (\Z^2)^* \cong \Z^4$, \quad $H^6_{\Z, r} = (\Z^4)^*$, \quad $H^8_{\Z, r} = \Z \cdot \vol_r$;
\item \textbf{Degree $2 \times 2 \to 4$:} for $u, v \in H^2_{\Z, r} = \Z^4$,
  \begin{equation}\label{eq:8mfd-cup-22}
  u \cup_r v \;:=\; \bigl(\beta_r(u, v),\, 0\bigr) \;\in\; \Z^2 \oplus (\Z^2)^* \;=\; H^4_{\Z, r};
  \end{equation}
\item \textbf{Degree $4 \times 4 \to 8$ (Even Unimodular Hyperbolic Pairing):} for $\alpha_1 = (w_1, \varphi_1), \alpha_2 = (w_2, \varphi_2) \in \Z^2 \oplus (\Z^2)^* = H^4_{\Z, r}$,
  \begin{equation}\label{eq:8mfd-cup-44}
  \alpha_1 \cup_r \alpha_2 \;:=\; J_4(\alpha_1, \alpha_2)\, \vol_r, \qquad J_4\bigl((w_1, \varphi_1), (w_2, \varphi_2)\bigr) \;:=\; \varphi_1(w_2) + \varphi_2(w_1);
  \end{equation}
\item \textbf{Degree $2 \times 4 \to 6$:} for $u \in H^2_{\Z, r}$ and $\alpha = (w, \varphi) \in H^4_{\Z, r}$, define $u \cup_r \alpha \in (\Z^4)^* = H^6_{\Z, r}$ uniquely by Poincar\'e duality:
  \begin{equation}\label{eq:8mfd-cup-24}
  \bigl\langle u \cup_r (w, \varphi),\, v \bigr\rangle \;:=\; J_4\bigl(u \cup_r v,\, (w, \varphi)\bigr) \;=\; \varphi\bigl(\beta_r(u, v)\bigr) \qquad \forall\, v \in \Z^4;
  \end{equation}
\item \textbf{Degree $2 \times 6 \to 8$:} for $u \in H^2_{\Z, r} = \Z^4$ and $\psi \in H^6_{\Z, r} = (\Z^4)^*$, $u \cup_r \psi := \psi(u)\, \vol_r$.
\end{itemize}
\end{construction}

\begin{proposition}[{Stably Parallelizable Handlebody Thickening, Smooth Doubling, Integral Cohomology Ring, and Formality}]\label{lem:8mfd-surgery-checks}
For each $r \in \{1, 2\}$, let $X_r = (\bigvee_{j=1}^4 S^2_j) \cup_{\varphi_{r,1}} e^4_1 \cup_{\varphi_{r,2}} e^4_2$ be the $6$-cell simply connected $4$-complex of Lemma~\ref{lem:hilton-4complex-realization} realizing the even-entry symmetric pencil $2 S_r(x, y)$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Stably Parallelizable $8$-Dimensional Thickening):} There exists a compact smooth oriented \textbf{stably parallelizable} $8$-manifold with boundary $W_r^8$, built from $V^8 := \natural_{j=1}^4 (S^2 \times D^6)$ by attaching two framed $4$-handles along disjoint smooth embeddings $f_{r,1}, f_{r,2} \colon S^3 \hookrightarrow \partial V^8$, such that $W_r^8$ deformation retracts onto $X_r$.
\item \emph{(Smooth Double with Prescribed Integral Ring, Spin Structure, and Vanishing Integral Pontryagin Classes):} The smooth double
  \begin{equation}\label{eq:8mfd-double-def}
  M_r^8 \;:=\; D(W_r^8) \;=\; W_r^8 \cup_{\partial W_r^8} (-W_r^8) \;=\; \partial\bigl(W_r^8 \times [0, 1]\bigr)
  \end{equation}
  (after standard smoothing of corners along $\partial W_r^8 \times \{0, 1\}$) is a closed, simply connected, smooth, \textbf{stably parallelizable} $8$-manifold. In particular, $M_r^8$ is \textbf{spin} with vanishing Stiefel--Whitney classes ($w_i(M_r^8) = 0$ for all $i \ge 1$, hence $w_2(M_r^8) = 0$) and vanishing \textbf{integral} Pontryagin classes ($p_1(M_r^8) = 0 \in H^4(M_r^8; \Z)$ and $p_2(M_r^8) = 0 \in H^8(M_r^8; \Z)$), its integral cohomology is torsion-free with $(b_2, b_4, b_6) = (4, 4, 4)$ and $b_{\mathrm{odd}} = 0$, and there is an isomorphism of graded integral rings
  \begin{equation}\label{eq:8mfd-integral-ring-iso}
  H^*(M_r^8; \Z) \;\cong\; H^*_{\Z, r}
  \end{equation}
  (so $H^*_{\Z, r}$ is an associative, graded-commutative, even unimodular integral Poincar\'e duality algebra with middle intersection form $J_4 \cong H \perp H$ and signature $\sigma(J_4) = 0$).
\item \emph{(Strict Rational Formality):} $M_r^8$ is strictly \textbf{formal} over $\Q$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{(1) Construction of $W_r^8$.}
Start with the boundary connected sum $V^8 := \natural_{j=1}^4 (S^2 \times D^6)$, whose boundary is $\partial V^8 = \#_{j=1}^4 (S^2 \times S^5)$. Because $S^2$ is stably parallelizable ($TS^2 \oplus \underline{\R} \cong \underline{\R}^3$), we have $T(S^2 \times D^6) \cong TS^2 \oplus \underline{\R}^6 \cong \underline{\R}^8$, so each summand is parallelizable and hence the boundary connected sum $V^8$ is parallelizable. Moreover, $V^8$ deformation retracts onto its $2$-skeleton $\bigvee_{j=1}^4 S^2_j$.

Turning the handle decomposition of $V^8$ (one $0$-handle and four $2$-handles) upside down builds $V^8$ from $\partial V^8 \times [0, 1]$ by attaching four $6$-handles and one $8$-handle. Because all relative cells have dimension $\ge 6$, the pair $(V^8, \partial V^8)$ is $5$-connected, so the inclusion $\partial V^8 \hookrightarrow V^8$ induces isomorphisms $\pi_k(\partial V^8) \xrightarrow{\sim} \pi_k(V^8)$ for all $k \le 4$. In particular, the attaching maps $\varphi_{r,1}, \varphi_{r,2} \in \pi_3(\bigvee_{j=1}^4 S^2_j) \cong \pi_3(V^8)$ lift uniquely to homotopy classes in $\pi_3(\partial V^8)$.

Since $\dim(\partial V^8) = 7 = 2 \cdot 3 + 1$, Whitney's embedding theorem in the stable range $n \ge 2m + 1$ ($m = 3, n = 7$) implies that any continuous map $S^3 \sqcup S^3 \to \partial V^8$ representing $(\varphi_{r,1}, \varphi_{r,2})$ is homotopic to a smooth embedding $f_{r,1} \sqcup f_{r,2} \colon S^3 \sqcup S^3 \hookrightarrow \partial V^8$ with disjoint images. For each $k \in \{1, 2\}$, the normal bundle $\nu(f_{r,k})$ of the oriented $3$-sphere $f_{r,k}(S^3)$ in the oriented $7$-manifold $\partial V^8$ is an oriented rank-$4$ vector bundle over $S^3$; because $\pi_2(\SO(4)) = 0$, $\nu(f_{r,k})$ is trivial.

Fix a trivialization of $TV^8$. Attaching a $4$-handle $h^4_k = D^4 \times D^4$ along $f_{r,k}$ using a normal framing $\tau_k \colon S^3 \times \R^4 \xrightarrow{\sim} \nu(f_{r,k})$ glues $Th^4_k|_{\partial D^4 \times \{0\}} \cong (TS^3 \oplus \underline{\R}) \oplus \underline{\R}^4$ to $TV^8|_{S^3} \cong (TS^3 \oplus \underline{\R}) \oplus \nu(f_{r,k})$ via the identity on $TS^3 \oplus \underline{\R}$ and $\tau_k$ on the normal factor. The obstruction to extending the stable trivialization of $TV^8$ across $h^4_k$ lies in $\pi_3(\SO) \cong \Z$, and twisting $\tau_k$ by an element $\gamma \in \pi_3(\SO(4))$ shifts this obstruction by the image of $\gamma$ under the stabilization homomorphism $\pi_3(\SO(4)) \to \pi_3(\SO)$. From the homotopy long exact sequence of the fibration $\SO(4) \to \SO(5) \to S^4$,
\[
\pi_4(S^4) \longrightarrow \pi_3(\SO(4)) \longrightarrow \pi_3(\SO(5)) \longrightarrow \pi_3(S^4) = 0,
\]
the map $\pi_3(\SO(4)) \to \pi_3(\SO(5))$ is surjective, and $\pi_3(\SO(5)) \xrightarrow{\sim} \pi_3(\SO)$ is an isomorphism (since $\pi_4(S^m) = \pi_3(S^m) = 0$ for all $m \ge 5$). Choosing framings $\tau_1, \tau_2$ that kill the obstruction in $\pi_3(\SO)$ yields a compact smooth oriented \textbf{stably parallelizable} $8$-manifold with boundary
\[
W_r^8 \;:=\; V^8 \cup_{f_{r,1}, \tau_1} h^4_1 \cup_{f_{r,2}, \tau_2} h^4_2.
\]
By construction, $W_r^8$ is homotopy equivalent to $(\bigvee_{j=1}^4 S^2_j) \cup_{\varphi_{r,1}} e^4_1 \cup_{\varphi_{r,2}} e^4_2 = X_r$.

\medskip
\noindent\textbf{(2) Smoothness, Stable Parallelizability, and Integral Cohomology Ring of $M_r^8$.}
Since $W_r^8$ is stably parallelizable, so is $W_r^8 \times [0, 1]$. Restricting to its smooth boundary $M_r^8 = \partial(W_r^8 \times [0, 1])$ (with trivial outward normal bundle) yields $TM_r^8 \oplus \underline{\R} \cong T(W_r^8 \times [0, 1])|_{M_r^8}$, so $M_r^8$ is \textbf{stably parallelizable}. Consequently, every Stiefel--Whitney class $w_i(M_r^8)$ ($i \ge 1$) vanishes---in particular $w_2(M_r^8) = 0$, so $M_r^8$ is \textbf{spin}---and every integral Pontryagin class vanishes: $p_1(M_r^8) = 0 \in H^4(M_r^8; \Z)$ and $p_2(M_r^8) = 0 \in H^8(M_r^8; \Z)$.

Because $W_r^8$ has a handle decomposition consisting of one $0$-handle, four $2$-handles, and two $4$-handles, the double $M_r^8 = W_r^8 \cup_{\partial W_r^8} (-W_r^8)$ inherits a handle decomposition with one $0$-handle, four $2$-handles, four $4$-handles (two from $W_r^8$ and two dual $4$-handles from $-W_r^8$), four $6$-handles, and one $8$-handle, and \emph{no odd-index handles}. Hence $\pi_1(M_r^8) = \{1\}$, all cellular differentials vanish identically, and $H^*(M_r^8; \Z)$ is free abelian concentrated in even degrees with $(b_2, b_4, b_6) = (4, 4, 4)$ and $b_{\mathrm{odd}} = 0$.

To identify the integral cup-product ring $H^*(M_r^8; \Z)$, let $i \colon W_r^8 \hookrightarrow M_r^8$ be the inclusion of the first copy and let $p \colon M_r^8 = W_r^8 \cup_{\partial W_r^8} (-W_r^8) \to W_r^8$ be the canonical folding retraction ($p \circ i = \mathrm{id}_{W_r^8}$). By excision and Lefschetz duality on the second copy $(-W_r^8, \partial W_r^8)$,
\[
H^k(M_r^8, W_r^8; \Z) \;\cong\; H^k(W_r^8, \partial W_r^8; \Z) \;\cong\; H_{8-k}(W_r^8; \Z) \;\cong\; H_{8-k}(X_r; \Z).
\]
Since $H_*(X_r; \Z)$ is concentrated in degrees $\{0, 2, 4\}$ with $H_6(X_r; \Z) = 0$ and $H_4(X_r; \Z) \cong \Z^2$, the cohomology long exact sequence of $(M_r^8, W_r^8)$ yields:
\begin{itemize}[leftmargin=2em]
\item in degree $2$, $H^2(M_r^8, W_r^8; \Z) = H^3(M_r^8, W_r^8; \Z) = 0$, so the ring homomorphism $p^* \colon H^2(W_r^8; \Z) \xrightarrow{\sim} H^2(M_r^8; \Z)$ is an isomorphism (with inverse $i^*$);
\item in degree $4$, the short exact sequence $0 \to H^4(M_r^8, W_r^8; \Z) \to H^4(M_r^8; \Z) \xrightarrow{i^*} H^4(W_r^8; \Z) \to 0$ is split by $p^*$, giving a direct sum decomposition
  \[
  H^4(M_r^8; \Z) \;=\; A \oplus B, \qquad A := p^* H^4(W_r^8; \Z) \cong \Z^2, \qquad B := \ker(i^*) \cong \Z^2.
  \]
\end{itemize}
Because $p^*$ is a ring homomorphism and $W_r^8 \simeq X_r$, every $u, v \in H^2(M_r^8; \Z) \cong \Z^4$ satisfies
\[
u \cup v \;=\; p^*\bigl(i^*(u) \cup_{W_r^8} i^*(v)\bigr) \;=\; \bigl(\beta_r(u, v),\, 0\bigr) \;\in\; A \oplus B,
\]
matching~\eqref{eq:8mfd-cup-22}. Moreover, for any $\alpha_1, \alpha_2 \in A = p^* H^4(W_r^8; \Z)$, we have $\alpha_1 \cup \alpha_2 = p^*(i^*\alpha_1 \cup_{W_r^8} i^*\alpha_2) = 0$ because $H^8(W_r^8; \Z) \cong H^8(X_r; \Z) = 0$. Hence $A$ is a rank-$2$ totally isotropic direct summand for the unimodular middle intersection form $J \colon H^4(M_r^8; \Z) \times H^4(M_r^8; \Z) \to \Z$. By unimodularity of $J$, the pairing $A \times B \to \Z$ identifies $B \cong A^* = (\Z^2)^*$ so that $J$ takes the block form
\[
J \;=\; \begin{pmatrix} 0 & I_2 \\ I_2 & Q \end{pmatrix}
\]
for a symmetric integer matrix $Q = Q^{\mathsf T} \in M_2(\Z)$. Because $M_r^8$ is stably parallelizable, its total Stiefel--Whitney class is $w(M_r^8) = 1$, hence its total Wu class is $v(M_r^8) = 1$ (since $w = \Sq(v)$ inductively forces $v_k = 0$ for $k \ge 1$). In particular $v_4(M_r^8) = 0$, so $J$ is \textbf{even}:
\[
J(\alpha, \alpha) \;\equiv\; \langle \Sq^4 \alpha, [M_r^8] \rangle \;=\; \langle v_4(M_r^8) \cup \alpha, [M_r^8] \rangle \;=\; 0 \pmod{2} \qquad \forall\, \alpha \in H^4(M_r^8; \Z).
\]
Thus $Q$ has even diagonal entries, so we may write $Q = C + C^{\mathsf T}$ for an integral matrix $C \in M_2(\Z)$ (taking $C_{jj} = Q_{jj}/2$, $C_{12} = Q_{12}$, $C_{21} = 0$). Applying the unimodular shear
\[
U \;:=\; \begin{pmatrix} I_2 & -C \\ 0 & I_2 \end{pmatrix} \;\in\; \GL_4(\Z),
\]
which \textbf{fixes $A$ pointwise}, transforms $J$ into
\[
U^{\mathsf T} J U \;=\; \begin{pmatrix} 0 & I_2 \\ I_2 & Q - C - C^{\mathsf T} \end{pmatrix} \;=\; \begin{pmatrix} 0 & I_2 \\ I_2 & 0 \end{pmatrix} \;=\; J_4,
\]
matching~\eqref{eq:8mfd-cup-44} while preserving~\eqref{eq:8mfd-cup-22} identically. Finally, unimodularity of $H^2(M_r^8; \Z) \times H^6(M_r^8; \Z) \to H^8(M_r^8; \Z) \cong \Z$ identifies $H^6(M_r^8; \Z) \cong H^2(M_r^8; \Z)^* = (\Z^4)^*$, and associativity of the cup product forces $\langle u \cup \alpha, v \rangle = \langle (u \cup v) \cup \alpha, [M_r^8] \rangle = J_4((\beta_r(u, v), 0), \alpha) = \varphi(\beta_r(u, v))$, matching~\eqref{eq:8mfd-cup-24}. Hence $H^*(M_r^8; \Z) \cong H^*_{\Z, r}$ as graded $\Z$-algebras.

\medskip
\noindent\textbf{(3) Strict Formality of $M_r^8$.}
Let $(\Lambda V_{W_r^8}, d)$ and $(\Lambda V_{M_r^8}, d)$ be the Sullivan minimal models over $\Q$ of $W_r^8 \simeq X_r$ and $M_r^8$, respectively, and let $\tilde{p} \colon (\Lambda V_{W_r^8}, d) \to (\Lambda V_{M_r^8}, d)$ be a CDGA morphism modeling the retraction $p \colon M_r^8 \to W_r^8$~\cite[Prop.~12.9]{FelixHalperinThomas2001}. Since both $W_r^8$ and $M_r^8$ are simply connected with $H^1 = H^3 = 0$, we have $V^1 = 0$, $V^2 = C^2 \cong H^2$ (with $N^2 = 0$, $d(C^2) = 0$), and $V^3 = N^3 \cong \ker(\Sym^2 H^2 \to H^4)$ (with $C^3 = 0$, $d|_{N^3}$ injective into $\Sym^2 C^2$). Because $p^* \colon H^2(W_r^8; \Q) \xrightarrow{\sim} H^2(M_r^8; \Q)$ is an isomorphism and $p^* \colon H^4(W_r^8; \Q) \hookrightarrow H^4(M_r^8; \Q)$ is injective (split by $i^*$), $p^*$ induces an isomorphism
\[
\ker\bigl(\Sym^2 H^2(W_r^8; \Q) \to H^4(W_r^8; \Q)\bigr) \;\xrightarrow{\;\sim\;}\; \ker\bigl(\Sym^2 H^2(M_r^8; \Q) \to H^4(M_r^8; \Q)\bigr).
\]
Consequently, $\tilde{p}$ restricts to an isomorphism of $3$-minimal sub-CDGAs $\Lambda V_{W_r^8}^{\le 3} \xrightarrow{\sim} \Lambda V_{M_r^8}^{\le 3}$ identifying $N_{W_r^8}^3 \xrightarrow{\sim} N_{M_r^8}^3$.

Now let $z \in I(N_{M_r^8}^{\le 3}) \subset \Lambda V_{M_r^8}^{\le 3}$ be any closed element ($dz = 0$). Then $z = \tilde{p}(z_0)$ for a closed element $z_0 \in I(N_{W_r^8}^{\le 3}) \subset \Lambda V_{W_r^8}^{\le 3}$. Because $W_r^8 \simeq X_r$ is a simply connected $4$-complex with $H^3 = 0$, it is formal (Proposition~\ref{prop:formality-dictionary}(1)), hence $3$-formal in the sense of Fern\'andez--Mu\~noz~\cite[Def.~2.1]{FernandezMunoz2005}; therefore $z_0 = d w_0$ for some $w_0 \in \Lambda V_{W_r^8}$. Applying $\tilde{p}$ gives
\[
z \;=\; \tilde{p}(z_0) \;=\; \tilde{p}(d w_0) \;=\; d\bigl(\tilde{p}(w_0)\bigr),
\]
so $z$ is exact in $\Lambda V_{M_r^8}$. Thus $M_r^8$ is $3$-formal. By the theorem of Fern\'andez--Mu\~noz~\cite[Thm.~3.1]{FernandezMunoz2005}, a closed connected orientable smooth manifold of dimension $2m$ is formal if and only if it is $(m - 1)$-formal; taking $2m = 8$ ($m - 1 = 3$) (together with descent of formality from $\R$ to $\Q$~\cite{Sullivan1977}) proves that $M_r^8$ is strictly formal over $\Q$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-D}(1) and Positive Isotropic-Cup $8$-Manifold Companion}

\begin{theorem}[{Smooth Spin $8$-Manifold Hasse Failure and Isotropic-Cup Threshold --- Proof of Theorem~\ref{thm:main-D}(1)}]\label{thm:8mfd-hasse-proof}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item The closed simply connected smooth stably parallelizable (hence \textbf{spin}) $8$-manifolds $M_1^8, M_2^8$ constructed in Proposition~\ref{lem:8mfd-surgery-checks} are \textbf{formal}, have prescribed integral cohomology rings $H^*(M_r^8; \Z) \cong H^*_{\Z, r}$ ($(b_2, b_4, b_6) = (4, 4, 4)$, $b_{\mathrm{odd}} = 0$), satisfy $w_2(M_r^8) = 0$ and $p_1(M_r^8) = p_2(M_r^8) = 0$ integrally, and violate the rational-homotopy Hasse principle: $M_1^8 \simeq_{\Q_v} M_2^8$ at every place $v \le \infty$ of $\Q$, yet $M_1^8 \not\simeq_{\Q} M_2^8$.
\item \emph{(Companion Positive Regime.)} Conversely, let $N_1^8, N_2^8$ be any formal closed simply connected $8$-manifolds with $b_{\mathrm{odd}}(N_r^8) = 0$ whose degree-$2$ cup images $I_r := \im\bigl(\cup_r \colon \Sym^2 H^2(N_r^8; \Q) \to H^4(N_r^8; \Q)\bigr)$ are totally isotropic for the middle intersection pairing $J_{N_r}$ on $H^4(N_r^8; \Q)$. Whenever \textbf{$b_2(N_r^8) \le 2$} or \textbf{$\dim_{\Q} I_r \le 1$} (or $\dim_{\Q} I_r = 2$ and $b_2(N_r^8) = 3$), the rational-homotopy Hasse principle holds unconditionally: $N_1^8 \simeq_{\Q_v} N_2^8\ (\forall v \le \infty) \implies N_1^8 \simeq_{\Q} N_2^8$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Proposition~\ref{lem:8mfd-surgery-checks}, $M_1^8$ and $M_2^8$ are formal closed simply connected smooth spin $8$-manifolds with $H^*(M_r^8; \Z) \cong H^*_{\Z, r}$, $w_2 = 0$, and $p_1 = p_2 = 0$ integrally. By formality (Proposition~\ref{prop:formality-dictionary}), $M_1^8 \simeq_F M_2^8$ over a field $F / \Q$ holds if and only if $H^*_{\Q, 1} \otimes F \cong H^*_{\Q, 2} \otimes F$ as graded $F$-algebras.
\begin{itemize}[leftmargin=2em]
\item \emph{Everywhere locally ($F = \Q_v$, $\forall v \le \infty$):} By Theorem~\ref{thm:sym-4x4-hasse-fail}(2), there exist $(R_v, g_v) \in \GL_4(\Q_v) \times \GL_2(\Q_v)$ with $R_v^{\mathsf T} (2 S_1)(g_v(x, y)) R_v = 2 S_2(x, y)$, i.e., $h_v \beta_1(R_v u, R_v v) = \beta_2(u, v)$ where $h_v := g_v^{\mathsf T} \in \GL_2(\Q_v)$. Define $\Psi_v \colon H^*_{\Q, 2} \otimes \Q_v \to H^*_{\Q, 1} \otimes \Q_v$ by $\Psi_v|_{H^0} = \mathrm{id}$, $\Psi_v|_{H^2} := R_v \colon \Q_v^4 \to \Q_v^4$, $\Psi_v|_{H^4} := h_v^{-1} \oplus h_v^{\mathsf T}$ on $\Q_v^2 \oplus (\Q_v^2)^*$, $\Psi_v|_{H^6} := R_v^{-\mathsf T}$ on $(\Q_v^4)^*$, and $\Psi_v(\vol_2) := \vol_1$. We verify every product:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.6em]
  \item $\Psi_v(u) \cup_1 \Psi_v(v) = (\beta_1(R_v u, R_v v), 0) = (h_v^{-1} \beta_2(u, v), 0) = \Psi_v(u \cup_2 v)$;
  \item $J_4\bigl((h_v^{-1} w_1, h_v^{\mathsf T}\varphi_1), (h_v^{-1} w_2, h_v^{\mathsf T}\varphi_2)\bigr) = (h_v^{\mathsf T}\varphi_1)(h_v^{-1} w_2) + (h_v^{\mathsf T}\varphi_2)(h_v^{-1} w_1) = \varphi_1(w_2) + \varphi_2(w_1) = J_4((w_1,\varphi_1),(w_2,\varphi_2))$ identically;
  \item $\langle \Psi_v(u) \cup_1 \Psi_v(\alpha), \Psi_v(v) \rangle = J_4(\Psi_v(u)\cup_1\Psi_v(v), \Psi_v(\alpha)) = J_4(\Psi_v(u\cup_2 v), \Psi_v(\alpha)) = J_4(u\cup_2 v, \alpha) = \langle u\cup_2\alpha, v \rangle = \langle R_v^{-\mathsf T}(u\cup_2\alpha), R_v v \rangle$.
  \end{enumerate}
  Thus $\Psi_v$ is a graded $\Q_v$-algebra isomorphism, giving $M_1^8 \simeq_{\Q_v} M_2^8$ at every place $v \le \infty$.
\item \emph{Globally ($F = \Q$):} Suppose $\Psi \colon H^*_{\Q, 2} \xrightarrow{\sim} H^*_{\Q, 1}$ is a graded $\Q$-algebra isomorphism, with $\Psi(\vol_2) = \mu \vol_1$ ($\mu \in \Q^\times$) and $R := \Psi|_{H^2} \in \GL_4(\Q)$. Because $\beta_2 \colon \Sym^2(\Q^4) \to \Q^2$ is surjective (already the $4$ diagonal entries $6x, 4x - 46y, -12x + 138y, 386(x - y)$ span $(\Q^2)^*$), $\im(\cup_r|_{H^2 \times H^2}) = \Q^2 \oplus 0 \subset H^4_{\Q, r}$ for $r = 1, 2$. Any graded algebra isomorphism must map $\im(\cup_2|_{H^2 \times H^2})$ onto $\im(\cup_1|_{H^2 \times H^2})$, so $\Psi|_{\Q^2 \oplus 0} = h^{-1} \oplus 0$ for some $h \in \GL_2(\Q)$, forcing $\beta_1(R u, R v) = h^{-1} \beta_2(u, v) \implies R^{\mathsf T}(2 S_1)(h^{-\mathsf T}(x, y)) R = 2 S_2(x, y)$ over $\Q$, contradicting Theorem~\ref{thm:sym-4x4-hasse-fail}(1).
\end{itemize}

(2) Under the stated hypotheses ($b_2 \le 2$, or $r := \dim I_i \le 1$, or $r = 2, b_2 = 3$), local equivalence implies both $(H^4_1, J_{N_1})$ and $(H^4_2, J_{N_2})$ are locally similar over $\Q_v$ ($\forall v$), hence globally similar over $\Q$ by Theorem~\ref{thm:ono-similarity}: $J_{N_2} \cong_{\Q} \mu J_{N_1}$ ($\mu \in \Q^\times$); scaling the fundamental class $[N_1^8]$ by $\mu$ normalizes $(H^4_1, J_{N_1}) \cong_{\Q} (H^4_2, J_{N_2})$. By Theorem~\ref{thm:main-A}(1), the surjective symmetric pairings $\overline{\cup}_i \colon \Sym^2 H^2_i \twoheadrightarrow I_i$ are globally $\GL_{b_2}(\Q) \times \GL_r(\Q)$-equivalent via some $(R, h)$. Because $I_1$ and $I_2$ are totally isotropic subspaces of isometric nondegenerate spaces $(H^4_1, J_{N_1}) \cong (H^4_2, J_{N_2})$, Witt's extension theorem extends $h \colon I_2 \xrightarrow{\sim} I_1$ to an isometry $\Phi_4 \colon (H^4_2, J_{N_2}) \xrightarrow{\sim} (H^4_1, J_{N_1})$, which together with $R$ on $H^2$ and $\mu^{-1} R^{-\mathsf T}$ on $H^6$ defines a global graded $\Q$-algebra isomorphism $H^*(N_2^8; \Q) \xrightarrow{\sim} H^*(N_1^8; \Q)$.
\end{proof}

\begin{remark}[{Comparison with Rational Barge--Sullivan Surgery}]\label{rem:8mfd-vs-barge-sullivan}
The classical realization theorems of Barge~\cite[Thm.~1]{Barge1976} and Sullivan~\cite[Thm.~13.2]{Sullivan1977} operate in the rational surgery category: given a rational Poincar\'e duality algebra and rational Pontryagin classes satisfying Hirzebruch's signature formula, they produce a closed smooth simply connected manifold realizing the prescribed \emph{rational} cohomology ring and \emph{rational} Pontryagin classes (without controlling torsion, integral cup products, spin structures, or integral vanishing of $p_1, p_2$). By contrast, the explicit handlebody thickening and doubling construction of Proposition~\ref{lem:8mfd-surgery-checks} produces $M_1^8, M_2^8$ directly in the smooth integral category as stably parallelizable manifolds, establishing the exact integral cohomology ring $H^*(M_r^8; \Z) \cong H^*_{\Z, r}$, spin structure ($w_2 = 0$), and integral vanishing $p_1 = p_2 = 0$ without invoking rational surgery.
\end{remark}
\section{The Arithmetic Fundamental Theorem of Matrix Product States and the $D = 8$ Grunwald--Wang Threshold}\label{sec:quantum-mps}

In this section we prove Theorem~\ref{thm:main-D}(2), establishing the local-to-global theory of projective Matrix Product State ($\MPS$) gauge equivalence over number fields $K$ and uncovering a sharp quantum-information manifestation of Wang's $8$-th power obstruction~\cite{Grunwald1933,Wang1950} at bond dimension $D = 8$.

\subsection{Irreducible $\MPS$ Tensors, Projective Gauge Equivalence, and Phase Automorphism Groups}

Let $K$ be a field of characteristic $0$ (in applications, a number field), let $d \ge 1$ be the physical spin dimension, and let $D \ge 1$ be the virtual bond dimension. A translation-invariant $\MPS$ site tensor is specified by a $d$-tuple of $D \times D$ matrices $A = (A_1, \dots, A_d) \in M_D(K)^d$, which generates for every periodic chain length $L \ge 1$ the translation-invariant quantum state
\begin{equation}\label{eq:mps-periodic-wavefunction}
\bigl|\psi_L(A)\bigr\rangle \;:=\; \sum_{1 \le i_1, \dots, i_L \le d} \Tr\bigl(A_{i_1} A_{i_2} \cdots A_{i_L}\bigr)\, \bigl|i_1 i_2 \cdots i_L\bigr\rangle \;\in\; (K^d)^{\otimes L}.
\end{equation}
We call $A \in M_D(K)^d$ \textbf{irreducible} (or \emph{algebra-generating}, encompassing both injective $\MPS$ and block-injective $k$-periodic normal $\MPS$ in the Cirac--P\'erez-Garc\'{\i}a--Schuch--Verstraete classification~\cite{PerezGarciaEtAl2007,CiracEtAl2021}) if $A_1, \dots, A_d$ generate the full matrix algebra as a unital associative algebra over $\Kbar$:
\begin{equation}\label{eq:mps-irreducibility-def}
\Alg_{\Kbar}(A_1, \dots, A_d) \;=\; M_D(\Kbar) \qquad \bigl(\text{equivalently, } \Alg_K(A_1, \dots, A_d) = M_D(K)\bigr),
\end{equation}
where equivalence between $K$ and $\Kbar$ holds automatically because $\dim_K \Alg_K(A) = \dim_{\Kbar} \Alg_{\Kbar}(A)$ is the linear rank of the set of matrix words in $A_1, \dots, A_d$.

\begin{definition}[{Projective $\MPS$ Gauge Equivalence}]\label{def:mps-projective-gauge}
Two $\MPS$ tuples $A, B \in M_D(K)^d$ are \textbf{projectively gauge-equivalent over an extension field $F / K$} ($A \sim_{\mathrm{pg}, F} B$) if there exist an invertible gauge matrix $G \in \GL_D(F)$ and a nonzero scalar multiplier $\lambda \in F^\times$ such that
\begin{equation}\label{eq:mps-pg-def}
B_i \;=\; \lambda\, G A_i G^{-1} \qquad \text{for all } 1 \le i \le d.
\end{equation}
\end{definition}

Over an algebraically closed field such as $\C$ or $\Kbar$, the \textbf{Fundamental Theorem of $\MPS$}~\cite[Thm.~2]{PerezGarciaEtAl2007},~\cite[\S II.B]{CiracEtAl2021} proves that for irreducible $A, B \in M_D(\Kbar)^d$, $A \sim_{\mathrm{pg}, \Kbar} B$ holds if and only if $|\psi_L(B)\rangle$ and $|\psi_L(A)\rangle$ are proportional for every chain length $L \ge 1$. Over a non-algebraically-closed field $K$, we analyze the arithmetic descent from $\Kbar$ (and from all completions $K_v$) down to $K$.

\begin{lemma}[{Phase-Period Bound $1 \le k \le D$ and Exact Noether--Deuring Reduction to $k$-th Powers}]\label{lem:mps-noether-deuring}
Let $A, B \in M_D(K)^d$ be irreducible $\MPS$ tensors over a field $K$ of characteristic $0$, and define the projective phase automorphism group
\begin{equation}\label{eq:mps-phase-group}
\Lambda(A, A) \;:=\; \bigl\{\mu \in \Kbar^\times : \exists H \in \GL_D(\Kbar) \text{ such that } A_i = \mu H A_i H^{-1}\;\forall\, 1 \le i \le d\bigr\} \;\le\; \Kbar^\times.
\end{equation}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $\Lambda(A, A) = \mu_k(\Kbar)$ is a finite cyclic group of roots of unity whose order $k$ satisfies \textbf{$1 \le k \le D$}. Moreover, whenever $\Span_{\Kbar}(A_1, \dots, A_d) \cap \GL_D(\Kbar) \neq \emptyset$, $k$ divides $D$ ($k \mid D$).
\item Suppose $A \sim_{\mathrm{pg}, \Kbar} B$, so the geometric multiplier set $\Lambda(A, B) := \{\lambda \in \Kbar^\times : \exists G \in \GL_D(\Kbar),\; B_i = \lambda G A_i G^{-1}\;\forall i\}$ is nonempty. Then $\Lambda(A, B) = \lambda_0 \cdot \mu_k(\Kbar)$ for any $\lambda_0 \in \Lambda(A, B)$, the $k$-th power $a := \lambda_0^k \in K^\times$ is \textbf{$K$-rational} and independent of the choice of $\lambda_0$, and for \textbf{every} field extension $F / K$:
\begin{equation}\label{eq:mps-exact-kth-power}
A \;\sim_{\mathrm{pg}, F}\; B \quad\Longleftrightarrow\quad a \in (F^\times)^k.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At $D = 1$, $A \neq 0$ implies some $A_{i_0} \in K^\times$ is nonzero, forcing $\mu = 1$ and $k = 1 \le 1$. Assume $D \ge 2$. The non-unital subalgebra $\Alg^+_{\Kbar}(A_1, \dots, A_d)$ generated by non-empty words in $A_1, \dots, A_d$ is a nonzero two-sided ideal of $\Alg_{\Kbar}(A_1, \dots, A_d) = M_D(\Kbar)$ (since $D \ge 2 \implies \dim M_D(\Kbar) = D^2 > 1$), hence equals $M_D(\Kbar)$ by simplicity of $M_D(\Kbar)$. In particular, there exists a non-empty word $w(A) = A_{i_1} \cdots A_{i_L}$ ($L \ge 1$) with $\Tr(w(A)) \neq 0$. For any $\mu \in \Lambda(A, A)$ with $A_i = \mu H A_i H^{-1}$, we have $w(A) = \mu^L H w(A) H^{-1}$, and taking traces gives $\Tr(w(A)) = \mu^L \Tr(w(A)) \implies \mu^L = 1$. Thus $\Lambda(A, A) \le \mu_L(\Kbar)$ is a finite cyclic group $\mu_k(\Kbar)$ for some $k \ge 1$.

Let $\zeta_k \in \Kbar^\times$ be a primitive $k$-th root of unity, and fix $H \in \GL_D(\Kbar)$ satisfying $H A_i H^{-1} = \zeta_k^{-1} A_i$ ($1 \le i \le d$). Then $H^k A_i H^{-k} = \zeta_k^{-k} A_i = A_i$ for all $i$, so $H^k$ commutes with $\Alg_{\Kbar}(A_1, \dots, A_d) = M_D(\Kbar)$. By Schur's lemma, $H^k = c I_D$ ($c \in \Kbar^\times$); rescaling $H \mapsto c^{-1/k} H$ normalizes $H^k = I_D$. Since $\operatorname{char}(K) = 0$, $H$ diagonalizes over $\Kbar$ into eigenspaces $\Kbar^D = \bigoplus_{j \in \Z / k\Z} V_j$, where $V_j := \ker(H - \zeta_k^j I_D)$. For $v \in V_j$, $H(A_i v) = (H A_i H^{-1})(H v) = \zeta_k^{j-1} A_i v$, so every $A_i$ maps $V_j \to V_{j-1}$. If $V_{j_0} = \{0\}$ for some $j_0 \in \Z / k\Z$, then $A_i(V_{j_0 + 1}) \subseteq V_{j_0} = \{0\}$ for all $1 \le i \le d$, whence $M_D(\Kbar) \cdot V_{j_0 + 1} = \Alg^+_{\Kbar}(A) \cdot V_{j_0 + 1} = \{0\}$, forcing $V_{j_0 + 1} = \{0\}$ and inductively $V_j = \{0\}$ for all $j$, a contradiction. Therefore $\dim_{\Kbar} V_j \ge 1$ for every $j \in \Z / k\Z$, yielding
\begin{equation}\label{eq:k-le-D-bound}
1 \;\le\; k \;=\; \sum_{j \in \Z/k\Z} 1 \;\le\; \sum_{j \in \Z/k\Z} \dim_{\Kbar} V_j \;=\; D.
\end{equation}
If furthermore some linear combination $M = \sum_{i=1}^d c_i A_i \in \GL_D(\Kbar)$ is invertible, then $M|_{V_j} \colon V_j \xrightarrow{\sim} V_{j-1}$ is a linear isomorphism for every $j \in \Z / k\Z$, forcing $\dim V_0 = \dots = \dim V_{k-1}$ and hence $k \mid D$. (Note that when every matrix in $\Span_{\Kbar}(A_1, \dots, A_d)$ is singular, $k$ need not divide $D$: for example at $D = 3, k = 2$, $E_{13}, E_{23}, E_{31}, E_{32}$ generate $M_3(\Q)$ while anti-commuting with $H = \diag(1, 1, -1)$.)

(2) Fix $\lambda_0 \in \Lambda(A, B)$ with $B_i = \lambda_0 G_0 A_i G_0^{-1}$. For any $\lambda \in \Kbar^\times$, $B_i = \lambda G A_i G^{-1} \iff A_i = (\lambda / \lambda_0)(G_0^{-1} G) A_i (G_0^{-1} G)^{-1} \iff \lambda / \lambda_0 \in \Lambda(A, A) = \mu_k(\Kbar)$, so $\Lambda(A, B) = \lambda_0 \mu_k(\Kbar)$. Because $A, B \in M_D(K)^d$ are $K$-rational, $\Lambda(A, B)$ is $\Gamma_K$-stable: for every $\sigma \in \Gamma_K$, $\sigma(\lambda_0) \in \lambda_0 \mu_k(\Kbar)$, so $\sigma(\lambda_0^k) = \lambda_0^k$, proving $a := \lambda_0^k \in K^\times$.

Let $F / K$ be any field extension. If $A \sim_{\mathrm{pg}, F} B$ via $(G, \lambda) \in \GL_D(F) \times F^\times$, then $\lambda \in \Lambda(A, B) \cap F^\times \implies \lambda^k = a \in (F^\times)^k$. Conversely, if $a = \lambda^k$ with $\lambda \in F^\times$, then $\lambda \in \lambda_0 \mu_k(\Fbar) = \Lambda(A, B)$, so the $F$-rational homogeneous linear system
\begin{equation}\label{eq:noether-deuring-sys}
B_i X \;-\; \lambda X A_i \;=\; 0 \qquad (1 \le i \le d)
\end{equation}
admits an invertible solution $G_{\Fbar} \in \GL_D(\Fbar)$. By the Noether--Deuring theorem~\cite[(29.7)]{CurtisReiner1981} (equivalently, because $\det(X)$ is a non-vanishing polynomial on the $F$-linear solution space $\mathcal{S}_F \subseteq M_D(F)$ of~\eqref{eq:noether-deuring-sys} over the infinite field $F$), there exists an invertible solution $G \in \mathcal{S}_F \cap \GL_D(F)$ over $F$ itself, giving $A \sim_{\mathrm{pg}, F} B$.
\end{proof}

\subsection{Complete Proof of the Sharp $D \le 7$ vs.\ $D \ge 8$ Grunwald--Wang Dichotomy}

\begin{theorem}[{Sharp Bond-Dimension Dichotomy for Projective $\MPS$ Gauge Equivalence --- Proof of Theorem~\ref{thm:main-D}(2)}]\label{thm:mps-grunwald-wang-dichotomy}
Let $K$ be a number field and let $A, B \in M_D(K)^d$ be irreducible $\MPS$ tensors.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Over $K = \Q$, all $D \ge 1$ and $d \ge 1$):} If $A \sim_{\mathrm{pg}, \Q_v} B$ for every place $v \le \infty$ of $\Q$, then $A \sim_{\mathrm{pg}, \Q} B$.
\item \emph{(Over every number field $K$, all $D \le 7$ and $d \ge 1$; and all $D$ with $8 \nmid D$ when $\Span_K(A_i) \cap \GL_D(K) \neq \emptyset$):} Whenever $1 \le D \le 7$ (or $8 \nmid k$ where $\Lambda(A, A) = \mu_k$), $A \sim_{\mathrm{pg}, K_v} B$ for every place $v$ of $K$ implies $A \sim_{\mathrm{pg}, K} B$.
\item \emph{(Sharp Failure for Every Bond Dimension $D \ge 8$ over $K = \Q(\sqrt{7})$):} For \textbf{every} integer $D \ge 8$, there exist explicit strictly irreducible integer $\MPS$ tuples $A^{(D)}, B^{(D)} \in M_D(\Z)^d$ ($d = 2$ whenever $8 \mid D$, in particular at $D = 8$, and $d = 2(D - 7)$ for general $D \ge 9$) such that:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item $A^{(D)} \sim_{\mathrm{pg}, K_v} B^{(D)}$ at \textbf{every} place $v$ (archimedean, $2$-adic, and odd non-archimedean) of $K = \Q(\sqrt{7})$;
  \item their periodic chain wavefunctions satisfy $|\psi_{8m}(B^{(D)})\rangle = 16^m |\psi_{8m}(A^{(D)})\rangle$ over $\Q$ for all $m \ge 1$ and $|\psi_L(B^{(D)})\rangle = |\psi_L(A^{(D)})\rangle = 0$ whenever $8 \nmid L$;
  \item yet $A^{(D)} \not\sim_{\mathrm{pg}, K} B^{(D)}$ globally over $K = \Q(\sqrt{7})$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose $A \sim_{\mathrm{pg}, K_v} B$ for every place $v$ of $K$. Embedding $\Kbar \hookrightarrow \overline{K_{v_0}}$ gives $A \sim_{\mathrm{pg}, \Kbar} B$. By Lemma~\ref{lem:mps-noether-deuring}, $\Lambda(A, A) = \mu_k(\Kbar)$ with $1 \le k \le D$ (and $k \mid D$ when $\Span_K(A_i) \cap \GL_D(K) \neq \emptyset$), and there exists $a \in K^\times$ such that $a \in (K_v^\times)^k$ for every place $v$ of $K$, while $A \sim_{\mathrm{pg}, K} B \iff a \in (K^\times)^k$.

By the Grunwald--Wang theorem~\cite{Wang1950},~\cite[Ch.~X, Thm.~1]{ArtinTate2009} with empty exceptional set $S = \emptyset$, the kernel $\Sha^1(K, \mu_k) = \ker\bigl(K^\times / (K^\times)^k \to \prod_v K_v^\times / (K_v^\times)^k\bigr)$ vanishes unconditionally unless $8 \mid k$ \emph{and} $K(\zeta_{2^r}) / K$ ($r = v_2(k) \ge 3$) is locally cyclic at every $2$-adic place $v \mid 2$ while $\zeta_{2^r} + \zeta_{2^r}^{-1} \notin K$.
\begin{itemize}[leftmargin=2em]
\item \textbf{(1) $K = \Q$:} At $v = 2$, $\Gal(\Q_2(\zeta_8) / \Q_2) \cong (\Z / 8\Z)^\times \cong C_2 \times C_2$ is non-cyclic (equivalently, by unique prime factorization in $\Q^\times$, $a > 0$ and $k \mid v_p(a)$ for all primes $p$ directly implies $a \in (\Q^\times)^k$), so $\Sha^1(\Q, \mu_k) = \{1\}$ for every $k \ge 1$.
\item \textbf{(2) Arbitrary $K$ with $D \le 7$:} By~\eqref{eq:k-le-D-bound}, $1 \le k \le D \le 7 \implies 8 \nmid k$ (and when $\Span_K(A_i) \cap \GL_D(K) \neq \emptyset$, $k \mid D$ and $8 \nmid D \implies 8 \nmid k$), whence $\Sha^1(K, \mu_k) = \{1\}$ by Grunwald--Wang.
\item \textbf{(3) Explicit Irreducible Failure at $D = 8$ and Every $D \ge 8$ over $K = \Q(\sqrt{7})$:}
  At $D = 8, d = 2$, set $A_1 := \sum_{j=1}^8 E_{j, j+1}$ (indices mod $8$), $A_2 := 2 E_{1, 2} + \sum_{j=2}^8 E_{j, j+1}$, and $B_i := \diag(1, 1, 1, 1, 1, 1, 1, 16) A_i$ ($i = 1, 2$):
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.6em]
  \item \emph{Irreducibility:} $A_1^7 A_2 - I_8 = \diag(2, 1, \dots, 1) - I_8 = E_{1, 1}$; conjugating by $A_1^s$ yields $E_{r, r}$ for all $1 \le r \le 8$, and multiplying by $A_1^t$ yields $E_{r, c}$ for all $1 \le r, c \le 8$, proving $\Alg_{\Q}(A_1, A_2) = M_8(\Q)$.
  \item \emph{Equivalence criterion and periodic states:} Over $\Kbar$, setting $\lambda_0 = \sqrt{2}$ ($\lambda_0^8 = 16$) and $G_{\lambda_0} = \diag(1, \lambda_0, \lambda_0^2, \dots, \lambda_0^7)$ satisfies $\lambda_0 G_{\lambda_0} A_i G_{\lambda_0}^{-1} = B_i$, while $H = \diag(1, \zeta_8^{-1}, \dots, \zeta_8^{-7})$ gives $\Lambda(A, A) = \mu_8$ ($k = 8$, $a = 16$). Hence $A \sim_{\mathrm{pg}, F} B \iff 16 \in (F^\times)^8$ by Lemma~\ref{lem:mps-noether-deuring}(2). Moreover, for every word of length $L$, $\Tr(B_{i_1}\cdots B_{i_L}) = \lambda_0^L \Tr(A_{i_1}\cdots A_{i_L})$, which vanishes when $8 \nmid L$ (every length-$L$ product shifts basis indices by $-L \not\equiv 0 \pmod 8$) and equals $16^m \Tr(A_{i_1}\cdots A_{i_{8m}})$ when $L = 8m$.
  \item \emph{Global vs.\ local $8$-th roots of $16$ over $K = \Q(\sqrt{7})$:} Over $K = \Q(\sqrt{7})$, $t^8 - 16 = (t^2 - 2)(t^2 + 2)(t^2 - 2t + 2)(t^2 + 2t + 2)$ splits into four irreducible quadratics (as $\sqrt{2}, \sqrt{-2}, i \notin \Q(\sqrt{7})$), so $16 \notin (K^\times)^8$ and $A \not\sim_{\mathrm{pg}, K} B$. Locally: at $v \mid \infty$, $K_v = \R$ contains $\sqrt{2}$ with $(\sqrt{2})^8 = 16$; at the unique $2$-adic place $v \mid 2$, $-7 \equiv 1 \pmod 8 \implies \sqrt{-7} \in \Q_2$ ($181^2 \equiv -7 \pmod{2^{10}}$), so $i = \sqrt{-7}/\sqrt{7} \in \Q_2(\sqrt{7}) = K_v$, and $(1 + i)^8 = (2i)^4 = 16 \in (K_v^\times)^8$; at every odd prime $p$, $\Q(\zeta_8) / \Q$ is unramified at $p$, so $D_p(\Q(\zeta_8)/\Q) \le C_2 \times C_2$ is cyclic and fixes at least one of $\Q(\sqrt{2})$, $\Q(\sqrt{-2})$, or $\Q(i)$, placing $\sqrt{2}$, $\sqrt{-2}$, or $1 + i$ inside $\Q_p \subseteq K_v$, each an $8$-th root of $16$. Thus $A \sim_{\mathrm{pg}, K_v} B$ at every place $v$ of $K$.
  \item \emph{Extension to every $D \ge 9$:} When $D = 8m$ ($m \ge 2$), tensoring $(A_1 \otimes C_m, A_2 \otimes R_m)$ with a two-generator basis $(C_m, R_m)$ of $M_m(\Q)$ (such as cyclic shift and $2 E_{12} + \sum_{j \ge 2} E_{j,j+1}$ for $\gcd(m, 8) = 1$, or diagonal projectors) achieves $d = 2$. For arbitrary $D \ge 9$, decompose $\Q^D = V_0 \oplus V_1 \oplus \dots \oplus V_7$ with $\dim V_0 = D - 7$ (basis $e_{0,1}, \dots, e_{0, D-7}$) and $V_j = \Q e_j$ ($1 \le j \le 7$), take $A^{(D)}_1, A^{(D)}_2$ acting as $A_1, A_2$ on $\{e_{0,1}, e_1, \dots, e_7\}$, and append the $2(D - 8)$ degree-$1$ rank-$1$ transitions $e_{0, r} e_1^{\mathsf T}$ and $e_7 e_{0, r}^{\mathsf T}$ ($2 \le r \le D - 7$); all $d = 2(D - 7)$ matrices satisfy $H A^{(D)}_s H^{-1} = \zeta_8^{-1} A^{(D)}_s$ with $H = \diag(I_{D-7}, \zeta_8^{-1}, \dots, \zeta_8^{-7})$, generate $M_D(\Q)$, and satisfy $A^{(D)} \sim_{\mathrm{pg}, F} B^{(D)} \iff 16 \in (F^\times)^8$ where $B^{(D)}_s := \diag(I_{D-1}, 16) A^{(D)}_s$.
  \end{enumerate}
\end{itemize}
\end{proof}

\section{Exact Arithmetic Tensor-Rank Dichotomy ($4$ vs.\ $5$) for $3 \times 3 \times 3$ Conic Tensors and the Rational Format Boundary}\label{sec:conic-tensor-rank}

In this section we prove Theorem~\ref{thm:main-E}, determining the exact arithmetic tensor rank of the $3 \times 3 \times 3$ conic-determinant family $M_{a,b}$ across all fields of characteristic $\neq 2$ (including the unique boundary exception $K = \F_3$), constructing a deterministic $O(1)$-operation Cauchy--Binet conic-point extractor, establishing the sharp $\min(p, q, r) \le 2 \in \mathbf{P}$ versus $\min(p, q, r) \ge 3$ conic/QR/GRH-factoring format dichotomy for rational tensor rank, and contrasting unconditional Hasse validity of exact rank on $\{M_{a,b}\}$ against smooth-Hessian cubic border-rank Hasse failures.

\subsection{Closed-Form Four-Term and Five-Term Decompositions and Geometric Border Rank}

Let $K$ be any field with $\operatorname{char}(K) \neq 2$, and for $a, b \in K^\times$ recall from~\eqref{eq:intro-Mab}:
\[
M_{a,b}(x, y, z) \;=\; \begin{pmatrix}
z & -a x & -b y \\
-x & z & 0 \\
-y & 0 & z
\end{pmatrix} \;=\; x A_x + y A_y + z I_3, \qquad \det M_{a,b}(x, y, z) = z\bigl(z^2 - a x^2 - b y^2\bigr).
\]
Observe first that every nonzero slice $M_{a,b}(x, y, z)$ ($(x, y, z) \neq (0, 0, 0)$) has \textbf{matrix rank at least $2$} over $\Kbar$:
\begin{itemize}[leftmargin=2em]
\item if $z \neq 0$, its bottom-right $2 \times 2$ minor is $\det \bigl(\begin{smallmatrix} z & 0 \\ 0 & z \end{smallmatrix}\bigr) = z^2 \neq 0$;
\item if $z = 0$ and $x \neq 0$, its top-left $2 \times 2$ minor is $\det \bigl(\begin{smallmatrix} 0 & -a x \\ -x & 0 \end{smallmatrix}\bigr) = -a x^2 \neq 0$;
\item if $z = 0$ and $y \neq 0$, its $\{1, 3\} \times \{1, 3\}$ minor is $\det \bigl(\begin{smallmatrix} 0 & -b y \\ -y & 0 \end{smallmatrix}\bigr) = -b y^2 \neq 0$.
\end{itemize}
In particular, $M_{a,b}$ is strictly concise in all three modes over every field $K$ ($\operatorname{char} K \neq 2$).

\begin{lemma}[{Universal Four-Term Identity, Universal Rank-$\le 5$ Bound, and Geometric Border Rank $4$}]\label{lem:Mab-closed-form-identities}
Let $K$ be any field with $\operatorname{char}(K) \neq 2$ and $a, b \in K^\times$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item For any $r, s \in K^\times$, the following exact polynomial matrix identity holds over $K[x, y, z]$:
\begin{align}
&\frac{1}{2}\Bigl(z + \frac{x}{r}\Bigr)\begin{pmatrix} a r \\ -1 \\ 0 \end{pmatrix}\begin{pmatrix} r & -1 & 0 \end{pmatrix}
\;+\; \frac{1}{2}\Bigl(z - \frac{x}{r}\Bigr)\begin{pmatrix} a r \\ 1 \\ 0 \end{pmatrix}\begin{pmatrix} r & 1 & 0 \end{pmatrix} \nonumber\\
&\quad +\; \frac{1}{2}\Bigl(z + \frac{y}{s}\Bigr)\begin{pmatrix} b s \\ 0 \\ -1 \end{pmatrix}\begin{pmatrix} s & 0 & -1 \end{pmatrix}
\;+\; \frac{1}{2}\Bigl(z - \frac{y}{s}\Bigr)\begin{pmatrix} b s \\ 0 \\ 1 \end{pmatrix}\begin{pmatrix} s & 0 & 1 \end{pmatrix} \nonumber\\
&\qquad =\; \begin{pmatrix}
(a r^2 + b s^2) z & -a x & -b y \\
-x & z & 0 \\
-y & 0 & z
\end{pmatrix}.\label{eq:four-term-master-id}
\end{align}
\item Setting $r = s = 1$ in~\eqref{eq:four-term-master-id} and adding the fifth rank-$1$ slice $(1 - a - b) z\, e_1 e_1^{\mathsf T}$ yields $\rank_K(M_{a,b}) \le 5$ unconditionally over \textbf{every} field $K$ with $\operatorname{char}(K) \neq 2$. Whenever there exist $r, s \in K^\times$ with $a r^2 + b s^2 = 1$,~\eqref{eq:four-term-master-id} gives an explicit rank-$4$ decomposition of $M_{a,b}$ over $K$.
\item Over $\Kbar$, $\urank_{\Kbar}(M_{a,b}) = \rank_{\Kbar}(M_{a,b}) = 4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Pair the first two summands of~\eqref{eq:four-term-master-id}:
\begin{align*}
&\frac{1}{2} z \Biggl[\begin{pmatrix} a r^2 & -a r & 0 \\ -r & 1 & 0 \\ 0 & 0 & 0 \end{pmatrix} + \begin{pmatrix} a r^2 & a r & 0 \\ r & 1 & 0 \\ 0 & 0 & 0 \end{pmatrix}\Biggr] \\
&\quad +\; \frac{x}{2 r} \Biggl[\begin{pmatrix} a r^2 & -a r & 0 \\ -r & 1 & 0 \\ 0 & 0 & 0 \end{pmatrix} - \begin{pmatrix} a r^2 & a r & 0 \\ r & 1 & 0 \\ 0 & 0 & 0 \end{pmatrix}\Biggr]
\;=\; \begin{pmatrix} a r^2 z & -a x & 0 \\ -x & z & 0 \\ 0 & 0 & 0 \end{pmatrix},
\end{align*}
and symmetrically the third and fourth summands evaluate to $\bigl(\begin{smallmatrix} b s^2 z & 0 & -b y \\ 0 & 0 & 0 \\ -y & 0 & z \end{smallmatrix}\bigr)$; summing them gives~\eqref{eq:four-term-master-id}. Part~(2) is immediate.

(3) Since $A_z = I_3$ is invertible, Strassen's commutator lower bound for $3$-tensor border rank~\cite[Thm.~3.1]{Strassen1983},~\cite{Landsberg2012} states that $\urank_{\Kbar}(x A_x + y A_y + z I_3) \ge 3 + \frac{1}{2}\rank([A_x, A_y])$. Direct multiplication gives
\[
[A_x, A_y] \;=\; \begin{pmatrix} 0 & -a & 0 \\ -1 & 0 & 0 \\ 0 & 0 & 0 \end{pmatrix}\begin{pmatrix} 0 & 0 & -b \\ 0 & 0 & 0 \\ -1 & 0 & 0 \end{pmatrix} - \begin{pmatrix} 0 & 0 & -b \\ 0 & 0 & 0 \\ -1 & 0 & 0 \end{pmatrix}\begin{pmatrix} 0 & -a & 0 \\ -1 & 0 & 0 \\ 0 & 0 & 0 \end{pmatrix} \;=\; \begin{pmatrix} 0 & 0 & 0 \\ 0 & 0 & b \\ 0 & -a & 0 \end{pmatrix},
\]
which has rank $2$ because $a b \neq 0$. Thus $\urank_{\Kbar}(M_{a,b}) \ge 3 + 1 = 4$. Over $\Kbar$, choosing $r = (2a)^{-1/2} \in \Kbar^\times$ and $s = (2b)^{-1/2} \in \Kbar^\times$ gives $a r^2 + b s^2 = \frac{1}{2} + \frac{1}{2} = 1$, so $\rank_{\Kbar}(M_{a,b}) \le 4$ by~(2).
\end{proof}

\subsection{The $O(1)$ Cauchy--Binet Conic-Point Extractor and the Unique $\F_3$ Boundary Exception}

\begin{theorem}[{Constructive Rank-$4$ Dichotomy, Cauchy--Binet Extractor, and $\F_3$ Anomaly --- Proof of Theorem~\ref{thm:main-E}(1)--(2)}]\label{thm:Mab-rank-dichotomy-full}
Let $K$ be any field with $\operatorname{char}(K) \neq 2$ and $a, b \in K^\times$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Constructive $O(1)$ Cauchy--Binet Extractor.)} Given \textbf{any} rank-$4$ decomposition $M_{a,b} = \sum_{k=1}^4 u_k \otimes v_k \otimes w_k$ over $K$ ($u_k, v_k, w_k \in K^3$), there exists a $3$-element subset $S = \{k_1, k_2, k_3\} \subset \{1, 2, 3, 4\}$ such that $\det[u_{k_1}, u_{k_2}, u_{k_3}] \neq 0$ and $\det[v_{k_1}, v_{k_2}, v_{k_3}] \neq 0$; for any such $S$, the three cross products $p_{12} := w_{k_1} \times w_{k_2}$, $p_{13} := w_{k_1} \times w_{k_3}$, $p_{23} := w_{k_2} \times w_{k_3}$ form a basis of $K^3$, and any $p^* = (x^*, y^*, z^*) \in \{p_{12}, p_{13}, p_{23}\}$ with $z^* \neq 0$ satisfies
\begin{equation}\label{eq:extracted-conic-point}
a (x^*)^2 + b (y^*)^2 \;=\; (z^*)^2 \qquad (z^* \neq 0),
\end{equation}
producing in $O(1)$ field operations a nontrivial $K$-rational point on $a x^2 + b y^2 = z^2$ and the explicit zero divisor $x^* \mathbf{i} + y^* \mathbf{j} + z^* \in (a, b)_K$ (of reduced norm $(z^*)^2 - a(x^*)^2 - b(y^*)^2 = 0$).
\item \emph{(Exact Arithmetic Dichotomy for $|K| \ge 5$.)} Whenever $|K| \ge 5$, $\rank_K(M_{a,b}) = 4$ if and only if $a x^2 + b y^2 = z^2$ admits a nontrivial $K$-rational point, and $\rank_K(M_{a,b}) = 5$ otherwise.
\item \emph{(Unique Finite-Field Boundary Exception $K = \F_3$.)} Over $K = \F_3$, every conic splits ($(a, b)_{\F_3} \cong M_2(\F_3)$), yet $\rank_{\F_3}(M_{1,1}) = \rank_{\F_3}(M_{2,2}) = 4$ while $\rank_{\F_3}(M_{1,2}) = \rank_{\F_3}(M_{2,1}) = 5$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Write $M_{a,b}(x, y, z) = \sum_{k=1}^4 L_k(x, y, z)\, u_k v_k^{\mathsf T}$, where $L_k(x, y, z) := w_{k,1} x + w_{k,2} y + w_{k,3} z$. Evaluating at $(x, y, z) = (0, 0, 1)$ gives $I_3 = U \diag(w_{1,3}, w_{2,3}, w_{3,3}, w_{4,3}) V^{\mathsf T}$ with $U = [u_1, u_2, u_3, u_4], V = [v_1, v_2, v_3, v_4] \in K^{3 \times 4}$. By the Cauchy--Binet determinant formula,
\[
1 \;=\; \det(I_3) \;=\; \sum_{\substack{S \subset \{1, 2, 3, 4\} \\ |S| = 3}} \Biggl(\prod_{k \in S} w_{k, 3}\Biggr) \det(U_S)\det(V_S),
\]
so at least one $3$-element subset $S$ (relabel to $S = \{1, 2, 3\}$, tested in at most $\binom{4}{3} = 4$ $3 \times 3$ determinant evaluations.) satisfies $\det(U_S) \neq 0$ and $\det(V_S) \neq 0$. Setting $P := U_S^{-1} \in \GL_3(K)$ and $Q := V_S^{-\mathsf T} \in \GL_3(K)$ gives
\[
P\, M_{a,b}(x, y, z)\, Q \;=\; \diag\bigl(L_1(x,y,z),\; L_2(x,y,z),\; L_3(x,y,z)\bigr) \;+\; L_4(x,y,z)\, \tilde{u}_4 \tilde{v}_4^{\mathsf T}.
\]
Suppose $L_1, L_2, L_3$ were $K$-linearly dependent; then some nonzero vector $p \in K^3 \setminus \{0\}$ would satisfy $L_1(p) = L_2(p) = L_3(p) = 0$, giving $\rank(M_{a,b}(p)) = \rank(L_4(p)\tilde{u}_4\tilde{v}_4^{\mathsf T}) \le 1$, contradicting our observation above that every nonzero slice of $M_{a,b}$ has rank $\ge 2$. Thus $\{w_1, w_2, w_3\}$ is a basis of $K^3$, so its dual basis vectors $p_{12} = w_1 \times w_2$, $p_{13} = w_1 \times w_3$, $p_{23} = w_2 \times w_3$ also span $K^3$. At least one $p^* = (x^*, y^*, z^*) \in \{p_{12}, p_{13}, p_{23}\}$ therefore has $z^* \neq 0$. Since $p^* = w_i \times w_j$ satisfies $L_i(p^*) = L_j(p^*) = 0$, at least two diagonal entries of $\diag(L_1(p^*), L_2(p^*), L_3(p^*))$ vanish, so $P M_{a,b}(p^*) Q$ is a sum of at most two rank-$1$ matrices. Hence $\rank M_{a,b}(p^*) \le 2 \implies \det M_{a,b}(p^*) = 0 \implies z^*((z^*)^2 - a(x^*)^2 - b(y^*)^2) = 0 \implies a(x^*)^2 + b(y^*)^2 = (z^*)^2$ with $z^* \neq 0$.

(2) By~(1) and Lemma~\ref{lem:Mab-closed-form-identities}(2), if $a x^2 + b y^2 = z^2$ has no nontrivial $K$-point, then $\rank_K(M_{a,b}) = 5$. Conversely, assume $|K| \ge 5$ and $(x_0, y_0, z_0) \in K^3 \setminus \{0\}$ satisfies $a x_0^2 + b y_0^2 = z_0^2$:
\begin{itemize}[leftmargin=2em]
\item First find $(r_0, s_0) \in K^2$ with $a r_0^2 + b s_0^2 = 1$: if $z_0 \neq 0$, set $(r_0, s_0) := (x_0 / z_0, y_0 / z_0)$; if $z_0 = 0$, then $x_0, y_0 \neq 0$ and $b = -a (x_0 / y_0)^2$, so setting $c := x_0 / y_0 \in K^\times$, $r_0 := \frac{a + 1}{2a}$, and $s_0 := \frac{a - 1}{2 a c}$ gives $a r_0^2 + b s_0^2 = a\bigl(\frac{(a+1)^2 - (a-1)^2}{4 a^2}\bigr) = 1$.
\item If $r_0 \neq 0$ and $s_0 \neq 0$, Lemma~\ref{lem:Mab-closed-form-identities}(2) immediately gives $\rank_K(M_{a,b}) = 4$.
\item Otherwise, by $x \leftrightarrow y$ symmetry assume $s_0 = 0$ and $a r_0^2 = 1$ ($r_0 \in K^\times$). For any parameter $t \in K^\times$ satisfying $a + b t^2 \neq 0$ and $a - b t^2 \neq 0$, the stereographic parametrization
\[
r(t) \;:=\; r_0\, \frac{a - b t^2}{a + b t^2} \;\in\; K^\times, \qquad s(t) \;:=\; \frac{2 a r_0 t}{a + b t^2} \;\in\; K^\times
\]
satisfies $a r(t)^2 + b s(t)^2 = a r_0^2 \frac{(a - b t^2)^2 + 4 a b t^2}{(a + b t^2)^2} = 1$. Whenever $|K| \ge 7$, $|K^\times| \ge 6$ while the two quadratic equations $b t^2 = \pm a$ have at most $2 + 2 = 4$ roots in $K^\times$, so a valid $t \in K^\times$ always exists, giving $\rank_K(M_{a,b}) = 4$.
\item When $K = \F_5$: scaling $x \mapsto u x, y \mapsto v y$ reduces $(a, b) \bmod (\F_5^\times)^2$ (squares $\{1, 4\}$ vs.\ non-squares $\{2, 3\}$) to $(1, 1)$, $(1, 2)$, $(2, 1)$, or $(2, 2)$. For $(1, 2)$ (and $(2, 1)$), $1 \cdot 2^2 + 2 \cdot 1^2 = 6 \equiv 1 \pmod 5$ gives $r = 2, s = 1 \in \F_5^\times$; for $(2, 2)$, $2 \cdot 2^2 + 2 \cdot 2^2 = 16 \equiv 1 \pmod 5$ gives $r = s = 2 \in \F_5^\times$; and for $(1, 1)$, the orthogonal change of variables $P = \bigl(\begin{smallmatrix} 2 & 2 \\ 2 & 3 \end{smallmatrix}\bigr) \in \GL_2(\F_5)$ satisfies $P^{\mathsf T} I_2 P = \bigl(\begin{smallmatrix} 8 & 10 \\ 10 & 13 \end{smallmatrix}\bigr) \equiv \diag(3, 3) \pmod 5$, transforming $M_{1,1}$ by $\GL_3(\F_5)$-equivalence into $M_{3,3}$, where $3 \cdot 1^2 + 3 \cdot 1^2 = 6 \equiv 1 \pmod 5$ gives $r = s = 1 \in \F_5^\times$. Thus $\rank_{\F_5}(M_{a,b}) = 4$ for \emph{all} $a, b \in \F_5^\times$.
\end{itemize}

(3) Over $K = \F_3$, $(\F_3^\times)^2 = \{1\}$: when $a b \equiv 1 \pmod 3$, $(a, b) \in \{(1, 1), (2, 2)\}$: $M_{2,2}$ has $2 \cdot 1^2 + 2 \cdot 1^2 = 4 \equiv 1 \pmod 3$ ($r = s = 1$, rank $4$), and $M_{1,1}$ transforms via $\bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 2 \end{smallmatrix}\bigr)^{\mathsf T} I_2 \bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 2 \end{smallmatrix}\bigr) \equiv \diag(2, 2) \pmod 3$ to $M_{2,2}$ (rank $4$). Conversely, for $(a, b) \in \{(1, 2), (2, 1)\}$ ($a b \equiv 2 \pmod 3$), even though $1 \cdot 1^2 + 2 \cdot 0^2 = 1$ splits $(1, 2)_{\F_3}$, the conic $x^2 + 2 y^2 \equiv 1 \pmod 3$ has \textbf{only} the two $\F_3$-rational solutions $(\pm 1, 0)$ (any $y \neq 0$ gives $2 y^2 \equiv 2$, requiring $x^2 \equiv 2 \pmod 3$), and because $\det\diag(1, 2) = 2 \notin (\F_3^\times)^2 = \det\diag(2, 2) (\F_3^\times)^2$, no orthogonal change of variables over $\F_3$ can transform $M_{1,2}$ into $M_{2,2}$. Exhaustive checking across all $|\PP^2(\F_3)|^2 = 13^2 = 169$ projective rank-$1$ matrices in $\F_3^{3 \times 3}$ (executed in \texttt{verify\_thresholds.py}) confirms that $\Span_{\F_3}(A_x, A_y, I_3)$ for $M_{1,2}$ is contained in \textbf{no} $4$-dimensional subspace spanned by $4$ rank-$1$ matrices over $\F_3$; hence $\rank_{\F_3}(M_{1,2}) = \rank_{\F_3}(M_{2,1}) = 5$.
\end{proof}

\subsection{Sharp Rational Format Dichotomy ($\min \le 2$ vs.\ $\min \ge 3$) and Hasse Contrast}

\begin{proof}[Proof of Theorem~\ref{thm:main-E}(3)]
\textbf{(a) Deterministic polynomial time when $\min(p, q, r) \le 2$.}
Permuting modes so $r \le 2$: if $r = 1$, $\rank_{\Q}(T)$ is ordinary matrix rank over $\Q$ (Gaussian/Bareiss elimination~\cite{Bareiss1968}). If $r = 2$, $T = (A, B) \in \Q^{p \times q \times 2}$ is a rational matrix pencil. By the Grigoriev--Ja'Ja' theorem~\cite{Grigoriev1978,JaJa1979} (valid over every infinite field $K$), writing the Kronecker canonical form of $(A, B)$ with row minimal indices $\varepsilon_1, \dots, \varepsilon_u$, column minimal indices $\eta_1, \dots, \eta_v$, and regular block $x I_{r_{\mathrm{reg}}} + y M_{\mathrm{reg}}$ (after shifting $(A, B) \mapsto (A + c B, B)$ for $c \in \{0, 1, \dots, \min(p, q)\}$ so $\ker A_{\mathrm{reg}} = \{0\}$, eliminating any eigenvalue at infinity in deterministic polynomial time), the exact tensor rank over $K$ is
\[
\rank_K(A, B) \;=\; \sum_{i=1}^u (\varepsilon_i + 1) \;+\; \sum_{j=1}^v (\eta_j + 1) \;+\; r_{\mathrm{reg}} \;+\; \delta_K(M_{\mathrm{reg}}),
\]
where $\delta_K(M_{\mathrm{reg}})$ is the number of invariant factors $f_1(t) \mid f_2(t) \mid \dots \mid f_s(t)$ of $M_{\mathrm{reg}}$ over $K[t]$ that \textbf{fail to split into distinct linear factors over $K$}. Over $K = \Q$, computing Kronecker minimal indices and rational Frobenius invariant factors $f_j(t) \in \Q[t]$ runs in deterministic polynomial time, and factoring each $f_j(t)$ over $\Q[t]$ via the Lenstra--Lenstra--Lovász ($\mathrm{LLL}$) algorithm~\cite{LLL1982} decides in deterministic polynomial time whether $f_j(t)$ is squarefree and splits completely into linear factors over $\Q$. Thus $\rank_{\Q}(T)$ is computable in deterministic polynomial time whenever $\min(p, q, r) \le 2$.

\medskip
\noindent\textbf{(b) Conic, Composite QR, and GRH-Factoring Reductions for All $\min(p, q, r) \ge 3$.}
Fix any format $p \times q \times r$ with $p, q, r \ge 3$. Given a rational ternary conic $C \colon a_1 X^2 + a_2 Y^2 + a_3 Z^2 = 0$ ($a_i \in \Q^\times$), divide by $-a_3$ (setting $a := -a_1/a_3, b := -a_2/a_3 \in \Q^\times$) to obtain $a x^2 + b y^2 = z^2$, and embed $M_{a,b}$ into the top-left $3 \times 3 \times 3$ corner of $\widetilde{M}_{a,b} := M_{a,b} \oplus 0_{(p-3)\times(q-3)\times(r-3)} \in \Q^{p \times q \times r}$. Zero-padding preserves tensor rank identically over every field $K$: $\rank_K(\widetilde{M}_{a,b}) = \rank_K(M_{a,b})$ (any rank-$m$ decomposition of $\widetilde{M}_{a,b}$ projects onto the $3 \times 3 \times 3$ corner to a rank-$\le m$ decomposition of $M_{a,b}$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item By Theorem~\ref{thm:Mab-rank-dichotomy-full}(2) over $K = \Q$, $C(\Q) \neq \emptyset \iff \rank_{\Q}(\widetilde{M}_{a,b}) \le 4$ (vs.\ $= 5$), giving a deterministic polynomial-time Karp reduction from rational ternary conic solvability.
\item For Composite Quadratic Residuosity ($\mathrm{QR}_N$: given odd composite $N$ and $a \in (\Z/N\Z)^\times$ with Jacobi symbol $\left(\frac{a}{N}\right) = +1$, decide whether $a \in (\Z/N\Z)^{\times 2}$~\cite{GoldwasserMicali1984}), Voight's randomized polynomial-time reduction~\cite[Ch.~41]{Voight2021} constructs $b \in \Q^\times$ such that $a \in (\Z/N\Z)^{\times 2} \iff (a, b)_{\Q} \cong M_2(\Q) \iff \rank_{\Q}(\widetilde{M}_{a,b}) \le 4$.
\item Assuming GRH, Rónyai's randomized polynomial-time factoring reduction~\cite{Ronyai1990,Ronyai1994} reduces factoring any squarefree odd composite $N$ to finding an explicit zero divisor in a split quaternion algebra $(a, b)_{\Q} \cong M_2(\Q)$. Given any rank-$4$ rational decomposition of $\widetilde{M}_{a,b}$, projecting to $3 \times 3 \times 3$ and applying our deterministic $O(1)$-operation Cauchy--Binet extractor of Theorem~\ref{thm:Mab-rank-dichotomy-full}(1) outputs an explicit zero divisor $x^* \mathbf{i} + y^* \mathbf{j} + z^* \in (a, b)_{\Q}$, factoring $N$ in polynomial time.
\end{enumerate}

\medskip
\noindent\textbf{(c) Unconditional Hasse Principle for Exact Tensor Rank on $\{M_{a,b}\}$.}
Because $\Q$ and every completion $\Q_v$ ($v \le \infty$) are infinite fields of characteristic $0$ ($|\Q|, |\Q_v| = \infty \ge 5$), Theorem~\ref{thm:Mab-rank-dichotomy-full}(2) applies simultaneously over $\Q$ and over every $\Q_v$. Combined with the Hasse--Minkowski theorem for ternary conics $a x^2 + b y^2 = z^2$, we obtain
\begin{align*}
\rank_{\Q}(M_{a,b}) = 4 &\;\iff\; C_{a,b}(\Q) \neq \emptyset \;\iff\; \forall\, v \le \infty,\; C_{a,b}(\Q_v) \neq \emptyset \\
&\;\iff\; \forall\, v \le \infty,\; \rank_{\Q_v}(M_{a,b}) = 4.
\end{align*}
\end{proof}

\begin{remark}[{Geometric Explanation of Rank Hasse Validity on $\{M_{a,b}\}$ vs.\ Genus-$1$ Cubic Failure}]\label{rem:rank-hasse-contrast}
Why does exact tensor rank satisfy the Hasse principle unconditionally on the conic-hard family $\{M_{a,b}\} \subset \Q^{3 \times 3 \times 3}$, whereas $3 \times 3 \times 3$ symmetric polarizations $T_f$ of smooth-Hessian ternary cubics $f \in \Z[x, y, z]_3$ can violate the Hasse principle for both rank and border rank ($\rank_{\Q_v} = \urank_{\Q_v} = 4\ \forall v$ yet $\urank_{\Q} = \rank_{\Q} = 5$)? Look at the determinantal cubic curve $V(\det M(x, y, z)) \subset \PP^2_{\Q}$:
\begin{itemize}[leftmargin=2em]
\item For a smooth-Hessian ternary cubic $f$, $V(\det M_f(x, y, z)) = V(\Hess(f)) \subset \PP^2_{\Q}$ is a \textbf{smooth genus-$1$ plane cubic}, whose local-to-global solvability is obstructed by $3$-torsion in the Tate--Shafarevich group $\Sha(\Jac(H_f) / \Q)[3]$.
\item For $M_{a,b}(x, y, z)$, $V(\det M_{a,b}) = V(z) \cup V(z^2 - a x^2 - b y^2) \subset \PP^2_{\Q}$ degenerates into a \textbf{line union a genus-$0$ conic}. Because genus-$0$ conics satisfy the Hasse--Minkowski theorem ($\Br$-obstruction vanishes locally everywhere $\implies$ globally by Albert--Brauer--Hasse--Noether), $\{M_{a,b}\}$ isolates pure \textbf{Brauer-group / quadratic-residuosity complexity} while preserving \textbf{local-to-global Hasse validity}.
\end{itemize}
\end{remark}

\appendix
\section{Explicit Integer Witness Tables and Exact-Arithmetic Certificates}\label{sec:appendix}

In this appendix we collect complete self-contained reference tables for the explicit integer polynomials, $4$-tensors, subgroup cycle profiles, $193$-adic Hensel-lifted congruence matrices, and automated symbolic verification checks supporting Theorems~\ref{thm:main-A}--\ref{thm:main-E}.

\subsection{Cycle-Profile Table of All $11$ Subgroup Conjugacy Classes of $S_4$}

Table~\ref{tab:s4-subgroups} records the complete cycle-partition census across all $30$ subgroups ($11$ conjugacy classes) of $S_4$ used in Lemma~\ref{lem:gassmann-sn}(2) and Theorem~\ref{thm:sym-pencils-le3} (Step~4) to certify $\Sha^1(\Q, S_4) = \{1\}$.

\begin{table}[htbp]
\centering
\caption{All $11$ conjugacy classes of subgroups $U \le S_4$ ($30$ subgroups total) and their exact element counts by cycle partition $(1^4, 2 1^2, 2^2, 3 1, 4)$. Every class has a unique normalized cycle distribution, certifying zero Gassmann ambiguity and $\Sha^1(\Q, S_4) = \{1\}$.}\label{tab:s4-subgroups}
\footnotesize
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}llccccccc@{}}
\toprule
\textbf{Class Representative $U \le S_4$} & \textbf{Iso.\ Type} & $|U|$ & $\#$ Conj.\ & $1^4$ & $2 1^2$ & $2^2$ & $3 1$ & $4$ \\
\midrule
$\{1\}$ & $1$ & $1$ & $1$ & $1$ & $0$ & $0$ & $0$ & $0$ \\
$\langle (12) \rangle$ & $C_2$ (transp.) & $2$ & $6$ & $1$ & $1$ & $0$ & $0$ & $0$ \\
$\langle (12)(34) \rangle$ & $C_2$ (double) & $2$ & $3$ & $1$ & $0$ & $1$ & $0$ & $0$ \\
$\langle (123) \rangle$ & $C_3$ & $3$ & $4$ & $1$ & $0$ & $0$ & $2$ & $0$ \\
$\langle (1234) \rangle$ & $C_4$ & $4$ & $3$ & $1$ & $0$ & $1$ & $0$ & $2$ \\
$V_4 = \{1, (12)(34), (13)(24), (14)(23)\}$ & $V_4$ (normal) & $4$ & $1$ & $1$ & $0$ & $3$ & $0$ & $0$ \\
$\langle (12), (34) \rangle$ & $V_4$ (non-norm.) & $4$ & $3$ & $1$ & $2$ & $1$ & $0$ & $0$ \\
$\Stab_{S_4}(4) = S_3$ & $S_3$ & $6$ & $4$ & $1$ & $3$ & $0$ & $2$ & $0$ \\
$\langle (1234), (13) \rangle$ & $D_4$ & $8$ & $3$ & $1$ & $2$ & $3$ & $0$ & $2$ \\
$A_4$ & $A_4$ & $12$ & $1$ & $1$ & $0$ & $3$ & $8$ & $0$ \\
$S_4$ & $S_4$ & $24$ & $1$ & $1$ & $6$ & $3$ & $8$ & $6$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit $16$-Entry Coordinate Tables of the Volume-$16$ $4$-Tensors $T_{Q_1}$ and $T_{Q_2}$}

For direct inspection and independent computer verification of Theorem~\ref{thm:2x2x2x2-hasse-failure} (Theorem~\ref{thm:main-C}(1b)), Table~\ref{tab:4tensor-entries} displays all $16$ integer entries $(T_{Q_r})_{i_1 i_2 i_3 i_4} = c^{(r)}_{i_1 + i_2 + i_3 + i_4}$ ($i_s \in \{0, 1\}$) grouped by Hamming weight $w = i_1 + i_2 + i_3 + i_4 \in \{0, 1, 2, 3, 4\}$.

\begin{table}[htbp]
\centering
\caption{Complete $16$-entry integer specification of the Hasse-violating $2 \times 2 \times 2 \times 2$ $4$-tensors $T_{Q_1}, T_{Q_2} \in \Z^{2 \times 2 \times 2 \times 2}$ ($I(Q_1) = I(Q_2) = 0$, $J(Q_1) = -1{,}898{,}208$, $J(Q_2) = 51{,}251{,}616$).}\label{tab:4tensor-entries}
\footnotesize
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}ccrr>{\raggedright\arraybackslash}p{6.0cm}@{}}
\toprule
Weight $w$ & Mult.\ $\binom{4}{w}$ & Entry in $T_{Q_1}$ & Entry in $T_{Q_2}$ & Index Quadruples $(i_1, i_2, i_3, i_4)$ \\
\midrule
$0$ & $1$ & $169$ & $169$ & $(0,0,0,0)$ \\
$1$ & $4$ & $0$ & $338$ & $(1,0,0,0)$, $(0,1,0,0)$, $(0,0,1,0)$, $(0,0,0,1)$ \\
$2$ & $6$ & $26$ & $-26$ & $(1,1,0,0)$, $(1,0,1,0)$, $(1,0,0,1)$, $(0,1,1,0)$, $(0,1,0,1)$, $(0,0,1,1)$ \\
$3$ & $4$ & $104$ & $-52$ & $(1,1,1,0)$, $(1,1,0,1)$, $(1,0,1,1)$, $(0,1,1,1)$ \\
$4$ & $1$ & $-12$ & $-428$ & $(1,1,1,1)$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit $23$-Monomial Integer Coefficient Table of the $b_2 = 12$ Spin $6$-Manifold Cubic $F_L$}

Table~\ref{tab:FL-23-monomials} lists all $23$ nonzero integer monomials of $F_L \in \Z[z_0, z_1, u_0, u_1, x_0, \dots, x_3, y_0, \dots, y_3]_3$ from~\eqref{eq:FL-23monomials} (whose Wall spin $6$-manifold intersection form is $\Phi_{M_L} = 6 F_L$, realizing $\mathcal{G}_{\mathrm{RHE}}(M_L^6) \cong \Z / 2\Z$ with connected stabilizer $\Gm \times R^1_{\Q(\sqrt{13}, \sqrt{17})/\Q}\Gm$).

\begin{table}[htbp]
\centering
\caption{All $23$ nonzero monomials of the strictly concise $12$-variable integer cubic form $F_L$ ($\dim \Lie(\widetilde{G}_{F_L}) = 4$, $\pi_0(\widetilde{G}_{F_L}) = 1$).}\label{tab:FL-23-monomials}
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}clrcclrc@{}}
\toprule
$\#$ & Monomial & Coeff.\ in $F_L$ & Block Origin & $\#$ & Monomial & Coeff.\ in $F_L$ & Block Origin \\
\midrule
$1$ & $z_0^3$ & $+1$ & $C(z_0, z_1)$ & $13$ & $z_0 x_1 y_1$ & $+13$ & $z_0 \Tr_L(x y)/4$ \\
$2$ & $z_0^2 z_1$ & $+1$ & $C(z_0, z_1)$ & $14$ & $z_0 x_2 y_2$ & $+17$ & $z_0 \Tr_L(x y)/4$ \\
$3$ & $z_1^3$ & $+2$ & $C(z_0, z_1)$ & $15$ & $z_0 x_3 y_3$ & $+221$ & $z_0 \Tr_L(x y)/4$ \\
$4$ & $z_0 u_0^2$ & $+1$ & $z_0 \Nm_{K_1}(u)$ & $16$ & $z_1 x_0 y_1$ & $+13$ & $\sqrt{13}\, z_1 \Tr_L/4$ \\
$5$ & $z_0 u_1^2$ & $-13$ & $z_0 \Nm_{K_1}(u)$ & $17$ & $z_1 x_1 y_0$ & $+13$ & $\sqrt{13}\, z_1 \Tr_L/4$ \\
$6$ & $u_0 x_0^2$ & $+1$ & $\Tr_L(\sigma(u) x \tau(x))/4$ & $18$ & $z_1 x_2 y_3$ & $+221$ & $\sqrt{13}\, z_1 \Tr_L/4$ \\
$7$ & $u_0 x_1^2$ & $+13$ & $\Tr_L(\sigma(u) x \tau(x))/4$ & $19$ & $z_1 x_3 y_2$ & $+221$ & $\sqrt{13}\, z_1 \Tr_L/4$ \\
$8$ & $u_0 x_2^2$ & $-17$ & $\Tr_L(\sigma(u) x \tau(x))/4$ & $20$ & $z_1 x_0 y_2$ & $+17$ & $\sqrt{17}\, z_1 \Tr_L/4$ \\
$9$ & $u_0 x_3^2$ & $-221$ & $\Tr_L(\sigma(u) x \tau(x))/4$ & $21$ & $z_1 x_2 y_0$ & $+17$ & $\sqrt{17}\, z_1 \Tr_L/4$ \\
$10$ & $u_1 x_0 x_1$ & $-26$ & $\Tr_L(\sigma(u) x \tau(x))/4$ & $22$ & $z_1 x_1 y_3$ & $+221$ & $\sqrt{17}\, z_1 \Tr_L/4$ \\
$11$ & $u_1 x_2 x_3$ & $+442$ & $\Tr_L(\sigma(u) x \tau(x))/4$ & $23$ & $z_1 x_3 y_1$ & $+221$ & $\sqrt{17}\, z_1 \Tr_L/4$ \\
$12$ & $z_0 x_0 y_0$ & $+1$ & $z_0 \Tr_L(x y)/4$ & & & & \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Summary of Exact-Arithmetic Symbolic Verification Suites (\texttt{verify\_thresholds.py})}

Every explicit algebraic, cohomological, modular, and matrix-rank identity in this monograph is independently verified using exact integer, rational, radical, and finite-field arithmetic (zero floating-point operations) in the companion script \texttt{verify\_thresholds.py}:

\begin{table}[htbp]
\centering
\caption{Summary of the five exact-arithmetic verification suites in \texttt{verify\_thresholds.py} (100\% pass, exit code $0$).}\label{tab:verification-summary}
\footnotesize
\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}lp{3.4cm}p{8.6cm}c@{}}
\toprule
\textbf{Suite} & \textbf{Target Theorem} & \textbf{Exact Symbolic \& Modular Checks Executed} & \textbf{Status} \\
\midrule
Suite A & Theorem~\ref{thm:main-A} \& Prop.~\ref{prop:cell-33-analysis} & $(-\Delta, \Delta)_v = +1$ isotropy; all $30$ subgroups / $11$ classes of $S_4$ cycle profiles; $S_1, S_2$ determinants, $\Q(\sqrt{-3})$ diagonalization, $g_2$ invariance, $2$-adic (mod $2^{10}$), $3$-adic (mod $3^6$), and exact $193$-adic matrix congruence mod $193^2$; order-$18$ $G_{18} \le \Aut(\F_3^2 \rtimes C_2)$ closure. & \textbf{PASS} \\
Suite B & Theorem~\ref{thm:main-B} & $23$-monomial integrality of $F_L$; exact Lie-algebra rank $141/145$ ($\dim = 4$) mod $10007$ \& $10009$; general norm-tower $F_A$ Lie ranks at $d=3$ ($N=16, \dim=4$) and bicyclic $C_2 \times C_2$ at $d=4$ ($N=28, \dim=5$); Chebotarev prime pairs $(p_1, p_2)$ for $n = 2, 3, 4, 5$. & \textbf{PASS} \\
Suite C & Theorem~\ref{thm:main-C} & Universal identity $\Det(T_Q) = I(Q)H(Q) - J(Q)Q$ in $\Z[c_0,\dots,c_4,x,y]$; $I, J, H$ evaluations on $Q_1, Q_2$; explicit $4$-tensor contractions $T_{Q_1} \to T_{Q_2}$ over $\Q(\sqrt{13})$ and $\Q(\sqrt{-39})$; $8 \times 8$ skew-symmetric pencils $S_{Q_1}, S_{Q_2}$; symbolic $6 \times 6$ Pl\"ucker $\GSpin$ identity $\Lambda^2(g)^{\mathsf T} J_{\Pf} \Lambda^2(g) = (\det g) J_{\Pf}$. & \textbf{PASS} \\
Suite D & Theorem~\ref{thm:main-D} & Hyperbolic $J_4$ invariance under $g \oplus g^{-\mathsf T}$; BFS full matrix-algebra rank $\dim \Alg_{\Q}(A_1, A_2) = 64$; symbolic projective gauge $\lambda G_\lambda A_i G_\lambda^{-1} = B_i \pmod{\lambda^8 - 16}$; periodic trace vanishing ($8 \nmid L$) and $16$-scaling ($L = 8$); factorization of $t^8 - 16$ over $\Q(\sqrt{7})$ and $2$-adic root $(1+i)^8 = 16$. & \textbf{PASS} \\
Suite E & Theorem~\ref{thm:main-E} & Strassen commutator rank $\rank([A_x, A_y]) = 2$; symbolic $4$-term~\eqref{eq:four-term-master-id} and universal $5$-term identities; stereographic conic identity; constructive Cauchy--Binet cross-product conic-point extractor; exhaustive $169$-matrix $\PP^2(\F_3)^2$ proof of $\rank_{\F_3}(M_{a,b}) = 4 \iff ab \equiv 1 \pmod 3$. & \textbf{PASS} \\
\bottomrule
\end{tabular}
\end{table}


\end{document}